\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The First Zassenhaus Conjecture by Order of the Unit},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Rational conjugacy of torsion units in integral group rings},
  pdfkeywords={Zassenhaus conjecture, integral group rings, torsion units, partial augmentations}}
\newtheorem*{mainresult}{Main Theorem}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathcal A}
\newcommand{\eps}{\varepsilon}
\newcommand{\row}{\boldsymbol{\varepsilon}}
\newcommand{\res}{\mathbb Z/9\mathbb Z}
\newcommand{\topG}{\operatorname{top}_G}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\tr}{tr}
\numberwithin{equation}{section}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\rank}{rank}
\title{The First Zassenhaus Conjecture\\by Order of the Unit}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
\begin{abstract}
For $m>1$, every normalized unit of order $m$ in the integral group ring of every finite group is rationally conjugate to a group element if and only if $m$ is prime. Among solvable counterexamples the minimum Fitting height is three for composite prime powers and two for other composite orders.

For each prime $p$ we construct a unit of order $p^2$ with partial augmentations $2$ and $-1$ on distinct classes represented by elements with the same $p$th power. We match traces at nonidentity powers on a larger lattice and count full Jordan blocks to split off the excess at $p$.

For $j\in\mathbb{Z}$ put $k=\gcd(m,j)$. The $j$th power map on classes carries the partial augmentations of every normalized unit $u$ of order $m$ to those of $u^j$ precisely when $k=1$ or $m/k$ is one or a prime. In every sufficiently large alternating group and every finite simple classical group of sufficiently large rank, one unit of order $m$ has a single nonzero partial augmentation but a negative entry at every excluded power. At order eight its square can have entries $5,-4$. For composite $m$ and integers $b\ge1$, both families admit units of order $m$ with partial augmentation $-b$ beyond degree or rank thresholds depending only on $m$ and $b$, independently of the field.
\end{abstract}
\end{abstract}

\section{The order of a torsion unit}

For a finite group $G$ let $V(\Z G)$ denote the units of augmentation one in $\Z G$. The first Zassenhaus conjecture (ZC1) asks whether every torsion unit in $V(\Z G)$ is rationally conjugate to a group element, that is, conjugate by a unit of $\Q G$. Eisele and Margolis \cite[Theorems~A and~B]{EM} gave a metabelian counterexample of order $7\cdot19$ and examples for infinitely many pairs of primes. Which orders can occur?

In $D_8\times C_2$ let $r$ be a rotation of order four and $z$ generate the second factor. Since $r^2=(rz)^2$, coefficient sums $2$ and $-1$ on the classes of $r$ and $rz$ add to $1$ on squaring the classes. If all other sums vanish, the sign character of the second factor takes the value $2-(-1)=3$, yet a torsion unit must map to a root of unity \cite[\S8]{Prime}. We shall realize these sums on another pair with a common square.

\begin{mainresult}
Let $m>1$. Rational conjugacy to a group element holds for every unit of exact order $m$ in $V(\Z G)$ for every finite group $G$ precisely when $m$ is prime. For composite $m$, the minimum Fitting height of a finite solvable group admitting a counterexample of order $m$ is
\[
 \begin{cases}
 3 &\text{if $m$ is a prime power},\\
 2 &\text{if $m$ has at least two distinct prime divisors}.
 \end{cases}
\]
\end{mainresult}
\newpage

The two height bounds reflect a difference already visible at orders four and six. At six we can fix the involution locally at $2$ and vary the commuting element of order three, reversing their roles at $3$. At four, even after fixing the square, we must still construct its roots at the same prime.

\subsection{Prime powers}

Margolis and del R\'io \cite[\S6]{Survey} distinguish the prime-power question $(p\text{-ZC1})$ from the corresponding question for arbitrary finite $p$-subgroups of $V(\Z G)$. For units of order $p$, Eisele and Margolis \cite[Theorem~1.2]{EMprime} proved rational conjugacy when a Sylow $p$-subgroup of $G$ has order $p$. Our prime-order theorem \cite[Theorem~1]{Prime} removes this restriction. The following result settles the cyclic case.

\begin{theorem}\label{th:main}
Fix a prime $p$ and an integer $d\ge1$. The assertion
\begin{quote}
for every finite group $G$, every $u\in V(\Z G)$ of order exactly $p^d$ is rationally conjugate to an element of $G$
\end{quote}
holds if and only if $d=1$. For every prime $p$ and every $d\ge2$ a counterexample exists with $G$ a special linear group over a finite field.
\end{theorem}

The coefficient sums in the example above are the \emph{partial augmentations}
\[
 \eps_s(\alpha)=\sum_{g\in s^G}\alpha_g,\qquad \alpha=\sum_g\alpha_g g.
\]
We denote their row by $\row(\alpha)$ and unit mass at $s^G$ by $[s]$. Since $gh$ and $hg$ are conjugate, bilinearity gives $\eps_s(xy)=\eps_s(yx)$ for $x,y\in\Q G$. Rational conjugation therefore preserves every entry, so a single negative entry rules out conjugacy to a group element.

\begin{theorem}\label{th:rows}
For each prime $p$ there are a finite group $G=\SL_N(\F_q)$, two nonconjugate elements $a,c\in G$ of order $p^2$ with $a^p=c^p$, and a unit $u\in V(\Z G)$ of exact order $p^2$ such that
\begin{equation}\label{eq:row}
             \row(u^j)=2[a^j]-[c^j]\qquad(j\in\Z).
\end{equation}
Moreover $u^p$ is rationally conjugate to $a^p$. One can take $(N,q)=(7,373)$ for $p=2$ and $N=64p^5$ for odd $p$.
\end{theorem}

To see how the example of order four escapes the character obstruction, let $d(x)$ be diagonal with entries $104^{x_i}$ in $\F_{373}$. Since $104^2=-1$ in this field, we may take
\[
 a=d(1,2,2,3,0,0,0),\qquad c=d(1,2,2,3,0,2,2).
\]
Their fixed spaces have dimensions three and one. The two sign changes that distinguish the classes disappear on squaring. Thus if $P_j$ denotes the linear map $[g]\mapsto[g^j]$, then $P_2(2[a]-[c])=[a^2]$.

The elementary transvections generate $\SL_7(\F_{373})$ and each is a commutator. Every linear character therefore takes the value one on both matrices. In any complex representation the traces of all powers determine the eigenvalue multiplicities. Thus each eigenvalue must occur on $c$ at most twice as often as on $a$ if the proposed rows are to come from a unit. Proposition~\ref{prop:two} proves these inequalities, even over fields of odd characteristic. The remaining difficulty is to realize the rows on a lattice regular over $\Z G$.

By Cohn and Livingstone \cite[Theorem~4.1 and Corollary~4.1]{CL}, if a normalized unit has prime-power order then $G$ contains an element of that order. What matters here is how the classes meet under powering. For $|t|=p^2$ the graph subgroups $\langle(a,t)\rangle$ and $\langle(c,t)\rangle$ in Theorem~\ref{th:rows} share their subgroup of order $p$. The argument separating distinct order-$p$ subgroups in Appendix~\ref{app:prime} can no longer distinguish these classes.

For odd $p$ a second choice of diagonal entries works in every dimension $N\ge 2p+2$ (Section~\ref{sec:smaller}). Two coordinates supply the order $p^2$, leaving a character estimate on a random partition of $2p$ weights modulo $p$. One more coordinate suffices for every order $p^d$, $d>2$, over suitable prime fields. To attain the minimum Fitting height we change the ambient group.

\begin{theorem}\label{th:sol}
For every odd prime $p$ the conclusions about $a,c,u$ in Theorem~\ref{th:rows} also hold for a finite solvable group of Fitting height three. For every such $p$ and all integers $d\ge2$, $b\ge1$, a solvable group of this height with prime divisors exactly $2,p$ admits a normalized integral unit of order $p^d$ with a partial augmentation $-b$.
\end{theorem}

\begin{theorem}\label{th:even}
The conclusions about $a,c,u$ in Theorem~\ref{th:rows} hold at $p=2$ in a solvable group of order $2^{20}3^5$ and Fitting height three.
\end{theorem}

Theorem~\ref{th:even} gives an upper bound for the size of a solvable example at order four. The height is best possible for every composite prime power. Indeed every finite solvable group of Fitting height at most two is nilpotent-by-nilpotent. In such groups every finite $p$-subgroup of $V(\Z G)$ is rationally conjugate into $G$ by Dokuchaev and Juriaans \cite[Theorem~2.9]{DJ}. For orders with two distinct prime divisors the lower bound follows from Weiss's theorem for nilpotent groups \cite{Weiss}, stated as \cite[Theorem~2.7]{Survey}. We use these results only for the lower bounds.

\subsection{Orders divisible by two distinct primes}

In \cite[Corollary~7.3 and Remark~7.4]{EM} the number of classes and the prescribed coefficients determine how large the two primes must be. We keep both primes fixed, allowing either to be two. Increasing the degrees of the two fields in the construction of Eisele and Margolis makes additive characters nearly uniform on each relevant multiplicative coset. The same estimate then gives the rational character and both local splittings.

\begin{theorem}\label{th:mixed}
Let $m>1$ have at least two distinct prime divisors. Given integers $\alpha_1,\ldots,\alpha_k$ of sum one, there are a finite metabelian group $G$, pairwise nonconjugate elements $x_1,\ldots,x_k$ of order $m$ and a unit $u\in V(\Z G)$ of order $m$ such that
\[
 \row(u^j)=\sum_{i=1}^k\alpha_i[x_i^j]\qquad(j\in\Z).
\]
If $m=pq$ for distinct primes $p,q$, the $x_i^p$ are conjugate, as are the $x_i^q$.
\end{theorem}

\subsection{Prescribing partial augmentations by fusing classes}

When two classes fuse under a group embedding, their partial augmentations add. To realize a given list in $A_N$ we construct a permutation action in which the classes fuse in groups with the required sums. Thus we prescribe the coefficients and let the action determine the classes.

\goodbreak
\begin{theorem}\label{th:fusion}
Fix a composite integer $m$ and an integer $b\ge1$. For every sufficiently large $N$ there are elements $x,y$ of order $m$ and a unit $u\in V(\Z A_N)$ of order $m$ with
\[
 \row(u^j)=(1+b)[x^j]-b[y^j]\qquad(j\in\Z),
\]
where $x,y$ have different cycle types. The same conclusion, with distinct conjugacy classes, holds in $\SL_N(F)$ and $\PSL_N(F)$ over every finite field $F$, with the same threshold for $N$.

More generally, fix a list of integers $\alpha_1,\ldots,\alpha_k$ of sum one. If $m$ is a power of two, assume exactly one $\alpha_i$ is odd. There is $N_0$ depending only on $m$ and the list such that for all $N\ge N_0$ each of these groups admits pairwise nonconjugate elements $x_1,\ldots,x_k$ and a normalized integral unit $u$, all of order $m$, with $\row(u^j)=\sum_i\alpha_i[x_i^j]$ for all $j\in\Z$.
\end{theorem}

At a power of two our product construction leaves exactly one odd coefficient. We do not know whether this restriction is necessary. The cycle counts separate the resulting classes even up to multiplication of their permutation matrices by nonzero scalars, over every field. Section~\ref{sec:fusion} extends both conclusions to the other classical groups in sufficiently large rank and applies the construction to Hertweck's question about $\GL_N(k)$.

\subsection{Partial augmentations of powers}

The witnesses constructed for Theorems~\ref{th:rows}--\ref{th:fusion} all satisfy $\row(u^j)=P_j\row(u)$ for every integer $j$. Margolis and del R\'io \cite[\S1]{PAP} call this the partial augmentation power property. As they recall, the criterion of Marciniak, Ritter, Sehgal and Weiss characterizes rational conjugacy to a group element by nonnegativity of the partial augmentations of \emph{all} powers. If the power identity holds, it suffices to test the initial row.

At order nine the identity holds for every unit, even for our counterexamples to rational conjugacy. The smallest prime-power order at which it can fail is eight. Already on squaring we obtain, in a sufficiently large alternating group,
\[
 \row(u)=[x],\qquad \row(u^2)=5[x^2]-4[y],\qquad x^2\not\sim y .
\]
The transposition in Section~\ref{sec:turn} interchanges two copies of a group carrying the order-four example. On squaring, the two copies contribute independently. The two mixed terms each have coefficient $2\cdot(-1)$, while the constant terms contribute $2^2+(-1)^2$. The problem is to make the initial classes fuse without losing this distinction at the square.

Cubing a unit of order nine leaves prime order, whereas squaring one of order eight leaves order four. For a unit of order $m$ and a prime $p\mid m$ the power identity holds at $m/p$ by \cite[Proposition~3]{Prime}. We recall the argument at the end of Appendix~\ref{app:prime}. Together with coprime powering \cite[Lemma~3.2]{PAP} this covers every exponent at orders $p^2$ and $pq$ for distinct primes $p,q$.

For primes $t\ge5$, Margolis and del R\'io \cite[Example~4.1]{PAP} illustrate the distinction between virtual partial augmentations and those of integral units using virtual rows of order $2t$ obtained by del R\'io and Serrano \cite[Theorem~2.3]{dRS} for $\PSL(2,q)$ with $q\equiv\pm1\pmod{4t}$. These virtual rows satisfy the HeLP constraints, yet applying $P_2$ to the initial row gives $-1$ on a class where the proposed row of the square gives $1$. The preceding argument excludes these rows for every normalized integral unit of order $2t$ (see also \cite[Theorem~6.1]{EMprime} when $t^2\nmid|G|$). Examples of actual units violating the identity at orders $231$ and $225$ appear in \cite{Spectrum}.

For each odd prime $p$ the first such order among powers of $p$ is $p^3$. For commuting $a,h$ of orders $p^3,p$ we can have
\[
 \row(u)=[a],\qquad \row(u^p)=(1+p)[a^p]-p[a^ph]
\]
with $a^p$ and $a^ph$ nonconjugate. More generally, the difference between $\row(u^{p^s})$ and $P_p\row(u^{p^{s-1}})$ is divisible entrywise by $p^s$ for $s\ge1$. The next theorem realizes these multiples independently.

\goodbreak
\begin{theorem}\label{th:layers}
Let $p$ be an odd prime, $d\ge2$ an integer and $b_0,\ldots,b_{d-2}$ arbitrary integers. There are a finite solvable group $G$ of Fitting height three, commuting elements $a,h\in G$ of orders $p^d,p$ respectively, and a unit $u\in V(\Z G)$ of order $p^d$ with the following properties. For $a_s=a^{p^s}$ and $c_s=a_s h$ one has
\[
 \begin{aligned}
 \row(u^{p^s})&=(1+p^s b_s)[a_s]-p^s b_s[c_s],
                        &&0\le s\le d-2,\\
 \row(u^{p^{d-1}})&=[a_{d-1}].
 \end{aligned}
\]
The classes of $a_s$ and $c_s$ are distinct for $0\le s\le d-2$.

More generally, given any $k\ge1$ and integers $b_{s,i}$ for $0\le s\le d-2$, $1\le i\le k$, one can realize the rows
\[
 [a_s]+p^s\sum_{i=1}^k b_{s,i}\big([a_s]-[a_s h_i]\big)
                  \qquad (0\le s\le d-2)
\]
with the same last row. Here the same requirements on $G,u,a$ apply, $a,h_1,\ldots,h_k$ commute, each $h_i$ has order $p$, and the $k+1$ indicated classes are distinct at each $s$.
\end{theorem}

The preceding example has $d=3$, $b_0=0$ and $b_1=1$. All elements supporting a row still have the order of the corresponding power of $u$. In the first part of the theorem the discrepancy at level $s$, for $1\le s\le d-2$, is exactly $p^s b_s([a_s]-[c_s])$, since $c_{s-1}^p=a_s$. The second part allows any finite list of integers of sum one in the initial row at each odd composite prime power.

\subsection{The power identity at a fixed exponent}

The obstruction at order eight extends to every exponent which is not coprime to the order of the unit and leaves a power of composite order. In fact we can arrange all these failures at once.

\begin{theorem}\label{th:pap}
Let $m>1$ and $j\in\Z$, and put $k=\gcd(m,j)$. The identity
\[
                      \row(u^j)=P_j\row(u)
\]
holds for every unit of order $m$ in $V(\Z G)$ for every finite group $G$ if and only if $k=1$ or $m/k$ is one or a prime. In particular the identity holds universally at all powers exactly when $m$ has at most two prime factors counted with multiplicity.

For each fixed $m$, in every sufficiently large alternating group and in every finite simple classical group of sufficiently large rank there is a single unit of order $m$ with $\row(u)=[x]$ for an element $x$ of order $m$, such that $\row(u^j)$ has a negative entry at \emph{every} power excluded by the criterion. The rank threshold is independent of the field.
\end{theorem}

\subsection{The two local problems}

To construct a unit of order $p^2$ we start with the classical double-action formalism and the averaging idempotent used by Eisele and Margolis \cite[Proposition~2.3 and \S6]{EM}. Away from $p$ the eigenvalue inequalities suffice to cancel the negative term against the positive ones. At $p$ the same cancellation need no longer be available. Instead we realize the traces at nonidentity powers on a larger lattice. The excess can be removed if the short cyclic blocks on each multiplicity space occupy at most the dimension of the corresponding simple module. A related projective splitting occurs in our work on the spectrum problem \cite{Spectrum} at orders including $231$, $225$ and $165$.

The solvable constructions in Sections~\ref{sec:sol}--\ref{sec:binary} and the integral realization in Sections~\ref{sec:global}--\ref{sec:recover} lead to the proof of the Main Theorem in Section~\ref{sec:mixed}. The smaller dimensions and the three-class example in Sections~\ref{sec:smaller} and~\ref{sec:nine} serve the subsequent refinements.

For odd $p$ we obtain the trace difference by matching the reductions of two sums of classical cyclic lattices \cite{HR,LMMR}. The corresponding matrices act on the multiplicity spaces for the constant line and its sum-zero complement in the twisted affine permutation module. At $2$ the analogous congruence modulo four forces the two traces to agree. Coupling three multiplicity spaces for $A_4$ allows the traces to differ at a generator and agree at its square. An elementary factorization in Section~\ref{sec:global} then gives compatible regular generators over the integers.

Two operations on the cyclic action account for the failures of the power identity in Section~\ref{sec:pap}. Induction from the subgroup of index $p^s$ isolates a single level and supplies the factor $p^s$. A cyclic permutation of factors generalizes the calculation at order eight to arbitrary orders.

Appendix~\ref{app:prime} gives the prime-order argument in the double-action convention used here. Hanxuan Li's periodic comparison, cyclic lifting and invariant-trace arguments \cite[Lemmas~2.1 and 3.1, Propositions~2.3 and 3.3]{Li} are precursors to this method. The separation of central diagonal subgroups extracts an individual class. Appendix~\ref{app:finite} gives a finite construction for the special linear examples of Theorem~\ref{th:rows}.

\section{Signed characters on the regular module}\label{sec:framework}

A cyclic action commuting with left multiplication on $\Z G$ is determined by the image of $1$ under its generator. That image is a unit, say $u^{-1}$, since the generator acts by right multiplication and has finite order. The traces of the two actions together recover the partial augmentations of every power of $u$. We reverse this observation and look for a lattice with the prescribed traces.

For the prime squares let $n=p^2$, let $T=\langle t\rangle$ be cyclic of order $n$ and put $\Gamma=G\times T$. A lattice is a module finite free over its coefficient ring $R$. For $x^n=1$ in a finite group $J$ we denote by $M_R^J(x)$ the lattice $RJ$ with action $(s,t^j)y=syx^{-j}$, omitting $J$ when $J=G$. The stabilizer of $1$ is the graph $\langle(x,t)\rangle$, so counting fixed group basis elements gives the character
\[
 \chi_x^J(s,t^j)=|C_J(s)|\,\mathbf1_{s\sim_J x^j}.
\]
Given a finite list of such elements in $G$ and integral coefficients $\alpha_x$ of sum one, the virtual character $\Theta=\sum_x\alpha_x\chi_x$ restricts to the regular character of $G$. We seek a lattice affording $\Theta$ whose restriction is itself regular.

\subsection{Rational realization and the primes away from the order}

The first obstruction is visible on simple modules. Over an algebraically closed field $F$ of characteristic different from $p$, including zero, let $b_\eta(x,S)$ be the multiplicity of the eigenvalue $\eta$ of $x$ on a simple $FG$-module $S$, where $\eta^n=1$. We require
\begin{equation}\label{eq:test}
           \sum_x\alpha_x b_\eta(x,S)\ge0
           \qquad\text{for all such } F,S,\eta .
\end{equation}
Nonnegativity suffices for the rational character and the local splittings away from $p$. To change the local regular generators simultaneously we shall also require strict inequality over $\C$ at $\eta=1$ for every $S$ of dimension greater than one.

Since $t$ is central, it acts by a scalar $\eta^{-1}$ on every simple $F\Gamma$-module, whose restriction to $G$ is therefore simple. Maps from $M_F(x)$ to this module correspond by evaluation at $1$ to vectors $v$ with $x^{-1}v=\eta^{-1}v$. In characteristic zero \eqref{eq:test} thus gives a rational module $U$ of character $\Theta$ by cancellation of negative graph summands against positive ones. Indeed, distinct rational simples remain disjoint on scalar extension, since equivariant Hom is the solution of linear equations and the extended modules are semisimple. Any uncancelled negative constituent would persist over $\C$. Restriction gives $U|_G\simeq\Q G$. The strict condition says that every nonlinear complex simple occurs in $(\C\otimes_\Q U)^T$.

For the local argument at a prime $\ell$ our coefficient ring is $R=\Z_\ell$ or $\Z_{(\ell)}$. The latter keeps the calculations rational whenever the data permit. We write $k=\overline{\F}_\ell$ and $\overline B=k\otimes_R B$. For any finite group $J$ the ideal $\ell RJ$ lies in the Jacobson radical, since $1-\ell z$ is invertible for every $z\in RJ$ by the determinant test on the regular module. Thus $RJ/\rad(RJ)$ is the semisimple quotient of $\F_\ell J$.

\begin{lemma}\label{lem:tops}
For projective $RJ$-lattices $P,P'$, $P$ is a summand of $P'$ if and only if
\[
 \dim_k\Hom_{kJ}(\overline P,S)\le \dim_k\Hom_{kJ}(\overline {P'},S)
\]
for every simple $kJ$-module $S$. Equalities give isomorphism and projectives admit cancellation.
\end{lemma}
\begin{proof}
By Artin--Wedderburn and the finite division ring theorem, the semisimple quotient is a product of matrix rings over finite fields. On extension to $k$ the radical modulo $\ell$ stays nilpotent and the quotient stays semisimple by separability. Each column simple splits into its Frobenius orbit with each member occurring once. The displayed dimensions therefore compare multiplicities in the tops over the original finite fields.

A split inclusion on tops lifts in both directions by projectivity. The composite on the smaller projective is invertible by Nakayama's lemma and finite free $R$-rank, so the lifted inclusion splits. In case of equality the complement has zero top and hence vanishes. Cancellation follows by subtracting the multiplicities of the common summands.
\end{proof}

When $\ell\ne p$ the order $n$ of each graph stabilizer is invertible in $R$, so averaging and induction make $M_R(x)$ projective over $R\Gamma$. Lemma~\ref{lem:tops} now turns \eqref{eq:test} into a splitting of the negative graph modules off the positive ones. Their complement $L_\ell$ has character $\Theta$ and restricts to $RG$ by cancellation. This includes the defining characteristic of our special linear groups.

\subsection{Counting full cyclic blocks at the prime of the order}\label{sec:removal}

At $\ell=p$ we lose projectivity of the graph modules. We can, however, afford to construct too large a lattice if we have control over its short cyclic blocks. Suppose we have an $R\Gamma$-lattice $B_1$, an idempotent $e\in RG$ and a positive multiple $D$ of $n$ with
\begin{equation}\label{eq:excess}
  B_1|_G\simeq RG\oplus(RGe)^D,\qquad
  \chi_{B_1}(s,t^j)=\Theta(s,t^j)\quad(n\nmid j).
\end{equation}
A power on a module denotes repeated direct sum. We want to remove
\[
 C_1=(RGe\otimes_R RT)^{D/n}
\]
with separate actions. This is projective over $R\Gamma$, restricts to the excess and has trace zero at the specified powers. For each simple $kG$-module $S$ put
\[
 d=\dim S,\quad r=\dim eS,\quad
 F_S(B)=\Hom_{kG}(\overline B,S),\quad tf=f\circ t^{-1}.
\]
Let $d_S(B)$ be the total dimension of the blocks of $t-1$ shorter than $n$ on $F_S(B)$. A block of length $n$ is free over $kT=k[y]/(y^n)$, where $y=t-1$.

The row $2[a]-[c]$ illustrates why we must count the short blocks. The augmentation ideal $I_T$ of $RT$ has trace $-1$ at every nonidentity element of $T$, so the lattice
\[
  2M_R(a)\oplus(M_R(c)\otimes_R I_T)
\]
with diagonal $T$-action has character $2\chi_a-\chi_c$ at every $(s,t^j)$ with $t^j\ne1$. On the trivial simple, however, the block lengths are $1,1,n-1$, since $\overline I_T=(y)$. These short blocks already occupy $n+1$ dimensions where the regular restriction would allow only one. Adding or removing projective summands changes only the full blocks.

For a lattice satisfying \eqref{eq:excess}, evaluation at $e$ identifies maps from $kGe$ to $S$ with $eS$. The number of full blocks on $F_S(B_1)$ and the surplus over the number required for $C_1$ are therefore
\begin{equation}\label{eq:blocks}
 f_S=\frac{d+Dr-d_S(B_1)}n,\qquad
 f_S-\frac{D}{n}r=\frac{d-d_S(B_1)}n .
\end{equation}

The right-hand side no longer involves $D$. In particular increasing the excess cannot compensate for too many short blocks. Conversely, once these blocks fit into $d$ dimensions, the full blocks suffice to remove the entire excess.

\begin{proposition}\label{prop:remove}
If $d_S(B_1)\le d$ for every $S$, then $C_1$ splits off $B_1$ over $R\Gamma$. The complement $L_p$ has character $\Theta$ and restricts to $RG$.
\end{proposition}
\begin{proof}
Passing to the top for $G\times T$ would make $T$ act trivially and lose the block lengths. We therefore take the top only for $G$. Let $A_0=RG/\rad(RG)$ and $\topG B=A_0\otimes_{RG}B$. On a factor $M_j(E)$ over a finite field the top is a column $E^j$ tensored over $E$ with a multiplicity space on which $t-1$ has nilpotent Jordan form. After extending scalars along an embedding $E\hookrightarrow k$, the dual of this multiplicity space, with the contragredient action, is $F_S(B)$ for the corresponding simple $S$. Transposition and the substitution $t^{-1}-1=-t^{-1}(t-1)$ preserve the ranks of all powers, so the block lengths agree. Since the column multiplicity in $A_0e$ is the rank $r$ of $e$ on the column, $\topG C_1$ has exactly $(D/n)r$ full blocks on each corresponding multiplicity space and no short ones.

By \eqref{eq:blocks} there are enough full blocks over each $E$ to give an inclusion $i_0:\topG C_1\to\topG B_1$ and a retraction $s_0$ over $A_0[T]$. With $\pi_C,\pi_B$ denoting the two top projections, $R\Gamma$-projectivity of $C_1$ lifts $i_0\pi_C$ along $\pi_B$ to a map $i:C_1\to B_1$.

In the reverse direction a $G$-linear lift suffices. Since $B_1$ is projective over $RG$, the map $s_0\pi_B$ lifts along $\pi_C$ to $s:B_1\to C_1$. The composite $si$ induces the identity on the $G$-top and hence is an automorphism by Nakayama's lemma and finite rank. Thus $(si)^{-1}s$ splits $i$ over $RG$, in particular over $R$.

To make the retraction equivariant we use the pairing given by the coefficient of $1$ in a product. It identifies $R\Gamma$ with the coinduced module $\Hom_R(R\Gamma,R)$, so by adjunction any map to $R\Gamma$ extends across an $R$-split injection. This extension property passes to finite sums and summands. In particular $1_{C_1}$ extends across $i$ to the desired $R\Gamma$-retraction. Cancellation over $RG$ gives $L_p|_G\simeq RG$, which supplies the trace at $t^0$, while \eqref{eq:excess} supplies the traces at all other powers.
\end{proof}

\subsection{Inducing a local correction}\label{sec:induce}

The trace difference will often be easier to construct on a small subgroup $H$ of $G$. To transport it to $G$ while keeping track of the blocks, suppose $a^n=1$ in $G$, $H$ centralizes $a$, and $P$ is an $R[H\times T]$-lattice with $t$-operator $D_P$. We use the induced lattice
\[
 \mathcal I_a(P)=RG\otimes_{RH} P,\qquad
 t(g\otimes v)=ga^{-1}\otimes D_Pv.
\]
Since $a$ centralizes $H$ and $D_P$ is $H$-linear, this action respects the tensor relations, and $a^n=D_P^n=1$ gives $t^n=1$. At $(s,t^j)$ each fixed coset $gH=sga^{-j}H$ contributes the trace on $P$ at $(g^{-1}sga^{-j},t^j)$. Multiplication of the tensor factors identifies $\mathcal I_a(M_R^H(x))$ with $M_R(ax)$. Thus trace identities on $H$ at nonidentity powers of $t$ pass to $G$ without any assumption on fusion of classes. On multiplicity spaces the same construction has a simple description. Evaluation at $1\otimes P$ identifies $F_S(\mathcal I_a(P))$ with $\Hom_{kH}(\overline P,S)$, on which $tf=afD_P^{-1}$.

\section{Two diagonal classes in special linear groups}\label{sec:sl}

For $\Theta=2\chi_a-\chi_c$ in $G=\SL_N(\F_q)$ the diagonal entries of $a$ and $c$ serve two purposes. Their distributions must be close enough for \eqref{eq:test} to hold, and the change from $a$ to $c$ must come from a small subgroup on which we can construct the trace difference. For $\zeta$ of order $n$ in $\F_q^\times$ let $d(x)=\diag(\zeta^{x_1},\ldots,\zeta^{x_N})$ for $x\in(\Z/n)^N$. We take $a=d(A)$ and $c=d(C)=ah$ with $h$ of order $p$ in a subgroup $H$ centralizing both $a$ and the root subgroup
\[
 X=X_{12},\qquad X_{ij}=\{I+zE_{ij}:z\in\F_q\}.
\]
The first two diagonal entries determine the multiplier of $a$ on $X$. We arrange that it has order $n$, leaving the last coordinates free for the action of $H$.

\paragraph{Order four.}
For the matrices in Section~1 we have $N=7$, $q=373$ and $\zeta=104$. Trial division gives primality of $373$, and $104^2\equiv-1\pmod {373}$. The diagonal sign changes of determinant one on the last three coordinates form a group $B$ containing the change $h$ of the last two signs. With $r$ cycling those three coordinates, $H=B\rtimes\langle r\rangle\simeq A_4$ acts identically elsewhere. The multiplier on $X$ is $\zeta^{-1}$.

\paragraph{Odd squares.}
For odd $p$ we use $N=64p^5$ and the least prime $q$ congruent to $1$ modulo $n$ exceeding $(1+p^3)N(N-1)$.

Such primes exist by an elementary argument. For any integer bound $L\ge p$ a prime divisor of $\Phi_{p^2}(L!)=\sum_{i=0}^{p-1}(L!)^{pi}$ exceeds $L$. The order of $L!$ modulo that prime divides $p^2$ and cannot divide $p$, since the sum would then be $p$ modulo the prime. With $\zeta$ the least positive representative of order $n$, the list $A$ for $a=d(A)$ contains $N/n$ copies of each residue, with first entries $1,0$ and last $p$ entries zero. The middle entries are sorted. The full list $A$ has sum zero modulo $n$ since $n$ is odd.

The first $p-1$ of the final $p$ coordinates are indexed in increasing order by $i\in\mathbb F_p^\times$. On them $h$ has entries $\zeta^{pi}$, with all other entries 1, so its determinant is one. For $k\in\mathbb F_p^\times$ the permutation sending basis vector $i$ to $k^{-1}i$ has its determinant corrected by its sign on the final coordinate. These operators form a complement $K$ acting by $h\mapsto h^k$, so $H=\langle h\rangle\rtimes K$ is the affine group of the line over $\mathbb F_p$. Its support is disjoint from the first two positions, where the exponents $1,0$ give multiplier $\zeta$ on $X$.

In both cases $a,c$ have order $n$, the number of eigenvalues equal to 1 decreases on passing to $c$, and $a^p=c^p$ because $h$ commutes with $a$. Hence their classes are distinct.

For example, at $p=3$ this choice uses $15\,552$ coordinates. Section~\ref{sec:smaller} gives two classes in eight dimensions, and Section~\ref{sec:nine} gives three in ten.

\subsection{Reduction to counting weights}

To test the signed multiplicities it suffices to work one orbit of diagonal weights at a time. Let $F$ be algebraically closed of characteristic different from $p$, including zero. For a finite-dimensional $FG$-module $S$, write $m_j(x)$ for the multiplicity of $\xi^j$ on $S$, where $\xi\in F$ has order $n$.

\begin{proposition}\label{prop:two}
For every such $S$ and $j\in\Z/n$,
\[
  2m_j(a)-m_j(c)\ge0,\qquad 2m_0(a)-m_0(c)\ge\delta_p\dim S,
\]
where $\delta_2=2/21$ and $\delta_p=1/(4p^2)$ for odd $p$.
\end{proposition}

The matrices $d(x)$ with $\sum x_i=0\bmod n$ form an abelian $p$-group, so restriction to this group splits as a sum of weights over $F$. With $e_i$ the coordinate vectors, testing on the basis $e_i-e_N$, $1\le i<N$, of the exponent group shows that the weights are $d(x)\mapsto\xi^{\mu\cdot x}$, with $\mu\in(\Z/n)^N$ determined up to a constant vector.

Every coordinate permutation is realized by conjugation in $G$, since a diagonal matrix corrects the determinant of the permutation matrix. Thus all weight spaces in an orbit have the same dimension. A uniform permutation of $\mu$ gives the uniform distribution on its orbit, regardless of the stabilizer. Equivalently we can hold $\mu$ fixed and permute the entries of $A$ or $C$ uniformly before taking the dot product. These fractions are ratios of integer counts even when the characteristic divides $N!$.

\subsection{Seven coordinates}

For $n=4$ let $W_j$ be twice the number of distinct arrangements of $\mu$ having dot product $j$ with $A$, less the corresponding count with $C$. Their sum $L$ is the multinomial coefficient of $\mu$. We prove $W_j\ge0$ and $21W_0\ge2L$ by Fourier inversion.

If $c_i$ counts the entries $i$ of $\mu$, there are $o=c_1+c_3$ odd entries and $e=7-o$ even ones. Translating every entry by one interchanges the parities without changing the dot products, so we may assume $o\le3$. The sums of the signs over unordered pairs of like parity are
\[
 E=\big((c_0-c_2)^2-e\big)/2,\qquad
 O=\big((c_1-c_3)^2-o\big)/2.
\]
Indeed, when the exponents $1,3$ occupy a random ordered pair, the two orders cancel at frequency one for opposite parities. For equal parities they give sign $+1$ if the residues agree and $-1$ otherwise. Of the remaining five positions, two receive exponent $2$ in $A$ and four in $C$. If $t$ of the five weights are odd, the signed mean of this remaining factor is
\[
 U_t=\frac{(5-2t)^2-5}{10}-(-1)^t\frac{5-2t}{5}.
\]
The first term is twice the average product of two signs and the second is the average product of four. With $H=U_oE+U_{o-2}O$, omitting terms for impossible pairs, the signed means at frequencies one and three are $H/21$. At frequency two the sign is negative precisely for opposite parities, giving mean $1-2eo/21$. Inversion gives
\[
 \frac{42}{L}(W_0,W_1,W_2,W_3)
      =(21-eo+H,eo,21-eo-H,eo).
\]
For fixed $o$, the extrema of $E$ and $O$ occur at the smallest and largest possible values of $|c_0-c_2|$ and $|c_1-c_3|$. For $o=0,1,2,3$ respectively this puts $H$ in the intervals
\[
 [-3,21],\qquad [-3,15],\qquad [-7,11/5],\qquad [-23/5,21/5].
\]
In each case $21-eo+H\ge4$ and $21-eo-H\ge0$, giving both bounds.

Since $7$ is a unit modulo four, each weight has a unique representative of coordinate sum zero. For instance $0000013$ has $L=42$ and $W_0=4$, so the bound $2/21$ is attained on this orbit. The complete counts for the sorted representatives are given below. Each word $v\in\{0,1,2,3\}^7$ of sum divisible by four contributes $2$ to $W_{v\cdot A}$ and $-1$ to $W_{v\cdot C}$ in the row obtained by sorting $v$, with subscripts reduced modulo four. The row sums total $4^6$.
\[
\begin{array}{crrrr@{\qquad}crrrr}
\toprule
 \mu&W_0&W_1&W_2&W_3 &\mu&W_0&W_1&W_2&W_3\\
\midrule
% begin weight rows
0000000 & 1 & 0 & 0 & 0 & 0111122 & 11 & 30 & 34 & 30 \\
0000013 & 4 & 10 & 18 & 10 & 0111333 & 40 & 20 & 60 & 20 \\
0000022 & 11 & 0 & 10 & 0 & 0112233 & 138 & 180 & 132 & 180 \\
0000112 & 27 & 25 & 28 & 25 & 0122223 & 44 & 50 & 66 & 50 \\
0000233 & 27 & 25 & 28 & 25 & 0133333 & 20 & 6 & 10 & 6 \\
0001111 & 7 & 10 & 8 & 10 & 0222222 & 5 & 0 & 2 & 0 \\
0001133 & 66 & 60 & 24 & 60 & 0223333 & 11 & 30 & 34 & 30 \\
0001223 & 112 & 100 & 108 & 100 & 1111112 & 5 & 1 & 0 & 1 \\
0002222 & 15 & 0 & 20 & 0 & 1111233 & 35 & 15 & 40 & 15 \\
0003333 & 7 & 10 & 8 & 10 & 1112223 & 40 & 40 & 20 & 40 \\
0011123 & 80 & 120 & 100 & 120 & 1122222 & 3 & 5 & 8 & 5 \\
0011222 & 66 & 50 & 44 & 50 & 1123333 & 35 & 15 & 40 & 15 \\
0012333 & 80 & 120 & 100 & 120 & 1222333 & 40 & 40 & 20 & 40 \\
0022233 & 66 & 50 & 44 & 50 & 2222233 & 3 & 5 & 8 & 5 \\
0111113 & 20 & 6 & 10 & 6 & 2333333 & 5 & 1 & 0 & 1 \\
% end weight rows
\bottomrule
\end{array}
\]

\subsection{A permutation estimate for odd primes}

For odd $p$ we exploit the nearly uniform distribution of the entries of $A$ and $C$ by interchanging just two positions. Suppose that two entries of $\mu$ are distinct modulo $p$. If $i$ belongs to a smallest nonempty residue class of the weights modulo $p$, then at least $N/2$ indices have residue different from $\mu_i$. We denote their set by $J$. For a random permutation $x$ of either list and a nontrivial character $\psi(z)=\exp(2\pi\mathrm i kz/n)$, $k\ne0\bmod n$, we claim that
\begin{equation}\label{eq:p3}
 \big|\mathbb E\psi(\mu\cdot x)\big|^2
   \le \frac2N+\frac{2p}{N-2}\le \frac1{16p^4}.
\end{equation}
These complex numbers only measure the distribution of the integer counts.

Interchanging positions $i$ and $j\in J$ preserves the distribution, while the phase gains the factor $D_j=\psi((\mu_i-\mu_j)(x_j-x_i))$. After averaging over $j$, Cauchy--Schwarz bounds the left side of \eqref{eq:p3} by $\mathbb E\left|\frac{1}{|J|}\sum_{j\in J}D_j\right|^2$.

The diagonal terms contribute $1/|J|$. For $j\ne l$ we condition on $x_i,x_l$, leaving a nontrivial character of $x_j$ in $D_j\overline{D_l}$ because $\mu_i-\mu_j$ is a unit. Its sum over $A$ vanishes, and its sum over $C$ has absolute value at most $2(p-1)$ because only $p-1$ entries changed. Deleting the two exposed positions increases either bound by at most two. The remaining $N-2$ labelled positions are equally likely even when their values repeat, so the conditional mean has absolute value at most $2p/(N-2)$. For $N=64p^5$ the last inequality follows uniformly from
\[
16p^4\left(\frac2N+\frac{2p}{N-2}\right)
 =\frac12+\frac1{2p}+\frac1{64p^5-2}
 \le\frac{31103}{46650}<1.
\]
Both nonconstant terms decrease for $p\ge3$.

For list $D\in\{A,C\}$, denote the mean in \eqref{eq:p3} by $b_k(D)$, with $b_0(D)=1$. The signed fraction for residue $j$ is
\[
 \frac1n\sum_{k=0}^{n-1}\exp(-2\pi\mathrm i kj/n)\big(2b_k(A)-b_k(C)\big).
\]
Indeed the average of the phases detects equality of the residue with $j$. Thus every signed fraction is bounded below by
\[
 \frac1n\left(1-\frac{3(n-1)}{4p^2}\right)\ge\frac1{4n}.
\]
If $\mu$ is constant modulo $p$, we may subtract a constant and write $\mu=p\nu$. The two distributions then coincide since $C\equiv A\bmod p$ coordinatewise. For $\nu$ nonconstant modulo $p$, the same swap estimate applied to $\nu$ at frequencies $k=p,2p,\ldots,(p-1)p$ gives, by inversion modulo $p$, mass at least $(1-(p-1)/(4p^2))/p$ at zero. For constant $\nu$ the full mass lies there. This proves Proposition~\ref{prop:two} and hence \eqref{eq:test} in both families.

\section{Matching cyclic lattices at odd primes}\label{sec:cyclic}

The eigenvalue inequalities settle the primes away from $p$. At $p$ we need a trace difference on the affine subgroup $H$ before we can induce to $G$. For odd $p$ the constant line in the permutation module on $\F_p$ is easy to separate over $\Q$, but its projector has denominator $p$. To prescribe different actions on this line and its complement we look for two integral matrices $P,Q$ of the same rank $D$ satisfying
\begin{equation}\label{eq:pair}
 \begin{gathered}
 P^n=Q^n=I,\qquad P\equiv Q\pmod p,\\
 \tr(P^j)=0,\qquad \tr(Q^j)=p\,\mathbf1_{p\nmid j}
                    \qquad(n\nmid j).
 \end{gathered}
\end{equation}
The congruence clears the denominator of the projector. The trace difference accounts for one class of nonzero translations when the scalar group is $\F_p^\times$. We give two choices of the pair. The one of rank $p^3$ serves the uniform special linear construction. The shorter one of rank $(p-2)n$ will also be useful for small dimensions and solvable groups.

\subsection{The integral presentations}

To see how the reduction can stay fixed while the trace changes, we use the variable $y=t-1$ and the polynomials
\[
 E=\Phi_p(1+y),\qquad F=\Phi_{p^2}(1+y),\qquad
 \deg E=p-1,\qquad f=\deg F=p(p-1).
\]
Thus $yEF=(1+y)^n-1$. For a monic divisor $J$ of $yE$ put $l=\deg J$. For $1\le j\le l$ define $B(J,j)$ by
\[
             Fv=y^{l-j}w,\qquad Jw=0.
\]
We denote the cyclic quotient $\Z[y]/(J)$ by $\mathcal L(J)$, allowing any monic divisor of $yEF$, and write $\mathbf1=\mathcal L(y)$. Monic division first in $v$ and then in $w$ gives unique coordinates in $v,\ldots,y^{f-1}v,w,\ldots,y^{l-1}w$. The relations give $t^n=1$, and the submodule on $w$ and quotient on $v$ give rational character $\mathcal L(J)+\mathcal L(F)$, identifying lattices with their characters in such sums. Modulo $p$ the polynomials $F,J$ reduce to $y^f,y^l$. With $s=l-j$, the lists
\[
 (v,\ldots,y^{f-1}v,y^s w,\ldots,y^{l-1}w),\qquad
 (y^i w-y^{f-s+i}v)_{0\le i<s}
\]
form an integral basis by column subtraction and reordering. Modulo $p$ they are chains of lengths $f+j,s$ for $y$, omitting length zero.

These presentations occur in the classical classification of Heller and Reiner \cite{HR}. In the notation of list (L) of L\"otscher, MacDonald, Meyer and Reichstein \cite[\S12]{LMMR}, $g=t$ and $h$ generates the quotient of order $p$. Since $\sum_{i=0}^{p-1}g^{ip}$ acts as $F$, the presentation of $B(yE,j)$ for $j<p$ agrees with that of $M_{9,p-j}$ up to a sign on $w$. Killing the norm of the quotient gives $B(E,j)=M_{11,p-1-j}$ for $j<p-1$. At the endpoint $j=p-1$ we can eliminate $w$, giving $B(E,p-1)=\mathcal L(EF)=M_5$. Similarly $B(y,1)=\mathcal L(yF)=M_8$.

\subsection{Two choices of matching}

At $p=3$ the lattices $B(E,1)\oplus\mathbf1$ and $\mathcal L(yF)\oplus2\mathbf1$ both have rank nine and reduce to chains of lengths $7,1,1$. Their generator traces are $0$ and $3$, respectively, and both traces vanish at the cube. Section~\ref{sec:nine} gives the bases explicitly.

The direct generalization to $B(E,p-2)\oplus\mathbf1$ and $\mathcal L(yF)\oplus(p-1)\mathbf1$ preserves the trace difference but gives partitions $(f+p-2,1,1)$ and $(f+1,1^{p-1})$. Already at $p=5$ these are $(23,1,1)$ and $(21,1,1,1,1)$. The presentations above allow us to match the long chains one at a time by varying $j$. This gives
\begin{equation}\label{eq:long}
 \begin{aligned}
 U &= \mathcal L(F)\oplus p\mathbf1\oplus\mathcal L(E)\oplus
                   \bigoplus_{j=1}^{p-1} B(E,j),\\
 V_1 &= \mathcal L(F)\oplus p\mathbf1\oplus
                   \bigoplus_{j=1}^{p-1} B(yE,j).
 \end{aligned}
\end{equation}
For each $j$ the long length is $f+j$ on both sides. The short lengths in the last sums run from $0$ to $p-2$ and from $1$ to $p-1$, respectively, so the extra $\mathcal L(E)$ on the first side supplies the missing length $p-1$. Both lattices have rank $p^3$. The first character is $p$ times the regular character of $T$, and the second minus the first is $(p-1)\mathbf1-\mathcal L(E)$ since $\mathcal L(yE)$ has character $\mathbf1+\mathcal L(E)$.

There is a shorter matching in which the longest chain has length $f+p-2$. It recovers the rank-nine pair at $p=3$.
\begin{equation}\label{eq:short}
 \begin{aligned}
 P&=\bigoplus_{j=1}^{p-2}\bigl(B(E,j)\oplus\mathbf1\bigr),\\
 Q&=B(y,1)\oplus\bigoplus_{j=2}^{p-2}B(yE,j)\oplus(p-1)\mathbf1.
 \end{aligned}
\end{equation}
Here the long lengths run from $f+1$ to $f+p-2$. The other lengths are $1,\ldots,p-2$ with $p-2$ additional ones on the first side, and $2,\ldots,p-2$ with $p-1$ additional ones on the second. The middle sum for $Q$ is empty at $p=3$. Since each parenthesis in $P$ is rationally regular, the common rank is $D=(p-2)n$. As for the longer pair, the difference of characters is $(p-1)\mathbf1-\mathcal L(E)$. The trace of $\mathcal L(E)$ is $-1$ at powers prime to $p$ and $p-1$ at multiples of $p$. Sorting the chains in each pair identically proves \eqref{eq:pair}.

\subsection{The affine action}\label{sec:affine}

We now put either matching on the affine line. Let $H=\langle h\rangle\rtimes C$ act on $\F_p$ by translations and scalars, where $h$ translates by one and $C\le\F_p^\times$. For a nontrivial linear character $\theta$ of $C$ with values in $R^\times$, where $R=\Z_p$ or $\Z_{(p)}$ as appropriate, we use
\begin{equation}\label{eq:proj}
 e=\frac{1}{|C|}\sum_{r\in C}\theta(r)^{-1}r,\qquad
 W=RHe,\qquad B_0=R^D\otimes_R W.
\end{equation}
The relation $re=\theta(r)e$ for every $r\in C$ gives $e^2=e$, and nontriviality of $\theta$ gives augmentation zero. Thus $W$ is a projective $RH$-module on whose basis $h^i e$ the action of $H$ is the affine permutation action twisted by $\theta$. The all-ones matrix $J_p$ allows us to prescribe different actions on the two multiplicity spaces. We let $t$ act on $B_0$ by
\begin{equation}\label{eq:affine}
          T_0=Q\otimes I_p+\frac{P-Q}{p}\otimes J_p .
\end{equation}
Here $P,Q$ denote either pair in \eqref{eq:pair}. Over the fraction field $J_p/p$ projects onto the constant line, so the multiplicity spaces for this line and its sum-zero complement carry $P$ and $Q$, respectively. Thus $T_0^n=1$. The congruence $P\equiv Q\bmod p$ makes $T_0$ integral, and $J_p$ commutes with the twisted affine action.

When $p\mid j$ but $n\nmid j$, both traces in \eqref{eq:pair} vanish. For $p\nmid j$ only the sum-zero complement contributes, giving trace $p\theta(r)(\#\mathrm{Fix}(s)-1)$ at $(s,t^j)$ for an affine map $s$ with multiplier $r$. A map with $r\ne1$ has exactly one fixed point, so the only nonzero traces are $p(p-1)$ at the identity of $H$ and $-p$ at each nonzero translation. For $C=\F_p^\times$ these translations form one class with centralizer of order $p$. Thus
\begin{equation}\label{eq:diff}
 \chi_{B_0}(s,t^j)=\chi_1^H(s,t^j)-\chi_h^H(s,t^j)
                      \qquad(n\nmid j).
\end{equation}
For the special linear examples at odd $p$ we use \eqref{eq:long} with the quadratic character of the complement $K$ in Section~\ref{sec:sl}. Its values lie in $\Z_{(p)}$, which therefore suffices for $R$. In the solvable examples we shall need a faithful character of the scalar group.

\section{An integral action of order four}\label{sec:four}

At $p=2$ the affine line over $\F_2$ has no nontrivial multiplier. Passing to $\F_4$ restores the multiplier group, but the projection onto the constant line now has denominator four. Integrality in \eqref{eq:affine} would require two operators congruent modulo four. The following lemma shows why this leaves no room for a trace difference.

\begin{lemma}\label{lem:modfour}
If $A^4=B^4=I$ over $\Z_2$ and $B\equiv A\pmod4$, then $\tr A=\tr B$.
\end{lemma}
\begin{proof}
We compare the two actions up to free summands, whose generator trace vanishes. Since $B-A=4D$ with $D$ integral, telescoping gives an integral intertwiner
\[
 F=\frac14\sum_{i=0}^3 B^i A^{-i}
   =I+\sum_{j=0}^2(3-j)B^j D A^{-1-j},\qquad BF=FA .
\]
If $X$ is the common reduction, then $F$ induces the identity on $\ker(I+X^2)/\operatorname{im}(I+X^2)$. Indeed the reduction of $F-I$ is $\overline D X^{-1}+X^2\overline D X^{-3}$, which sends every vector fixed by $X^2$ into $\operatorname{im}(I+X^2)$. The reverse intertwiner $E$ has the same property.

By eventual periodicity modulo every power of two, $(EF)^{k!}$ and $(FE)^{k!}$ converge to idempotents. The intertwiners identify their images, since the composites are invertible there modulo two and hence integrally. It remains to compute the traces on the kernels.

On each kernel the quotient above vanishes because the idempotents induce the identity on it. As $I+X^2=(X-I)^2$, a block of $X-I$ of length $1,2,3,4$ contributes respectively $1,2,1,0$ to the dimension of this quotient. Thus only full blocks occur on the kernels. Lifts of their cyclic generators give free bases over $\Z_2[C_4]$ by the determinant test, so both remaining traces vanish.
\end{proof}

\subsection{Three multiplicity spaces}

Lemma~\ref{lem:modfour} applies to two operators whose fourth powers are the identity. We shall impose the fourth-power relation on a single operator with three coupled blocks. Its diagonal blocks need not themselves have fourth power one. Over $R=\Z_{(2)}$ we seek an $R[H\times T]$-lattice $P_4$ satisfying
\begin{equation}\label{eq:four}
  \chi_{P_4}(s,t^j)=2\chi_1^H(s,t^j)-\chi_h^H(s,t^j)
                \qquad (4\nmid j).
\end{equation}

With $B=C_2^2$ and $H=B\rtimes\langle r\rangle$ as in Section~\ref{sec:sl}, we specify the restriction to $H$ by means of two complementary idempotents.
\[
 e_0=(1+r+r^2)/3,\qquad e=1-e_0,\qquad
 P_4|_H=RH e_0\oplus(RH e)^9=RH\oplus(RH e)^8 .
\]
The rank is $76$, and the single copy of $RH e_0$ provides a line that the two larger blocks can share.

The three multiplicities become visible over $O=R[\omega]$, where $\omega^2+\omega+1=0$. For $e_i=3^{-1}\sum_{j=0}^2\omega^{-ij}r^j$, $i=0,1,2$, the summands $OH e_i$ have multiplicities $1,9,9$. On the basis $b e_i$, $b\in B$, the group $B$ acts by translation and $r$ by conjugating $b$ and multiplying by $\omega^i$.

Over the fraction field of $O$ each four-point space splits into lines spanned by $\sum_{b\in B}\chi(b)b e_i$ for the characters $\chi$ of $B$. We number the three nontrivial characters $\chi_l$ so that $r$ takes the line for $\chi_l$ to that for $\chi_{l+1}$, with indices modulo three. On the $19$-dimensional multiplicity space the accompanying scalar factors form $D_\omega=\diag(1,\omega I_9,\omega^2 I_9)$. Hence the prescription
\[
 t\big|_{\text{trivial }B\text{-weight}}=U_*=\diag(U_0,U_1,U_2),
 \qquad t\big|_{\chi_l}=D_\omega^l Y D_\omega^{-l}
\]
commutes with $H$. For integral matrices $U_i,Y$ the conditions for integrality in the original basis are
\begin{equation}\label{eq:p6}
 Y_{ii}\equiv U_i\bmod 4,\qquad Y_{ij}\equiv0\bmod 2\quad(i\ne j),
\end{equation}
where blocks have sizes $1,9,9$. In fact the entry block from $b'e_j$ to $b e_i$ is
\[
 \frac14\left(\delta_{ij}U_i+
       \sum_{l=0}^2\chi_l(bb'^{-1})\omega^{l(i-j)}Y_{ij}\right).
\]
For the diagonal blocks the sum of signs is $3$ or $-1$. Off the diagonal the scalar sum is zero at the identity and $2\omega^{l_0(i-j)}$ otherwise, where $\chi_{l_0}$ is the unique nontrivial character taking value one on $bb'^{-1}$. This proves necessity as well as sufficiency of \eqref{eq:p6}.

Our integer matrices are unchanged under simultaneous interchange of indices $1$ and $2$. The automorphism $\omega\mapsto\omega^2$ interchanges $e_1,e_2$ and fixes $e_0$, so the prescribed operator commutes with scalar conjugation on $O\otimes_R P_4$. It therefore preserves the fixed lattice $P_4$, since $O=R+R\omega$ and $O^{\mathrm{conj}}=R$.

\subsection{A change of basis on nine coordinates}

The required traces can be read off before we choose bases. At $t^j$ the three nontrivial $B$-weights contribute the same trace $\tr(Y^j)$, with signs summing to $3$ at the identity and $-1$ at $h$. For odd $j$ the target values in \eqref{eq:four} at these two elements are $24,-4$, so
\[
 \tr(U_*^j)+3\tr(Y^j)=24,\qquad
 \tr(U_*^j)-\tr(Y^j)=-4 .
\]
\noindent\begin{minipage}{\linewidth}
Thus the generator traces must be $3$ and $7$, while the target values $12,0$ at the square give a common trace of $3$. Within the fixed space of the square it suffices to replace two sign lines by two trivial lines.
\[
\begin{array}{lrrrrrr}
\toprule
 &\dim &+1&-1&\mathrm i&-\mathrm i&\tr(t^2)\\
\midrule
 U_* &19&7&4&4&4&3\\
 Y   &19&9&2&4&4&3\\
\bottomrule
\end{array}
\]
\end{minipage}

In this subsection $y=t-1$ and $F=y^2+2y+2$. With $\epsilon$ the sign line for $T$ and $I=\mathcal L(F)$ the two-dimensional lattice, let
\[
 L_-=\mathcal L((y+2)F),\qquad Z=3\mathbf{1}\oplus I.
\]
In the power basis in $y$ on each cyclic quotient, our first operator is given by
\[
 U_0=1,\qquad U_1=U_2=t\text{ on }L_-\oplus\epsilon\oplus Z.
\]
The eigenvalues in $L_-$ are $-1,\mathrm i,-\mathrm i$. Each $U_i$ has trace one at $t,t^2,t^3$. The choice of $Z$ supplies the missing traces $3,1,3$ to $L_-\oplus\epsilon$, whose three traces are $-2,0,-2$.

For $Y$ we want the rational character of $\mathbf{1}+2D+2Z$, where $D$ is a rank-four lattice with regular character. Before adding the two copies of $Z$ the generator traces are then $-3$ and $1$, with common trace $1$ at the square. The problem is to obtain the diagonal congruences in \eqref{eq:p6} with this change of trace.

The lattice $D$ has generators $v,\widetilde w$ and relations $Fv=y\widetilde w,\ y(y+2)\widetilde w=0$. This is $B(y(y+2),1)$ from the polynomial construction at $2$, namely $M_{9,1}$ in \cite{LMMR}, while $L_-$ is $M_5$. To compare $D$ with $L_-$ modulo four we want a basis beginning with the chain $v,yv,y^2v$. We complete this chain with $z=\widetilde w-yv$. The change of basis is unimodular, since $\widetilde w=z+yv$ and $y\widetilde w=y^2v+2yv+2v$ express both of the old vectors in the new basis. The action of $y$ is now given by
\begin{equation}\label{eq:p7}
 y^3v=-4v-6yv-4y^2v,\qquad yz=2v+2yv.
\end{equation}
The first relation follows from $(y+2)Fv=0$ and the second from $Fv=y\widetilde w$.

In $\mathbf1\oplus D_1\oplus D_2$, with $z_0$ spanning the fixed summand and $D_1,D_2$ copies of $D$, we add the \emph{same} fixed vector to the heads of both chains. Exchanging the two remaining vectors $z_1,z_2$ then puts the terms $2v_i+2yv_i$ of \eqref{eq:p7} in the opposite block. More precisely, let
\[
 w_0=z_0+z_1+z_2,\quad w_1=z_2,\quad w_2=z_1,\quad
 v'_i=v_i+z_0\quad(i=1,2).
\]
With $w_0$ first, the other eight basis vectors fall into the two groups $(v'_i,yv'_i,y^2v'_i,w_i)$. The change is unimodular since $z_0=w_0-w_1-w_2$ and $yv'_i=yv_i$. Inserting a separate copy of $Z$ at the end of each group gives the ordering $1,9,9$ for the matrix $Y$ of $t$. Swapping $D_1,D_2$ and the two copies of $Z$ interchanges the larger groups and fixes $w_0$.

The common coordinate $w_0$ now enters both relations for $yw_i$. Indeed \eqref{eq:p7} gives, modulo four for $i=1,2$,
\begin{equation}\label{eq:p8}
 \begin{aligned}
 y^3v'_i &\equiv 2yv'_i,\\
 yw_i &\equiv 2(v'_{3-i}+yv'_{3-i})-2(w_0-w_1-w_2),\\
 yw_0 &\equiv 2(v'_1+yv'_1+v'_2+yv'_2).
 \end{aligned}
\end{equation}
On the diagonal, the cubic relation agrees with that of $L_-$ modulo four and $yw_i$ contributes $2w_i\equiv-2w_i$, as required for the sign line. Together with the even off-diagonal terms this gives \eqref{eq:p6} for $1+y$, hence integrality in the original basis. Since the resulting operator has fourth power one, its inverse is integral as well.

It remains to check the traces away from $B$. For $j=1,2,3$ the trivial $B$-weight contributes the sum of the three linear characters of $H/B$, since each $U_i^j$ has trace one. This sum vanishes outside $B$, where the complement permutes the three nontrivial weights without fixed points. On $B$ the trace calculation above gives $(24,-4)$ for odd $j$ and $(12,0)$ for $j=2$ at the identity and a nonidentity element, respectively. Since the three nonidentity elements form one class with centralizer order four, the graph trace formula gives \eqref{eq:four}.

\subsection{The modulus and the square}

The relation with the corners of Eisele and Margolis \cite[Propositions~2.10 and 2.11]{EMK}, in their preprint numbering, is clearest on two grades. For the two surviving grades in the Klein four case the off-diagonal ideals are $4O,O$. Restricting \eqref{eq:p6} to a pair of grades and rescaling one by two takes $(2O,2O)$ to these ideals. Compression need not preserve the fourth-power equation. In \eqref{eq:p8} each pair has entries of valuation one in both directions. Making all upper blocks divisible by four by rescaling the three grades would require three distinct levels and leave a nonintegral reverse block. The dihedral defect-eight corner of their Proposition~2.11 has the linked triple $A+2B+4C,A+4B,A$, a different order.

Their Lemma~3.3 concerns involution lattices, and Propositions~3.4 and 3.6 use the involution in an element of order twice an odd number. Here the square has the same trace in both rows because replacing two sign lines by two trivial lines leaves the action of $t^2$ unchanged. The congruences \eqref{eq:p6} constrain the generator itself. The resulting lattice supplies the traces needed for induction to $G$ and gives no counterexample in $\Z A_4$.

\section{Removing the excess in special linear groups}\label{sec:roots}

We return to $G=\SL_N(\F_q)$ and the classes of Section~\ref{sec:sl}. For $p=2$ we have the $R[H\times T]$-lattice $P=P_4$ and $D=8$, while for odd $p$ we use $P=M_R^H(1)\oplus B_0$ and $D=p^3$ from the long pair of Section~\ref{sec:cyclic}. In each case $P|_H\simeq RH\oplus(RHe)^D$ and $\eps(e)=0$, where $\eps$ denotes augmentation. By \eqref{eq:four}, \eqref{eq:diff} and Section~\ref{sec:induce}, $B_1=\mathcal I_a(P)$ satisfies \eqref{eq:excess} with $\Theta=2\chi_a-\chi_c$.

On $H$ itself the short blocks would already prevent the required splitting. Inflating a nontrivial complement character selected by $e$ gives a simple whose multiplicity space in $P$ carries $U_1$ at $2$ and $\mathbf1\oplus U$ at odd $p$, up to inverse duality. In the latter case the translates $h^i e$ have the same image, so summing the columns of each affine block in \eqref{eq:affine} recovers $U$ before reduction. All these blocks are short. In $G$ the root subgroup $X$ provides orbits of length $n$ on its nontrivial weights. Each orbit gives a free module, leaving only the fixed space $S^X$ to control.

\begin{lemma}\label{lem:root}
For a nontrivial simple $k\SL_N(\F_q)$-module $S$ in characteristic $p\ne q$, where $q$ is prime and $N\ge3$,
\[
             \dim S^X\le\frac{N(N-1)-1}{q+1}\dim S .
\]
\end{lemma}
\begin{proof}
We compare the fixed spaces of root groups along the edges of the graph in which distinct $X_{ij}$ are adjacent if they share a row or a column. This graph is connected, since two rows can be joined through a column different from both row indices. For adjacent roots $X_1,X_2$ their product is an additive plane. The copy of $\mathrm{SL}_2(\mathbb F_q)$ acting on the two unshared coordinates normalizes the plane and is transitive on its nonzero characters, by the natural or dual action and primality of $q$. The plane acts semisimply since $q\ne p$. Among its $q^2-1$ nontrivial characters, all of equal multiplicity, just $q-1$ kill the first root. Therefore
\[
 \dim S^{X_1}-\dim S^{X_1X_2}\le \dim S/(q+1).
\]
Along a spanning tree rooted at $X$ we intersect the fixed spaces, taking each parent before its children. At each step the current intersection lies in the parent's fixed space, so adjoining a child costs at most $\dim S/(q+1)$ dimensions. These elementary root groups generate $G$ by elementary row operations, so the final intersection is $S^G=0$. Summing over the edges gives the claim.
\end{proof}

For the trivial simple $eS=0$ and $d_S(B_1)=1$. For any other simple, let $X$ act on the target of $\Hom_{kH}(\overline P,S)$, which is possible since $X$ centralizes $H$. Under $tf=afD_P^{-1}$ every nontrivial $X$-weight moves in an orbit of length $n$ by the multiplier on $X$. Transporting a basis around the orbit gives a free $kT$-module since $t^n=1$. Hence
\[
 d_S(B_1)\le\dim S^X+D\dim e(S^X)
     \le (1+D)\frac{N(N-1)-1}{q+1}\dim S .
\]
At $p=2$ the last coefficient is $9\cdot41/374=369/374$, and for odd $p$ the choice of $q$ again makes it less than one. Thus Proposition~\ref{prop:remove} removes the excess for both pairs of classes in Section~\ref{sec:sl}.

The solvable groups needed for the order classification will use a different source of free blocks (Section~\ref{sec:sol}). For the special linear groups we can still reduce the field size and the dimension, and at order nine we can separate a third class to obtain the coefficients needed in Section~\ref{sec:fusion}.

\subsection{Smaller fields and a linear dimension bound}\label{sec:smaller}

The root estimate costs a factor of $N(N-1)$ in the field size, while the permutation estimate requires many copies of every residue. We can remove the dependence on $N$ in the first estimate and use just two blocks of $p$ entries for the second.

Grouping the root subgroups in Lemma~\ref{lem:root} by row and column replaces the fraction there by $4/q$. Indeed, enlarging $X_{12}$ to the whole first row of root groups costs at most
\[
   \frac{q^{N-2}-1}{q^{N-1}-1}\dim S<\frac{\dim S}{q},
\]
since $\SL_{N-1}(\F_q)$ is transitive on nonzero characters of that row. Adjoining $X_{23}$ with parent $X_{13}$ and then $X_{21}$ with parent $X_{23}$ costs at most $\dim S/(q+1)$ at each step. Passing from $X_{21}$ to the first column costs less than another $\dim S/q$. The row and column generate $G$, since commutators give all the other roots. Thus $q>4(1+D)$ suffices when the required roots of unity exist. For instance, the order-four construction works over $\F_{37}$ with $\zeta=6$. The three-class calculation in Section~\ref{sec:nine} works over $\F_{73}$ with any primitive ninth root. The weight calculations use only the exponent lists.

\paragraph{Two blocks of size $p$.}
For every odd prime $p$ the two-class conclusion of Theorem~\ref{th:rows} holds in every dimension $N\ge2p+2$, over any prime field with $q\equiv1\bmod p^2$ and $q>4(1+(p-2)p^2)$. The first two diagonal entries give the root multiplier of order $p^2$. We can therefore use only $p$th roots of unity in the remaining positions and distinguish the classes by a calculation modulo $p$.

With $\mathcal D=(0,1,\ldots,p-1)$ the two lists are
\[
 A=(1,-1,\,p\mathcal D,\,0^p),\qquad C=(1,-1,\,p\mathcal D,\,p\mathcal D),
\]
where $0^p$ denotes $p$ zeros and any extra zeros go just after the first two entries. The sums are zero modulo $p^2$, and the numbers of zeros differ by $p-1$. The affine group of Section~\ref{sec:sl} acts on the last $p$ positions, with the position indexed by zero reserved for the determinant correction. Since the multiplier $\zeta^2$ on $X_{12}$ has order $p^2$, the estimate $4/q$ applied with the short pair proves the local test at $p$. Away from $p$ we need nonnegative signed weight fractions, with strict positivity at zero.

The essential count involves only the two blocks of length $p$. For $2p$ given weights in $\F_p$, let $W$ be twice the distribution of their dot product with a uniform permutation of $(\mathcal D,0^p)$ minus the distribution obtained from $(\mathcal D,\mathcal D)$. We claim that $W$ is nonnegative and $W(0)>0$, with just one exception to strictness, at $p=3$ with two copies of each residue.

A uniform partition of the positions into two sets of size $p$ allows us to average over the two sets independently. For a fixed nontrivial additive character of $\F_p$ let $x,y$ be its mean values on the two dot products with independent uniform permutations of $\mathcal D$. Both means are real and independent of the character, since multiplication by a nonzero scalar permutes $\mathcal D$. Inversion at zero gives $-\beta\le x,y\le1$ with $\beta=1/(p-1)$. A constant set has mean one, while a set whose weights have nonzero sum has mean zero by translation of $\mathcal D$.

For the first list each set carries the zeros with probability $1/2$. The signed transform at each nonzero frequency, conditional on the partition, is
\[
             U=x+y-xy=1-(1-x)(1-y).
\]
Since $U\le1$, inversion gives nonnegative mass $(1-\mathbb E U)/p$ at each nonzero residue. At zero the mass is $(1+(p-1)\mathbb E U)/p$, so strict positivity amounts to $\mathbb E U>-\beta$.

If the total weight sum is nonzero, at least one mean vanishes, giving $U\ge-\beta$. The inequality is strict on average if some value occurs at least $p$ times, for then a constant set is possible and gives $U=1$. Otherwise there are at least three distinct values. With one position of each of three such values held in reserve, any $p-1$ further positions admit three completions with distinct sums. At least one sum differs from both zero and the total, making both means vanish.

When the total is zero, $U$ vanishes unless both set sums vanish. A constant set again gives $U=1$, and for two nonconstant sets we always have $U\ge-2\beta-\beta^2$. Thus it suffices to show that the probability of two nonconstant sets with zero sums is less than
\begin{equation}\label{eq:splitthreshold}
                \frac{\beta}{2\beta+\beta^2}=\frac{p-1}{2p-1}.
\end{equation}
For $p=3$ a nonconstant triple of sum zero contains all three residues. Two such triples require two copies of each residue and then occur with probability $8/\binom63=2/5$, exactly the threshold. Each triple has mean $-1/2$ since its dot product with a permutation of $\mathcal D$ never vanishes. Thus $U=-5/4$ on these partitions and $U=0$ on the others, giving $\mathbb E U=-1/2$ and $W(0)=0$ for this multiset alone.

\paragraph{Bounding the probability of a zero sum.}
For $p\ge5$ we bound this probability by counting pairs of unequal weights. If some value occurs more than $2p-4$ times, one set has at most one exception to this value and cannot be both nonconstant and of sum zero. Otherwise some union of whole value classes has size $m$ between $4$ and $p$. Indeed, a class of size at least four or its complement will do. If all classes have size at most three, the first partial sum of their sizes reaching four is at most six, so the smaller side of the resulting split suffices.

A uniform perfect matching of the $2p$ positions followed by independent fair choices of one endpoint of each pair gives a uniform partition into two sets. Conditional on the matching, the difference of the two sums is a sum of $J$ independent signed nonzero differences, where $J$ counts the unequal pairs. With one term it cannot vanish, and with two the probability is at most $1/2$. With three it is at most $1/4$, since two different sign choices for two nonzero terms can agree only at zero. For four or more terms the bound is $3/8$. Indeed the sum of the squared point masses for two terms is at most $(1/2)^2+2(1/4)^2=3/8$, so Cauchy--Schwarz gives the bound for two such distributions after conditioning on all remaining terms. Thus the probability in question is at most
\[
              \frac{3+5\Pr(J=0)+\Pr(J=2)}{8}.
\]

Every pair crossing from the selected $m$ positions to their complement has unequal weights. If $L$ counts the crossing pairs, then $J\ge L$. Counting these pairs and matching the remaining positions internally gives, for feasible $i$ and $P_i=\Pr(L=i)$,
\[
 P_i=\frac{\binom mi\binom{2p-m}i i!\,(m-i-1)!!(2p-m-i-1)!!}{(2p-1)!!},
 \qquad (-1)!!=1.
\]
Since each internal pair uses two positions, the number $L$ of crossing pairs has the same parity as $m$. For odd $m$ this rules out $J=0$ and forces $L=1$ when $J=2$, so $5\Pr(J=0)+\Pr(J=2)\le P_1$. For even $m$ the corresponding bound is $5P_0+P_2$. Each of $P_0,P_1,P_2$ decreases weakly as $m$ increases by two up to $p$ within the admissible parity. Indeed the ratio is
\[
 \frac{(m+2)(m+1)(2p-m-i)}
      {(2p-m)(2p-m-1)(m+2-i)}\le1,
\]
since $u(u-1)/(u-i)$ is increasing for $u\ge4$ and $i=0,1,2$. Thus the largest upper bounds occur at the smallest admissible values of $m$, namely $5$ for odd $m$ and $4$ for even $m$. They are, respectively,
\[
 \frac{15}{(2p-1)(2p-3)},\qquad
 \frac{12p-9}{(2p-1)(2p-3)}.
\]
Both are less than $(2p-5)/(2p-1)$ for $p\ge7$, as required by \eqref{eq:splitthreshold}.

At $p=5$ the first bound suffices, leaving $m=4$. The two sides of sizes four and six cannot both be constant, since their values are disjoint and the total is zero. Given $L=0$ or $2$, a random internal pair on a nonconstant side is uniform among pairs on that side, so its probability of equality is at most $2/3$. For $L=0$ the probability that \emph{every} pair is equal is strictly less than $2/3$, as a value of multiplicity one prevents this and otherwise the equality probability for one pair is already smaller. Consequently
\[
 5\Pr(J=0)+\Pr(J=2)
 < (1+4\cdot 2/3)P_0+(2/3)P_2
 =\frac{11+24}{63}=\frac59.
\]
The probability of two nonconstant sets of sum zero is therefore less than $(3+5/9)/8=4/9$, as required by \eqref{eq:splitthreshold} for $p=5$.

To return to the full lists we condition on the positions carrying $1,-1$ and the extra zeros, marked before permutation. If $\delta$ is the difference of the weights at $1,-1$, the conditional signed distribution is the image of $W$ for the remaining weights modulo $p$ under $r\mapsto\delta+pr\bmod p^2$. This proves nonnegativity.

For strict positivity at zero it suffices to find one suitable placement of $1,-1$ among the $2p+2$ positions left after assigning the extra zeros. We choose two weights congruent modulo $p$. If a residue occurs more than $p$ times we can choose two congruent even modulo $p^2$, giving $\delta=0$. There is one choice to avoid at $p=3$. Removing a pair from the largest class when the residue counts are $4,2,2$ would leave the exceptional multiset $0,0,1,1,2,2$ modulo three. A pair from a class of size two leaves counts $4,2,0$ instead.

These choices ensure $W(0)>0$, which suffices when $\delta=0$ modulo $p^2$. If $\delta\ne0$ modulo $p^2$, we need $W(-\delta/p)>0$. In this case no residue occurs more than $2p-2$ times among the remaining weights, even in the case $4,2,0$ just considered. Hence there are two disjoint pairs of unequal residues. A partition with one such pair in each set makes both means strictly less than one, since swapping the unequal weights changes the dot product. Thus $\mathbb E U<1$, giving positive mass at every nonzero residue. Since the chosen placement occurs with positive probability, the signed fraction at zero for the full lists is strictly positive. The local tests are now complete, and Sections~\ref{sec:global} and~\ref{sec:recover} give the required unit.

At $p=3$ the two extra positions make a quantitative difference. The exceptional six weights give $W(0)=0$, but for the full eight-coordinate lists modulo nine the minimum signed fraction at zero is $1/70$ (Section~\ref{sec:checks}).

\paragraph{Positive mass at every residue.}
The smaller lists need not give positive mass away from zero. A weight supported in one coordinate, for example, sees only the entries of the lists. For positive mass at \emph{all} residues for every weight nonconstant modulo $p$, a second choice works in dimension $N=20p^2+p$. Here $A$ contains twenty copies of each residue modulo $p^2$ followed by $p$ zeros, and $C$ replaces the final block by $p\mathcal D$. The ordering is as in Section~\ref{sec:sl}, and the short pair gives the same field bound as above.

Every nontrivial character sum over either list has modulus at most $p$. For a frequency $k\ne0\bmod p^2$ we may subtract a most frequent value from $k\mu$ without changing the phase, since both lists have sum zero. If only one nonzero entry remains, the character sum bound gives a mean phase of modulus at most $p/N$. If the number $r$ of nonzero entries satisfies $2\le r\le6p$, we condition on all but two of their positions. Deleting the $r-2$ exposed entries raises the bound on each nontrivial character sum to at most $7p$. On the remaining $M=N-r+2$ entries we subtract the diagonal from the product of the sums to bound the modulus of the conditional mean by
\[
                 \frac{49p^2+M}{M(M-1)}
                 \le\frac{70p^2}{(18p^2)^2}<\frac1{4p^2}.
\]
For $r>6p$ there exist $6p$ disjoint pairs of unequal entries of $k\mu$. A majority, if present, can be paired with minority positions. Otherwise pairing positions half a sorted list apart suffices, discarding a final unpaired position. We average over independent swaps of the sampled list values $u,v$ in these pairs. For difference $d\ne0$ the phase factor has modulus $|1+\exp(2\pi\mathrm i d(u-v)/p^2)|/2$. Conditional on the earlier pairs and on $u$, its mean square is at most $(1+13p/(N-12p))/2\le2/3$ by deletion from the character sum. Thus the mean phase has modulus at most $(2/3)^{3p}\le1/(4p^2)$ by successive conditioning. The latter inequality holds at three and improves with $p$.

For $\mu$ nonconstant modulo $p$ with just one exceptional entry modulo $p^2$, the signed counts follow directly from the lists and are positive everywhere. Otherwise primitive frequencies have $r\ge2$ and all others have $r\ge1$. Fourier inversion bounds every signed fraction below by
\[
 \frac1{p^2}\left(1-3\left(\frac{p^2-1}{4p^2}+\frac{p-1}{20p}\right)\right)>0.
\]
When $\mu$ is constant modulo $p$ the two distributions coincide, and after subtracting a constant we have $\mu=p\nu$. If $\nu$ is nonconstant modulo $p$, inversion modulo $p$ gives positive mass at zero since $(p-1)(1/(4p^2)+1/(20p))<1$. Otherwise the mass there is one.

\section{A worked example of order nine in ten dimensions}\label{sec:nine}

At order nine we can replace the coefficients $2,-1$ by $1,-1,1$ on three classes with a common cube. The two positive entries will allow us to prescribe arbitrary lists at powers of three in Section~\ref{sec:fusion}. We give the construction in ten dimensions and compute the exact minimum of the signed fixed fraction over the diagonal weight orbits used below. The parameters are
\[
  q=1009,\qquad G=\SL_{10}(\F_q),\qquad \zeta=337\in\F_q^\times.
\]
For $x\in(\res)^{10}$ put $d(x)=\diag(\zeta^{x_1},\ldots,\zeta^{x_{10}})$. We use the elements
\begin{equation}\label{eq:labels}
\begin{aligned}
 a &= d(1,2,4,5,7,8,\,0,0,0,0),\\
 c &= d(1,2,4,5,7,8,\,3,6,0,0),\\
 b &= d(1,2,4,5,7,8,\,3,6,3,6).
\end{aligned}
\end{equation}

Trial division up to $31$ proves that $q$ is prime. We have $\zeta^3=374$, $\zeta^6=634$ and $\zeta^9=1$. The exponent sums in \eqref{eq:labels} are $27,36,45$, so all three elements lie in $G$ and have order $9$. Their fixed spaces on $\F_q^{10}$ have dimensions $4,2,0$, respectively. This distinguishes the classes, although
\[
             a^3=c^3=b^3=\diag(374,634,374,634,374,634,1,1,1,1).
\]

\begin{proposition}\label{prop:nine}
For these elements there is a unit $u\in V(\Z G)$ of exact order nine with
\begin{equation}\label{eq:powers}
              \row(u^j)=[a^j]-[c^j]+[b^j]\qquad(j\in\Z).
\end{equation}
Its cube is rationally conjugate to $a^3$, and $u$ is not rationally conjugate to any group element.
\end{proposition}

For $\Theta=\chi_a-\chi_c+\chi_b$ the summand $\chi_b$ already comes from a graph lattice. At $3$ we need to realize the difference $\chi_a-\chi_c$ and then remove the excess. Two subgroups of $G$ serve these purposes.

Let $h=a^{-1}c$ and let $r$ interchange basis vectors $7$ and $8$, negate vector $9$ and fix the others. Then $\det r=1$, $|h|=3$, $rhr=h^{-1}$ and $H=\langle h,r\rangle\simeq S_3$. The element $a$ centralizes $H$, so $c=ah$ allows us to construct the difference on $H$. The root subgroup
\[
                X=X_{12}=\{I+zE_{12}:z\in\F_q\}
\]
centralizes $H$. Conjugation by either $a$ or $b$ multiplies $z$ by $\zeta^{-1}$. The resulting orbits on the nontrivial characters of $X$ will supply the regular $T$-summands.

\subsection{The weight calculation away from three}

Away from three the signed multiplicity now involves all three lists in \eqref{eq:labels}. Over an algebraically closed field $F$ of characteristic different from $3$, including characteristic zero, let $\xi\in F$ be a primitive ninth root. For a finite-dimensional $FG$-module $S$, write $m_j(x)$ for the multiplicity of the eigenvalue $\xi^j$ of $x$ on $S$ when $x^9=1$. All inequalities between multiplicities are in the ordinary integers or rationals.

\begin{proposition}\label{prop:weights}
For every such $S$ and every $j\in\res$,
\begin{align}
 m_j(a)-m_j(c)+m_j(b)&\ge 0,\label{eq:weak}\\
 m_0(a)-m_0(c)+m_0(b)&\ge \frac{23}{360}\dim_F S.\label{eq:strong}
\end{align}
\end{proposition}

\begin{proof}
As in Section~\ref{sec:sl}, we restrict to the group $D$ of matrices $d(x)$ with $\sum_i x_i=0$ in $\res$. Since $|D|=9^9$ and the characteristic differs from three, $S$ is a direct sum of $D$-weight spaces. Each weight is of the form
\[
                  d(x)\longmapsto \xi^{\mu\cdot x},
                  \qquad \mu\in(\res)^{10}.
\]
Testing coordinate differences shows that two vectors describe the same weight exactly when they differ by a constant vector. This also counts all $9^9$ weights. Every permutation of the diagonal entries is realized by conjugation in $G$, since we can correct a permutation matrix's determinant by a diagonal matrix centralizing $D$. These conjugations identify the weight spaces within each orbit, even when the characteristic divides $10!$.

For the exponent lists $A,C,B$ in \eqref{eq:labels} and a sorted list $\mu$ of ten residues, let $H_j(\mu,x)$ count the distinct arrangements $\nu$ of $\mu$ with $\nu\cdot x=j$ modulo $9$. The orbit size and signed counts are
\begin{align*}
 L(\mu)&=\frac{10!}{\prod_{i=0}^8 n_i!},\qquad n_i=\#\{k:\mu_k=i\},\\
 W_j(\mu)&=H_j(\mu,A)-H_j(\mu,C)+H_j(\mu,B).
\end{align*}
The $L(\mu)$ arrangements give distinct weights in one orbit. Indeed, two arrangements differing by a constant $c_0$ have equal coordinate sums, so $10c_0=0$ and hence $c_0=0$ modulo $9$. Thus $W_j(\mu)$ is precisely the signed multiplicity for one copy of the orbit. Translation by a constant preserves all three dot products. Subtracting one entry of a representative and sorting therefore allows us to test only lists beginning with zero, although this may test an orbit more than once.

The counts for shorter lists of equal length have the same definition. Partitioning the arrangements by their last entry gives a recurrence in which $x'$ omits the last entry $x_k$ of $x$,
\begin{equation}\label{eq:rec}
 H_j(\varnothing,\varnothing)=\mathbf 1_{j=0},\qquad
 H_j(\mu,x)=\sum_{m\in\operatorname{supp}(\mu)}
 H_{j-mx_k}(\mu\setminus\{m\},x').
\end{equation}
The sum runs over distinct possible last entries and deletes just one occurrence of $m$, regardless of its multiplicity. All subscripts are reduced modulo $9$.

For $\mu=(0,\mu_2,\ldots,\mu_{10})$ with $0\le\mu_2\le\cdots\le\mu_{10}\le8$, the recurrence gives the three counts entering $W_j$. Comparing each signed count with zero and $360W_0$ with $23L$ gives the following totals.
\[
\begin{array}{lr}
\toprule
\text{Quantity}&\text{Value}\\
\midrule
\#\{\mu\}=\binom{17}{8} &24\,310\\
\sum_\mu L(\mu)=9^{10}-8^{10}&2\,413\,042\,577\\
\text{Negative entries among }218\,790\text{ signed counts}&0\\
\#\{\mu:W_j(\mu)=0\},\ j=0,\ldots,8 &(0,55,55,1,55,55,1,55,55)\\
\min_\mu W_0(\mu)/L(\mu)&23/360\\
\bottomrule
\end{array}
\]
The first two totals count multisets with a prescribed zero and words containing at least one zero, respectively. For instance, seven zeros followed by $1,3,8$ give
\[
 (W_0,\ldots,W_8)=(46,88,88,73,88,88,73,88,88),\qquad L=720.
\]
Thus $46/720=23/360$ on this orbit. Multiplying the inequalities for one representative of each orbit by its weight-space dimension and adding proves \eqref{eq:weak} and \eqref{eq:strong}. Section~\ref{sec:checks} describes a second calculation of the same counts.
\end{proof}

\subsection{The integral correction at three}

To realize $\chi_a-\chi_c$ at three we use the short pair \eqref{eq:short} over $R=\Z_3$, with $k=\overline{\F}_3$. In rank nine one can see the common reduction directly in the bases.

With $y=t-1$ put
\[
 F(y)=\Phi_9(1+y)=(1+y)^6+(1+y)^3+1,\qquad
 E(y)=\Phi_3(1+y)=(1+y)^2+(1+y)+1.
\]
Each of the two $\Z[y]$-modules below has its own generators $v,w,z$. In this subsection $U$ and $V_1$ denote the matrices of $1+y$ for this rank-nine pair in the indicated bases.
\[
\begin{array}{cll}
\toprule
 &\text{Relations}&\text{Ordered integral basis}\\
\midrule
 U   & Fv=yw,\ Ew=0,\ yz=0 & v,yv,\ldots,y^5v,\ yw,\ w-y^5v,\ z\\
 V_1 & yFv=0,\ yw=0,\ yz=0 & v,yv,\ldots,y^6v,\ w,\ z\\
\bottomrule
\end{array}
\]
Monic division in the coefficient of $v$, then in those of $w$ and $z$, gives unique remainders. In the first module replacing $w,yw$ by $yw,w-y^5v$ is unimodular. The relation $yEF=(1+y)^9-1$ annihilates both modules, and modulo $3$ the two factors become $F=y^6$ and $E=y^2$. In the first basis $y$ now sends $y^5v$ to $yw$ and kills both $yw$ and $w-y^5v$. Thus $U\equiv V_1\pmod3$ in the given bases, with unipotent blocks of sizes $7,1,1$.

Over $\Q$, the submodule generated by $w,z$ in the first module and the quotient by it exhibit one cyclotomic constituent of each order $3,1,9$. In the second module the constituent of order three is replaced by two trivial lines, leaving the order-nine constituent and three trivial lines. The primitive ninth roots sum to zero, and their cubes sum to $-3$ since each primitive third root occurs three times and the two sum to $-1$. This gives
\begin{equation}\label{eq:cyclic}
\begin{array}{c|rrr}
 j\bmod 9&0&1,2,4,5,7,8&3,6\\ \hline
 \tr(U^j)&9&0&0\\
 \tr(V_1^j)&9&3&0
\end{array}
\end{equation}

The two traces at a generator differ although the reductions agree. This would be impossible at order three. For an operator $x$ with $x^3=1$, its trace is the number of length-one blocks minus the number of length-two blocks in its reduction.

Indeed, lifting a cyclic generator of a size-three block gives a map from $R[C_3]$ whose reduction is injective onto that block. A unit minor gives an $R$-split injection, so the coinduction argument of Proposition~\ref{prop:remove} splits off the regular summand. Its trace at the generator is zero. After all such summands have been removed, $(x-1)^2=0$ modulo $3$. Then $1+x+x^2=(x-1)^2+3x$ is divisible by $3$, and $(1+x+x^2)/3$ is an integral idempotent projecting onto the fixed lattice. This part supplies only trivial lines. The complement is a lattice over $R[X]/(1+X+X^2)$, a discrete valuation ring since translation by one gives an Eisenstein polynomial. It is torsion-free over this ring, as seen by tensoring with $\Q_3$, and hence free. Each rank-one summand over the ring reduces to a size-two block and has trace $-1$.

Returning to order nine, we combine the two matrices with a rank-three $H$-lattice to obtain the required trace difference in rank $27$. Let $W$ have $R$-basis $p_i$, $i\in\Z/3\Z$, with $h p_i=p_{i+1}$ and $r p_i=-p_{-i}$. This is induced from the sign line on $\langle r\rangle$, so
\[
                 W\simeq RH e,\qquad e=(1-r)/2.
\]
In particular $W$ is projective over $RH$, and $\Hom_{kH}(\overline W,k)=0$ because $e$ kills the trivial module. On $P=R^9\otimes_R W$, the group $H$ acts on $W$ and $t$ acts via the all-ones matrix $J_3$ of size three by the formula
\begin{equation}\label{eq:action}
         D_0=V_1\otimes I_3+\frac{U-V_1}{3}\otimes J_3.
\end{equation}
This matrix is integral by the common reduction and commutes with $H$. In characteristic zero $J_3/3$ projects onto the constant line, on which $H$ acts by sign. Its kernel affords the standard two-dimensional character of $S_3$ (unchanged by the sign twist). The two multiplicity spaces carry $U$ and $V_1$, respectively. In particular $D_0^9=1$.

Substituting the traces from \eqref{eq:cyclic} on the two constituents of \eqref{eq:action} gives the mixed traces of $P$. For $1\le j\le8$ these agree with $\chi_1^H-\chi_h^H$ by \eqref{eq:diff}. They vanish for $j=3,6$ and otherwise take the values $6,0,-3$ on the identity, transpositions and three-cycles. To add the remaining graph character we form
\[
 Y=\mathcal I_a(P),\qquad B_1=M_R(b)\oplus Y,\qquad C_1=RGe\otimes_R RT.
\]
Section~\ref{sec:induce} gives \eqref{eq:excess} with $D=9$, and only the line from $M_R(b)$ occurs for the trivial simple. For other simples the two multiplicity spaces are $S$ with operator $b$ and $\Hom_{kH}(\overline P,S)$ with operator $f\mapsto afD_0^{-1}$. Both act on $X$ with the same multiplier. The orbit argument of Section~\ref{sec:roots} and Lemma~\ref{lem:root} give
\[
 d_S(B_1)\le\dim S^X+9\dim e(S^X)
       \le 10\,\frac{89}{1010}\dim S=\frac{89}{101}\dim S.
\]
Proposition~\ref{prop:remove} therefore supplies $L_3$, while Proposition~\ref{prop:weights} gives the remaining local lattices and the strict fixed-space inequality. The global argument of Sections~\ref{sec:global} and~\ref{sec:recover} will now apply to Proposition~\ref{prop:nine} as well.

\section{Solvable groups of Fitting height three}\label{sec:sol}

In the special linear groups the root subgroups supply long orbits on multiplicity spaces. To do this in a solvable group we use translations and diagonal operators whose commutators are scalars. The commutator pairing bounds the proportion of exceptional weights away from $p$ and determines a fixed-space dimension at $p$. For example, at $p=3$ an element of order nine permutes $64$ coordinates over $\F_3$, fixing the index zero and moving the others in seven cycles. Translation by the fixed basis vector changes this element into an affine transformation whose translation part no change of origin can remove.

\subsection{The group}

For an odd prime $p$ we need an index set with one fixed point and full orbits elsewhere, together with a dual action having the same property. As before $n=p^2$ and the short pair has rank $D=(p-2)n$. Both actions come from the cyclotomic module $L$ of rank $N_0=p(p-1)$ given by
\[
 B=\Z/(p-1)\Z,\qquad L=B[X]/(\Phi_{p^2}(X)),\qquad
 M=|L|=(p-1)^{N_0}.
\]
Monicity makes $L$ free over $B$, and $2^{p-1}\ge p$ gives the size estimate $M\ge2^{N_0}\ge p^p\ge p^3>1+D$ needed below. Multiplication $A$ by $X$ has $A^n=1$, and $A^p-1$ is invertible because $\Phi_{p^2}(X)$ is $p$ modulo $X^p-1$ and $p$ is a unit in $B$. Every nonzero vector therefore has orbit length $n$. This holds also on $L^*=\Hom_B(L,B)$ under the contragredient action.

Let $\xi$ generate $\F_p^\times$. On the $\F_p$-space $V$ with basis $v_i$ indexed by $L$, set
\[
 X_xv_i=v_{i+x},\qquad Z_fv_i=\xi^{f(i)}v_i,\qquad av_i=v_{Ai}.
\]
The translations and diagonal operators generate a group containing the scalars $C=\{\xi^z I:z\in B\}$, namely
\[
 K=\{\xi^z X_x Z_f:z\in B,\ x\in L,\ f\in L^*\}.
\]
Here $|C|=p-1$. The coordinates are unique, since evaluation at $v_0$ recovers $x,z$ and evaluation at the other basis vectors then recovers $f$. The relation $Z_fX_y=\xi^{f(y)}X_yZ_f$ gives
\[
        (z,x,f)(w,y,g)=(z+w+f(y),x+y,f+g).
\]
In scalar exponents the commutator pairing on $K/C=L\oplus L^*$ is $f(y)-g(x)$. Evaluation on a free basis shows that this pairing is perfect, so $Z(K)=C$, $[K,K]=C$ and $|K|=|C| M^2$. Conjugation by $a$ fixes $C$ and acts on the two factors of $K/C$ by $A$ and its contragredient. Its cyclic group meets $K$ trivially by coprimality.

We write the additive group $V$ multiplicatively inside the semidirect product
\[
 G=V\rtimes(K\rtimes\langle a\rangle),\qquad
 h=v_0,\qquad H=\langle h\rangle\rtimes C,\qquad c=ha.
\]
The group has order $p^M |C| M^2 n$, which for the action on $64$ coordinates at $p=3$ gives $2^{13}3^{66}$. Since $a$ centralizes $H$, we have $c^p=a^p$ and both elements have order $n$. If $(v,ka^i)$ conjugated $a$ to $c$, its image modulo $V$ would commute with $a$, so the translation in the conjugate would be $(1-a)v$. Its coordinate at zero vanishes, whereas the corresponding coordinate of $h$ is one. The same argument separates $a^j,c^j$ when $p\nmid j$.

The successive derived subgroups are $V\rtimes K,V\rtimes C,V,1$, since $[C,V]=V$ and $[a,K]$ maps onto $K/C$. The normal series with factors $V,K,\langle a\rangle$ gives height at most three. Since faithfulness gives $C_G(V)=V$, a normal $p'$-subgroup would centralize $V$ and hence be trivial. In $G/V$ a normal $p$-subgroup would centralize $K$. Its projection to $\langle a\rangle$ would act trivially on $K/C$, which forces that projection to be trivial, and $K$ is a $p'$-group. The characteristic Sylow subgroups of a nilpotent normal subgroup now show that $F(G)=V$. Since $a$ does not centralize $K$, the quotient $G/V$ is not nilpotent. This proves height three.

\subsection{The exceptional weights away from the order}\label{sec:solweights}

Away from $p$ the exceptional weights are the $V$-weights fixed by $a^p$. We bound their share of a simple module $S$ of dimension $d$ over an algebraically closed field of characteristic zero or different from $p$. Suppose first that $V$ acts nontrivially. Its weight spaces exist by coprimality, and the trivial weight is absent by normality and simplicity. A primitive $p$th root identifies the weights with linear functionals on $V$.

For a nonzero weight $\lambda$, the stabilizer $K_\lambda$ meets $C$ trivially since nonidentity scalars move $\lambda$. Its image in $K/C$ is isotropic, as commutators belong to $C\cap K_\lambda$. For the count we compose the perfect pairing with a faithful complex character of $C$, irrespective of the characteristic of the module. This identifies the annihilator of a subgroup of order $l$ in $K/C$ with the character group of the quotient. Its order is $M^2/l$, so isotropy gives $|K_\lambda|\le M$.

In each $K$-orbit the fraction fixed by $a^p$ is at most $1/M$. Indeed, if the orbit contains a fixed weight $\lambda$, then $k\lambda$ is fixed precisely if $k^{-1}a^pka^{-p}\in K_\lambda$. Modulo $C$ the map on the left is an automorphism by the invertibility of $A^p-1$ and its dual counterpart. At most $|K_\lambda|$ cosets of $C$ qualify, giving at most $|C| M$ elements out of $|C| M^2$. The fibres of $k\mapsto k\lambda$ have equal size. Weight multiplicities are constant on the orbit even in characteristics dividing $|K|$.

Thus the total dimension $d_0$ on $a^p$-fixed weights satisfies $d_0/d\le1/M$. On all other weights $a$ and $c$ induce the same cycles of length $n$, and transport of a basis gives regular cyclic modules for each operator separately. Even if the full exceptional dimension contributes to the negative term, for every $\eta$ we have
\begin{equation}\label{eq:solbound}
 2b_\eta(a,S)-b_\eta(c,S)\ge \frac{d-d_0}{n}-d_0
               \ge\frac{d(M-1-n)}{nM}>0 .
\end{equation}

If $V$ acts trivially, $a$ and $c$ act alike and only strictness at $1$ over $\C$ remains to be checked. Since the translations $X_x$ and the modulations $Z_f$ generate $K$, a nontrivial action of $K$ gives a nontrivial weight for one of these abelian subgroups. The weight moves in a cycle of length $n$, so summing the translates of a nonzero vector in its weight space gives a nonzero $a$-fixed vector. The only possible exceptions to strict positivity at $1$ thus factor through the cyclic quotient $G/(V\rtimes K)$. This proves both conditions of Section~\ref{sec:framework}.

\subsection{The correction and its ranks}

At $p$ the commutator pairing controls the short blocks provided the scalar group acts faithfully on the part selected by $e$. Over $R=\Z_p$ the character $\xi^z I\mapsto\xi^z$ of $C$ lifts to a faithful $\theta:C\to R^\times$ by simple-root lifting for $X^{|C|}-1$. With the short pair \eqref{eq:short} in \eqref{eq:proj}--\eqref{eq:affine} and $g_0=|G|$, the relevant lattices are
\[
 Y=\mathcal I_a(B_0),\qquad B_1=M_R(a)\oplus Y,\qquad
 C_1=(RGe\otimes_R RT)^{p-2}.
\]
By \eqref{eq:diff} and Section~\ref{sec:induce} we have \eqref{eq:excess} for $\Theta=2\chi_a-\chi_c$. The ranks, including those required of the complement $L_p$, are as follows. The last column uses $d=\dim S$ and $r=\dim eS$.
\[
 \begin{array}{lrr}
 \toprule
 \text{Lattice}&\rank_R&\dim F_S\\
 \midrule
 W=RHe&p&\text{--}\\
 B_0&pD&\text{--}\\
 RGe&g_0/|C|&r\\
 Y&Dg_0/|C|&Dr\\
 B_1&g_0+Dg_0/|C|&d+Dr\\
 C_1&(p-2)ng_0/|C|&(p-2)nr\\
 L_p&g_0&d\\
 \bottomrule
 \end{array}
\]
Indeed the translates of $e$ on representatives of the cosets of $C$ give a basis of $RGe$, and $Y|_G=(RGe)^D$. To justify the subtraction in the last row we still have to find the free blocks.

\subsection{Free cyclic blocks at the prime of the order}

In characteristic $p$ the nontrivial $V$-weights used above disappear. The commuting unipotents in $V$ have a common fixed vector on a simple $kG$-module $S$, and normality makes the fixed space $G$-stable. Thus $S$ factors through $G/V$, where $C$ is central, so $e$ acts as zero or one. When $eS=0$ only the graph summand contributes to $F_S(B_1)$, giving $d_S(B_1)\le d$.

If $eS=S$, the relevant fraction is the dimension of the fixed space of the translation group $X=\{X_x:x\in L\}$ divided by $d$. Conjugating translations by $Z_f$ multiplies them by the scalar $\xi^{f(x)}$, which acts through the faithful reduction of $\theta$. As $f$ varies the twists exhaust the characters of $X$. Hence all $X$-weights occur equally often and $\dim S^X/d=1/M$ exactly. Evaluation as in Section~\ref{sec:induce} gives
\[
\begin{array}{ll}
 F_S(M_R(a))=S,&tv=av,\\
 F_S(Y)\simeq\Hom_{kH}(\overline B_0,S),& tf=afT_0^{-1}.
\end{array}
\]
Postcomposition by $X$ on the second space preserves $H$-linearity because $h$ acts trivially on the target and $C$ commutes with $X$. No commutation of $X$ with $h$ in $G$ is required. The two fixed dimensions are $d/M$ and $Dd/M$, the latter by evaluation on $e$ with target $S^X$. On both spaces $t$ conjugates $X$ by $A$, so the nontrivial weights move in full cycles. Only the two fixed spaces can contribute short blocks, giving
\[
            d_S(B_1)\le(1+D)d/M<d .
\]
Proposition~\ref{prop:remove} now removes the stated $C_1$ by comparing $RG$-tops with their $T$-action. This accounts for the last row of the table.

\section{Two prime divisors and prescribed negative entries}\label{sec:binary}

Let $p$ be an odd prime and $n=p^2$. In Section~\ref{sec:sol} the prime divisors of $p-1$ enter $|G|$ through both the scalar group $C$ and the index module $L$. At $p=7$, for instance, the index module alone has order $6^{42}$. To retain only $2$ and $p$ we take $L$ over $\F_2$ and restrict the scalars on the $\F_p$-space $V$ to $\{\pm1\}$.

The nonzero translations in $H$ now fall into $s=(p-1)/2$ pairs. We want a prescribed coefficient $-b$, $b\ge1$, on the class corresponding to each pair. Away from $p$ the estimate must allow for $s$ negative terms. At $p$ each copy of the short pair \eqref{eq:short} contributes $-1$ to all $s$ terms at once, so $b$ copies suffice. Writing $D=(p-2)n$ for the rank of the short pair and $N_0=p(p-1)$ as before, we choose the number $\rho$ of copies of the index module to satisfy both estimates,
\[
 L=\bigl(\F_2[X]/(\Phi_{p^2}(X))\bigr)^\rho,\qquad
 M=2^{\rho N_0}>\max\{1+bD,1+bsn\}.
\]
The map $A$ acts componentwise on $L$, and the scalar generator in $K$ is now $-I$. Thus
\[
 C=\{1,r_-\},\quad r_-=-I,\quad |C|=2,\quad
 |K|=2M^2,\quad |G|=2^{1+2\rho N_0}p^{M+2}.
\]
The perfect pairing and the argument for height three in Section~\ref{sec:sol} are unchanged. In the dihedral subgroup $H=\langle h\rangle\rtimes C$ of order $2p$, the elements $h^i$ for $1\le i\le s$ represent the nonzero translation classes. The elements $a,c_1,\ldots,c_s$, where $c_i=h^ia$, remain pairwise nonconjugate in $G$. Indeed $C_K(a)=C$ since $A$ and its contragredient fix only zero. A conjugator between two of the displayed elements must commute with $a$ after projection modulo $V$. It can only preserve or negate the translation coordinate at zero, since $(1-a)v$ contributes zero there. No two of $0,1,\ldots,s$ agree up to sign modulo $p$.

There are $s$ negative terms in $\Theta_b=(1+bs)\chi_a-b\sum_{i=1}^s\chi_{c_i}$. The fixed-weight count uses at most $2M$ of the $2M^2$ elements of $K$, so the argument of \eqref{eq:solbound} bounds each signed multiplicity for nontrivial $V$-action from below by
\[
   (d-d_0)/n-bs d_0\ge d(M-1-bsn)/(nM)>0 .
\]
For trivial $V$-action all operators agree. Thus Section~\ref{sec:solweights} again yields \eqref{eq:test} and strictness on nonlinear complex simples.

For the sign character of $C$ the projector in \eqref{eq:proj} is
\begin{equation}\label{eq:binary}
         e=\frac{1-r_-}{2},\qquad
         e^2=\frac{1-2r_-+r_-^2}{4}=e.
\end{equation}
Here $r_-$ is a group basis element, distinct from the coefficient $-1$. The denominator in \eqref{eq:binary} is $|C|=2$ for every odd $p$, giving $\rank_R RGe=g_0/2$ independently of the cyclotomic degree.

For $p\nmid j$ the trace in Section~\ref{sec:affine} is still $p(p-1)$ at the identity, $-p$ at nonzero translations and zero elsewhere. In $H$ each translation class $\{h^i,h^{-i}\}$ has centralizer order $p$, and powering by $j$ permutes these pairs. Thus each nonzero translation contributes to exactly one negative graph term with the required factor $p$. Since $s|H|=p(p-1)$, we obtain for $n\nmid j$
\[
 \chi_{B_0}(-,t^j)=s\chi_1^H(-,t^j)-\sum_{i=1}^s\chi_{h^i}^H(-,t^j).
\]
When $p\mid j$ both sides vanish, so $M_R(a)\oplus Y^b$ has the required traces off $G$. The central sign is faithful, so for $eS=S$ the total short dimension is at most $(1+bD)d/M<d$, while for $eS=0$ no blocks need be removed. Proposition~\ref{prop:remove} with $bD$ in place of $D$ splits off $C_1^b$.

With the full scalar group the same argument gives the two-class row $(1+b)[a]-b[c]$. In that case $\rho$ copies of the index module over $\Z/(p-1)\Z$ with $M=(p-1)^{\rho N_0}>1+bD$ suffice since $D\ge n$.

\subsection{Order four in a solvable group}\label{sec:even}

To use the lattice of Section~\ref{sec:four}, we need a copy of $A_4$ centralizing an element of order four. The additive group of $\F_4$ supplies the Klein four group, and its three nonzero scalars act transitively on the three involutions. This interchanges the roles of the characteristics in the preceding construction.

On $L=\F_3^2$ of size $M=9$, the map $A(i,j)=(-j,i)$ has $A^2=-1$. Every nonzero index therefore has orbit length four, also on the dual. With $\xi$ a generator of $\F_4^\times$, the operators on $V=\bigoplus_{i\in L}\F_4 v_i$ are
\[
 X_xv_i=v_{i+x},\qquad Z_fv_i=\xi^{f(i)}v_i,\qquad av_i=v_{Ai}
 \quad (x\in L,\ f\in L^*).
\]
The translations and diagonal operators generate $K=\{\xi^z X_xZ_f\}$ with scalar subgroup $C=\langle\xi I\rangle$. Since $a$ fixes $v_0$ and commutes with $C$, the affine group on this coordinate centralizes $a$. We again write $V$ multiplicatively in
\[
 G=V\rtimes(K\rtimes\langle a\rangle),\qquad
 H=(\F_4 v_0)\rtimes C,\qquad h=v_0,\qquad c=ha.
\]
The multiplication formula in Section~\ref{sec:sol} exhibits $K$ as a central extension of $L\oplus L^*$ by $C$ with perfect commutator pairing. Thus $|K|=3^5$ and $|G|=4^9\cdot3^5\cdot4$. The series with factors $V,K,\langle a\rangle$ gives height at most three.

To obtain equality we show that $F(G)=V$. Every nonidentity element of $\langle a\rangle$ moves a translation modulo $C$, whereas inner automorphisms of $K$ act trivially on $K/C$. Thus $K\rtimes\langle a\rangle$ acts faithfully on $V$, ruling out any nontrivial normal subgroup of odd order since it would centralize $V$. In $G/V$ a normal $2$-subgroup would centralize $K$ and hence act trivially on $K/C$. Faithfulness of $\langle a\rangle$ on $K/C$ forces such a subgroup into the $3$-group $K$. It follows that $F(G)=V$, and $G/V$ is not nilpotent since $a$ moves translations.

The element $a$ centralizes $H\simeq A_4$. We have $a^2=c^2\ne1$, and the zero coordinate of $(1-a)v$ again shows that $a,c$ are not conjugate. We verify the local tests for $2\chi_a-\chi_c$.

In characteristic different from two, a simple module of dimension $d$ on which $V$ acts nontrivially has only nontrivial $V$-weights. These are additive characters of $V$. No nonidentity scalar fixes one, since multiplication by $\xi^z-1$ is then surjective. Thus the stabilizer in $K$ injects into an isotropic subgroup of $K/C$ and has order at most $\sqrt{|K/C|}=9$. As $A^2-1$ is invertible, the count of Section~\ref{sec:solweights} bounds the dimension $d_0$ on weights fixed by $a^2$ by $d/9$. For each fourth root the signed multiplicity is at least
\[
               (d-d_0)/4-d_0\ge d/9.
\]
The estimate uses the partition into weights fixed by $a^2$ and the rest. Both summands are invariant under $a$ and $c$, since $h$ acts by scalars on the weight spaces. On every orbit of length four each operator has the regular character, by transporting a basis around the orbit. This also works in characteristic three.

If $V$ acts trivially then $c$ acts as $a$. Over $\C$ a nontrivial action of $K$ again supplies an $a$-fixed vector from an orbit of length four on the weights of the translations or the modulations. If both act trivially the simple is linear.

At two the identification of $H$ with the group of Section~\ref{sec:four} sends the three-cycle to $\xi I$ and the distinguished involution to $h$. For $B_1=\mathcal I_a(P_4)$ and $e=1-(1+\xi I+(\xi I)^2)/3$ in $RH$, with the three summands interpreted as group elements, \eqref{eq:four} gives the traces in \eqref{eq:excess} and the restriction has $D=8$. On a simple module $S$ in characteristic two, $V$ acts trivially and $C$ acts by a single character. If this character is trivial, $eS=0$ and the short dimension is at most $\dim S$.

For a nontrivial character of $C$ the bound is tight. Such a character is faithful, so the modulations permute the nine weights of $X=\{X_x:x\in L\}$ transitively and $\dim S^X=(\dim S)/9$. Since the $H$-action on $S$ factors through $C$, which commutes with $X$, postcomposition gives an $X$-action on $\Hom_{kH}(\overline P_4,S)$ with fixed subspace $\Hom_{kH}(\overline P_4,S^X)$. The formula $tf=afD_{P_4}^{-1}$ gives $tX_xt^{-1}=X_{Ax}$ on this space of maps, so every nontrivial weight lies in a cycle of length four. Only the fixed subspace can contribute short blocks, and $P_4|_H\simeq RH\oplus(RHe)^8$ gives
\[
 d_S(B_1)\le\dim S^X+8\dim e(S^X)=9\dim S^X=\dim S.
\]
This is exactly the bound required by Proposition~\ref{prop:remove}. To see that equality holds, note that $a$ is unipotent on $S^X$ and so fixes a nonzero vector $v$ there. The nine translates $Z_fv$ belong to distinct $X$-weights and span a space stable under $K$ and $a$, so simplicity gives $\dim S=9$. Of the $81$ dimensions of the multiplicity space, the moving weights account for $72$, giving $18$ full blocks.

On the line $S^X$ the group $H$ acts by a nontrivial character of $C$. Passing to the $B$-coinvariants of $P_4$, with $B=\F_4v_0$, amounts to summing the translation coordinates. By the formula following \eqref{eq:p6} this gives $U_*$ before reduction. Thus on the corresponding Hom space $t$ acts by the inverse transpose of $U_1$ or $U_2$ modulo two. The lengths $3,2,1,1,1,1$ from Section~\ref{sec:four} account for all nine dimensions of the fixed weight. Every full block from the moving weights is needed, since \eqref{eq:blocks} calls for exactly $18$ and $81-18\cdot4=9$.

\section{One integral regular lattice}\label{sec:global}

At every prime we now have a lattice whose restriction to $G$ is regular. Even if we take the standard lattice at almost all primes, the intersection inside the rational module need only be a locally free ideal of $\Z G$. To avoid having to determine its class, we shall move the local lattices equivariantly before choosing a common rational generator.

The argument applies to any cyclic order $n$. We assume that the local lattices have the character of a rational double action $U$ regular on $G$, and that every nonlinear complex simple occurs in its $T$-fixed space after extension to $\C$. This is where we use the strict multiplicity inequality of Section~\ref{sec:framework}. Linear characters may be absent from the fixed space.

With $U|_G$ identified with $\A=\Q G$, the action of $t$ is right multiplication by $v\in\A$ with $v^n=1$. We work in $\A_\ell=\Q_\ell G$ with order $\Lambda_\ell=\Z_\ell G$, completing the local lattices where necessary. Equality of characters and scalar descent as in Section~\ref{sec:framework} identify the rational span of $L_\ell$ over $\Q_\ell$ with $\Q_\ell\otimes_\Q U$ over $\Q_\ell\Gamma$. In these coordinates a regular generator gives an isomorphism by right multiplication, so $L_\ell=\Lambda_\ell q_\ell$ for some $q_\ell\in\A_\ell^\times$. Stability is equivalent to
\begin{equation}\label{eq:local}
                         q_\ell v q_\ell^{-1}\in\Lambda_\ell .
\end{equation}
In fact $(xq_\ell)v=x(q_\ell v q_\ell^{-1})q_\ell$, and $v^n=1$ gives inverse stability.

\subsection{The centralizer and the local lattices}

Left multiplication of $q_\ell$ by a unit of $\Lambda_\ell$ merely changes the generator of $L_\ell$. To eliminate the last diagonal factor in a matrix decomposition of $q_\ell$ we shall multiply on the right by a unit commuting with $v$. Such units arise from the averaging idempotent
\[
                      e_0=\frac{1}{n}\sum_{j=0}^{n-1}v^j.
\]

Right multiplication by $e_0$ projects onto $U^T$. If $e_0$ vanishes in a simple rational component, $\A e_0$ misses every complex simple belonging to it. All such simples must therefore be linear by the fixed-space hypothesis. The component becomes commutative over $\C$ and hence is already commutative over $\Q$, so we can replace $q_\ell$ there by $1$ without changing \eqref{eq:local}. In each remaining component $ve_0=e_0v=e_0$, so every element
\[
             c=1-e_0+c_0,\qquad c_0\in(e_0\A_\ell e_0)^\times,
\]
commutes with $v$. Right multiplication by $c$ gives a $\Gamma$-isomorphism from $L_\ell$ to $L_\ell c=\Lambda_\ell q_\ell c$. The two lattices may occupy different positions in $\A_\ell$, but $q_\ell c$ and $q_\ell$ give the same integral conjugate of $v$ in \eqref{eq:local}.

In a rational Wedderburn decomposition $\A\simeq\prod_i M_{m_i}(D_i)$ the $D_i$ are division algebras finite-dimensional over $\Q$. For each remaining component we use a basis over $D_i$ in which $e_0$ is diagonal with ones followed by zeros, the first entry being one. For positions $i\ne j$ in a matrix factor let $E_{ij}(z)$ have entry $z$ there and all other entries zero. We extend an elementary matrix $1+E_{ij}(z)$ by the identity in the other factors.

\begin{lemma}\label{lem:elementary}
After a right multiplication as above, $q_\ell$ is a product of elementary matrices in the fixed rational matrix positions, with entries in the corresponding $D_i\otimes_\Q\Q_\ell$.
\end{lemma}
\begin{proof}
It suffices to treat one remaining rational factor $M_m(D)$. For $m=1$ the idempotent is $1$ and $v=1$ on this component, so we may make the corresponding component of $q_\ell$ the identity. For $m\ge2$ the algebra $D\otimes_\Q\Q_\ell$ is a corner of the semisimple algebra $\A_\ell$, hence a product of matrix rings $M_s(K)$ over division rings $K$. We may work separately in each such factor by using entries zero in the others.

In $M_{ms}(K)$ the allowed elementary matrices include every single-entry transvection between different blocks of size $s$. For distinct positions $i,j$ in the same block a position $k$ outside it gives the missing transvection by the identity
\[
       [1+E_{ik}(z),1+E_{kj}(1)]=1+E_{ij}(z),
       \qquad [x,y]=xyx^{-1}y^{-1}.
\]
Consequently elementary row additions suffice to reduce any invertible matrix over $K$ to diagonal form. If a pivot vanishes we can first add a row to make it nonzero. For a pivot $d$ the left multiplier that clears the entry $a'$ is $-a'd^{-1}$, since $a'+(-a'd^{-1})d=0$.

To concentrate the diagonal factor in the first coordinate we must keep track of multiplication in $K$. On a pair of coordinates, for $z\in K^\times$ let
\[
 w(z)=(1+E_{12}(z))(1-E_{21}(z^{-1}))(1+E_{12}(z)).
\]
Then $w(z)w(-1)=\diag(z,z^{-1})$. Thus on the first and any later coordinate we may write
\[
              \diag(a',b')=\diag((b')^{-1},b')\,\diag(b'a',1).
\]
Since the first factor is a product of transvections, each step leaves only $b'a'$ in the first position of the chosen pair. Iterating gives an elementary product followed by a unit supported on the first coordinate, where $e_0$ acts as the identity. On recombining the factors these last units therefore give a single unit in the extended corner. Right multiplication by its inverse proves the lemma.
\end{proof}

\subsection{Simultaneous approximation}

The local factorizations now use the same rational matrix positions. We can approximate the entries of the elementary factors simultaneously while keeping the product and its inverse integral outside a finite set of primes.

\begin{proposition}\label{prop:integral}
There is $q\in\A^\times$ such that $w=qv q^{-1}$ belongs to $\Z G$.
\end{proposition}
\begin{proof}
We use a $\Q$-basis of each $D_i$ and the matrix coordinates in which $e_0$ is diagonal. Let $\Pi$ be a finite set containing the prime divisors of $n$ and all primes occurring in the denominators of the group coordinates of $v$ and of the off-diagonal $E_{ij}(z)$ for these basis elements $z$. For each $\ell\in\Pi$, Lemma~\ref{lem:elementary} gives an elementary product representing the modified $q_\ell$.

Concatenating these products gives a common sequence of positions. Each factor retains its entry at the prime for which it was chosen and has entry zero at every other prime in $\Pi$, where it becomes the identity. The ring $\Z[1/\ell:\ell\in\Pi]$ is dense diagonally in $\prod_{\ell\in\Pi}\Q_\ell$. Indeed a common denominator supported on $\Pi$ clears all negative valuations, and the Chinese remainder theorem approximates the numerators to arbitrary prescribed precisions. Applying this to the coordinates in the chosen bases and using continuity of multiplication gives a single rational elementary product $q$ arbitrarily close to all the modified $q_\ell$.

Conjugation is continuous and $\Lambda_\ell$ is open in $\A_\ell$, so a sufficiently close approximation satisfies \eqref{eq:local} at every $\ell\in\Pi$. In fact, for the modified $q_\ell$ we may require $q q_\ell^{-1}\in\Lambda_\ell^\times$, since this group contains $1+\ell\Lambda_\ell$. Then $\Lambda_\ell q=\Lambda_\ell q_\ell$. Outside $\Pi$ the choice of denominators makes $v$ and every elementary factor integral, as well as the inverse of each factor since $E_{ij}(z)^2=0$. Hence every rational coefficient of $qv q^{-1}$ is integral at every prime and belongs to $\Z$.
\end{proof}

In the original coordinates $\Z Gq\subseteq\Q G$ is now a regular lattice stable under the cyclic action, since
\[
                    (xq)v=x(qvq^{-1})q\qquad(x\in\Z G),
\]
and $v^n=1$ gives inverse stability. Thus $\Lambda_\ell q$ may differ from the original $L_\ell$, but the single generator $q$ works at every prime. Here $q$ denotes the change of basis, independently of any field size.

\section{Recovery of the units and higher powers}\label{sec:recover}

To read the partial augmentations from the double action, we must account for the inverses in the graph convention. Relative to the generator of Proposition~\ref{prop:integral}, $t$ acts by right multiplication by $w$, so the unit we seek is $u=w^{-1}$. The entry of $u^j$ at $s^G$ then comes from the trace at $(s^{-1},t^{-j})$.

\begin{proof}[Proof of Theorem~\ref{th:rows} and Proposition~\ref{prop:nine}]
Applying Proposition~\ref{prop:integral} to the local constructions of Sections~\ref{sec:roots} and~\ref{sec:nine} gives $w\in\Z G$ with $w^n=1$, so $u=w^{n-1}$ is integral. For $\alpha\in\Q G$ the coefficient of $y$ in $s^{-1}y\alpha$ is $\alpha_{y^{-1}sy}$. In summing these diagonal entries over $y\in G$ we count each conjugate of $s$ exactly $|C_G(s)|$ times, so for $\alpha=u^j$ we obtain
\begin{equation}\label{eq:recovery}
 |C_G(s)|\eps_s(u^j)=\tr(y\mapsto s^{-1}yu^j)
       =\Theta(s^{-1},t^{-j}),\qquad
 \row(u^j)=\sum_x\alpha_x[x^j].
\end{equation}
For the two constructions this gives \eqref{eq:row} and \eqref{eq:powers}, respectively, and the sum of the entries shows that $u$ is normalized. At $j=1$ the negative entry rules out rational conjugacy to a group element. At $j=p$ the row is $[a^p]$ with $a^p\ne1$, so $u$ has exact order $p^2$.

Since the representatives have a common $p$th power, all the graph characters coincide on $G\times\langle t^p\rangle$. Their coefficients sum to one, so the rational restriction is isomorphic to that of $M_\Q(a)$. Such an isomorphism is right multiplication by a unit $\gamma\in\Q G$. Intertwining the actions of $t^p$ gives $u^{-p}\gamma=\gamma a^{-p}$, proving the assertion about $u^p$.
\end{proof}

The examples of Theorem~\ref{th:rows} also work in $\PSL_N(q)$. For $p=2$ the center is trivial since $\gcd(7,372)=1$. For the original odd-prime lists all distinct eigenvalues of $a$ have equal multiplicities and the multiplicities for $c$ are unequal. In the two-block construction of Section~\ref{sec:smaller} with $r$ extra zeros the largest multiplicities are $p+1+r$ and $2+r$, respectively. Scalar multiplication preserves this distinction. Thus the classes remain distinct modulo the center and $a^p$ remains nonscalar. Partial augmentations in the quotient are the sums over classes mapping to each quotient class, so the negative entry and exact order survive.

To raise the order without changing the coefficients, for $d>2$ we pass to $G_d=G\times\langle z\rangle$ with $|z|=p^d$. The unit $uz$ has order dividing $p^d$ and projects to $z$ under augmentation on $G$, so its order is $p^d$. The new row has the old coefficients on the classes with second coordinate $z$. A rational conjugacy to a group element would project to one for $u$.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Appendix~\ref{app:prime} proves the assertion at $d=1$, and Theorem~\ref{th:rows} gives the counterexamples at $d=2$. For $d>2$ it remains to embed the preceding direct product in a special linear group without fusing the two supported classes. Since $p\nmid q$, some finite extension $\F_{q^k}$ contains an element $\lambda$ of order $p^d$. We use the embedding
\[
        (g,z^i)\longmapsto\diag(g,\lambda^i,\lambda^{-i})
                            \in\SL_{N+2}(\F_{q^k}).
\]
Injectivity of the induced group ring map preserves the order of the unit. Since the two eigenvalue multisets remain distinct on adjoining the same two entries to both, the negative partial augmentation survives as well.
\end{proof}

One extra coordinate in fact suffices, independently of $d$. For $d>2$ we obtain every dimension at least $8$ for $p=2$ and at least $2p+3$ for odd $p$, over suitable prime fields. Starting in dimension $N=7$ or $2p+2$, respectively, as in Section~\ref{sec:smaller}, we can absorb one scalar into the original block because $p\nmid N$. Applying the argument of Section~\ref{sec:sl} to $\Phi_{p^d}(L!)$ gives a prime $q\equiv1\bmod p^d$ large enough for the initial construction. For $\lambda\in\F_q^\times$ of order $p^d$ the embedding becomes
\[
             (g,z^i)\longmapsto\diag(\lambda^i g,\lambda^{-Ni})
                                     \in\SL_{N+1}(\F_q).
\]
Since $p\nmid N$, the last entry determines $z^i$. The two eigenvalue multisets undergo the same scaling and adjunction, so they remain distinct. Appending any number of fixed coordinates preserves the distinction.

\begin{proof}[Proof of Theorems~\ref{th:sol} and~\ref{th:even}]
Sections~\ref{sec:sol} and~\ref{sec:binary} supply the local tests used in Section~\ref{sec:global}. Applying \eqref{eq:recovery} gives \eqref{eq:row} in the two-class cases (including Section~\ref{sec:even}) and
\[
       \row(u^j)=(1+bs)[a^j]-b\sum_{i=1}^s[c_i^j]
\]
in the odd-prime sign construction. In each case the common $p$th power is $a^p\ne1$, so the same restriction argument gives exact order $p^2$ and rational conjugacy of $u^p$ to $a^p$. The negative classes in the binary case are distinct by Section~\ref{sec:binary}.

Taking the direct product with $\langle z\rangle$ preserves the coefficients, the prime divisors and Fitting height three. In the case $p=2$, taking $r+1$ direct factors of the order-four example with the product of the units gives an entry $-2^r$ on the class with one $c$ and $r$ copies of $a$. For $d>2$ we can then append the cyclic factor. Thus the negative entries are unbounded at each fixed composite prime power even among groups of height three with just two prime divisors. In these products the height is at most three by the product series and at least three by projection.
\end{proof}

\section{Two distinct primes}\label{sec:mixed}

At order six we can fix the involution at $2$ and the element of order three at $3$. The same freedom is available at $n=pq$ for any two distinct primes, and this case suffices for Theorem~\ref{th:mixed}. We choose representatives of the same classes separately at the two primes. At $p$ the representatives will have a common $p$-part $x$, leaving a signed action of order $q$ to realize in $C_G(x)$, where the graph modules are projective at $p$. At $q$ the roles are reversed. Allowing the two field degrees to grow independently will give both multiplicity estimates with $p,q$ fixed.

\subsection{The classes and their weights}

The number $k$ of classes and the coefficients are fixed throughout. The accuracy required of the two character estimates depends only on $B=\sum_i|\alpha_i|$. For an integer $h\ge\max\{2,k\}$ coprime to $pq$, we take finite fields $E_r$ of sizes $Q_r$, powers of $r$ for $r=p,q$, with $h\mid Q_r-1$ and
\begin{equation}\label{eq:cosetsize}
       (r-1)\frac{h\sqrt{Q_r}}{Q_r-1}<\delta,\qquad
                 \delta=\frac{1}{4B}.
\end{equation}
Arbitrarily large multiples of the order of $r$ modulo $h$ suffice as extension degrees. For epimorphisms $\lambda_r:E_r^\times\to C_h$ with kernels $D_r$ we define
\[
 N=E_p^+\times E_q^+,\quad
 A=\{(s,t)\in E_p^\times\times E_q^\times:
                       \lambda_p(s)\lambda_q(t)=1\},\quad
 G=N\rtimes A .
\]
Here $A$ acts by coordinatewise multiplication, so the derived subgroup of $G$ lies in the abelian group $N$. On pairs with both coordinates nonzero, the product of the two $\lambda$-values is a complete invariant of conjugacy in $G$. Indeed the coordinate ratios of two such pairs lie in $A$ precisely when the products agree. There are $h\ge k$ such classes, so we can take representatives $x_1,\ldots,x_k$ of order $pq$ in distinct classes. The projection of $A$ onto either scalar group is surjective. In particular all $p$th powers are conjugate, as are all $q$th powers.

For a nontrivial additive character $\psi$ of $E_r$ and a multiplicative coset $D$ of $D_r$, the fraction of $z\in D$ with $\psi(z)$ equal to a prescribed $r$th root of unity lies in
\begin{equation}\label{eq:flat}
                    [(1-\delta)/r,(1+\delta)/r].
\end{equation}
Indeed, for a complex additive character $\psi$ as above, orthogonality gives
\[
 S(a)=\sum_{z\in D}\psi(az),\qquad
 \sum_{a\in E_r}|S(a)|^2=Q_r|D|.
\]
For $a\ne0$ the sum $S(a)$ is constant on $aD_r$, so this coset alone contributes $|D|\,|S(a)|^2$ to the second sum. Thus $|S(a)|\le\sqrt{Q_r}$. Inversion on the group of $r$th roots gives \eqref{eq:flat} by \eqref{eq:cosetsize}. The count is unchanged on identifying these roots with those in an algebraically closed field of characteristic different from $r$.

Over an algebraically closed field of characteristic zero or prime to $pq$, the restriction of a representation to $N$ splits into weight spaces of constant dimension on each $A$-orbit. For a fixed weight $(\psi_p,\psi_q)$, evaluating it at a uniformly chosen conjugate of $x_i$ gives the distribution on that orbit. Conditional on the two scalar cosets in the conjugate, the coordinates are independent and uniform, since the relation defining $A$ is a relation on cosets alone.

Let $d$ be the product of those $r$ for which $\psi_r$ is nontrivial, with empty product one. Each $d$th root is the product of a unique tuple of roots for these primes. Its probability at $x_i$ therefore differs from $1/d$ by at most $(2\delta+\delta^2)/d$, and all other eigenvalues have probability zero. Averaging over the cosets preserves the error bound. Since $\sum_i\alpha_i=1$ and $\sum_i|\alpha_i|=B$, the signed probability at each $d$th root is at least
\[
           \frac{1-B(2\delta+\delta^2)}{d}>0 .
\]
In particular the inequality is strict at $1$ on every orbit. The rational argument and the splitting away from the order in Section~\ref{sec:framework} use only the multiplicity inequalities and invertibility of $n$ in the coefficient ring. They give a rational module and local lattices outside $\{p,q\}$ for $\Theta=\sum_i\alpha_i\chi_{x_i}$.

\subsection{Fixing one coordinate locally}

At $p$ we work over $R=\Z_p$. Surjectivity onto the first scalar group allows us to conjugate the representatives separately until they all have first coordinate $1\in E_p$. In multiplicative group notation they are $x y_i$, where $x=(1,0)$ and $y_i=(0,z_i)$ in additive coordinates. Their common $p$-part has centralizer
\[
             J=C_G(x)=N\rtimes(\{1\}\times D_q).
\]
Let $T=\langle t\rangle=T_p\times T_q$ and write $t=t_p t_q$ for its primary decomposition. When a simple $\overline{\F}_p J$-module is restricted to the additive group of $E_q$, the weight multiplicities are constant on $D_q$-orbits. On the trivial weight the signed sum for $y_i$ has mass one at $1$. On each nontrivial orbit the signed fraction at each $q$th root is at least $(1-B\delta)/q$ by \eqref{eq:flat}. No semisimplicity of the scalar group is needed.

The graph modules for $J\times T_q$, with $t_q$ acting by right multiplication by $y_i^{-1}$, are projective because their stabilizers have order $q$. Lemma~\ref{lem:tops} and the preceding estimate therefore split the negative sum off the positive sum, leaving a lattice regular on $J$ by cancellation. The action of $t_p$ by left multiplication by $x^{-1}$ preserves this splitting. Indeed $x$ is central in $J$, so this action commutes with $J\times T_q$ and equals right multiplication by $x^{-1}$ on each original graph module. The complement now has character $\sum_i\alpha_i\chi^J_{xy_i}$ for $J\times T$.

Induction to $G\times T$ gives a lattice regular on $G$. By transitivity of induction from $\langle(xy_i,t)\rangle$, each graph module induces to the corresponding graph module in $G$, so the character is exactly $\Theta$. At $q$ we fix the second coordinate instead, using $D_p$ and \eqref{eq:flat} for $r=p$. The two local choices of representatives can differ because the rational character depends only on their $G$-classes.

Proposition~\ref{prop:integral} and \eqref{eq:recovery}, which use no restriction on the prime divisors of $n$, give the required unit and all its rows. Its order divides $pq$ and is divisible by both primes, since the rows of its $p$th and $q$th powers are supported on single classes of orders $q$ and $p$, respectively. For general $m$ divisible by $pq$ we multiply the unit and each label by the generator of a new cyclic direct factor of order $m$. This preserves metabelianity and the row formulas, and projection to the cyclic factor gives exact order $m$. This proves Theorem~\ref{th:mixed}.

\begin{proof}[Proof of the Main Theorem]
Appendix~\ref{app:prime} supplies rational conjugacy at prime order. For composite prime powers, Theorems~\ref{th:sol} and~\ref{th:even} together with the direct product of Section~\ref{sec:recover} give solvable examples of height three. At every other composite order, Theorem~\ref{th:mixed} with coefficients $2,-1$ gives a metabelian example. In each case the negative entry rules out rational conjugacy, and the lower bounds in Section~1 give the asserted minima. Neither finite weight table enters this proof.
\end{proof}

\section{Class fusion in alternating and classical groups}\label{sec:fusion}

The Main Theorem allows the ambient group to depend on the order. To pass to a prescribed family of simple groups we use the fact that partial augmentations add when classes fuse. The problem is to partition the labels into sets of the required sums and to find a permutation representation in which exactly the labels in each set become conjugate.

\begin{proof}[Proof of Theorem~\ref{th:fusion}]
We prove the list assertion for all three families, distinguishing the labels in the alternating group by their cycle counts. This includes the pair $(1+b,-b)$, which satisfies the parity condition for every $b$. We shall use a divisor $n$ of $m$, a finite group $G$ and a unit $v\in V(\Z G)$ of order $n$ with
\[
 \row(v^i)=\sum_{\sigma}\beta_\sigma[g_\sigma^i]\qquad(i\in\Z).
\]
The $g_\sigma$ are pairwise nonconjugate of order $n$, and their $i$th powers are all conjugate whenever $(i,n)>1$. We require a partition of the indices into nonempty sets $\mathcal B_j$ with $\sum_{\sigma\in\mathcal B_j}\beta_\sigma=\alpha_j$. For $m$ divisible by two distinct primes $p,q$, Theorem~\ref{th:mixed} at $n=pq$ gives these data with singleton sets.

When $m$ is a power of $p$ we take $n=p^2$. Since conjugacy in direct products is coordinatewise, we can form words in the labels, multiplying their coefficients and preserving conjugacy of their $i$th powers whenever $(i,n)>1$. We first construct a group $G_0$ and a unit $v_0$ of order $n$ whose labels fall into three nonempty sets $\mathcal U,\mathcal P,\mathcal N$ with respective sums
\[
                 1,\quad c,\quad -c,\qquad
                 c=\begin{cases}2&p=2,\\1&p\text{ odd}.\end{cases}
\]
At $p=2$ two copies of the unit of Theorem~\ref{th:even} give coefficients $4,-2,-2,1$. The last word alone gives $\mathcal U$, the first two give $\mathcal P$ and the third gives $\mathcal N$. At $p=3$ the three coefficients $1,-1,1$ of Proposition~\ref{prop:nine} suffice.

For $p\ge5$ the sign construction in Section~\ref{sec:recover} with $b=1$ gives $(p-1)/2\ge2$ distinct labels of coefficient $-1$. In the direct square, two distinct products of negative labels give singletons of coefficient $1$, one for each of $\mathcal U$ and $\mathcal P$. The remaining words have total coefficient $-1$ and form $\mathcal N$. In every case the labels of $v_0$ have a common $p$th power.

We distinguish the unique odd entry of the prescribed list when $c=2$, and any one entry when $c=1$. All other entries are divisible by $c$. Since the sum on $\mathcal U$ is one, a product of $r$ copies supplies $2r$ sets of the desired sums, namely
\[
 \mathcal U^{i-1}\times\mathcal P\times\mathcal U^{r-i},
 \qquad
 \mathcal U^{i-1}\times\mathcal N\times\mathcal U^{r-i}
 \qquad (1\le i\le r).
\]
These sets are pairwise disjoint and have sums $c$ and $-c$, respectively. For $r\ge1$ sufficiently large we can assign disjoint collections of these sets to all entries except the distinguished one. A nonzero $\alpha_j$ receives $|\alpha_j|/c$ sets of the appropriate sign, and a zero receives a cancelling pair so that $\mathcal B_j$ is still nonempty. The unused words, including $\mathcal U^r$, go to the distinguished entry. Their sum is forced by the total of one, also for a list of length one.

Thus in the prime-power case we take $G=G_0^r$ and $v=v_0^{\otimes r}$. The $g_\sigma$ are the words just partitioned and the $\beta_\sigma$ their product coefficients.

In both cases we adjoin a cyclic factor to recover the order $m$ and to distinguish powers in a coset stabilizer. Let $P=G\times\langle z\rangle$ with $|z|=m$, $s_\sigma=(g_\sigma,z)$ and $w=vz$. The elements $s_\sigma$ and the unit $w$ have order $m$ by projection, and $\row(w^i)=\sum_\sigma\beta_\sigma[s_\sigma^i]$.

In the action on $P/\langle s_\tau\rangle$, a conjugate of $s_\sigma^i$ in the stabilizer must equal $s_\tau^i$ by the last coordinate. For $(i,n)=1$ this is possible precisely when $\sigma=\tau$, since powering by $i$ is invertible on the labels of order $n$. The positive fixed point count is then
\[
           |C_P(s_\sigma^i)|/m=|C_P(s_\sigma)|/m,
\]
independent of $i$ in this range. For $(i,n)>1$ all the $s_\sigma^i$ are conjugate in $P$.

Let $L$ be a common multiple of the positive counts. For each $\tau\in\mathcal B_j$ we include enough copies of its action to give fixed point count $jL$ at $s_\tau$, with $1\le j\le k$. At every power coprime to $n$ each label in $\mathcal B_j$ now fixes $jL$ points, and at every other power the counts agree across all sets. We include the regular action for faithfulness, double the resulting action for evenness and add at least two fixed points. These additions preserve the comparisons because the labels have equal orders.

The fixed point counts of all powers determine cycle type, since the count at $i$ is the sum of the lengths of the cycles whose lengths divide $i$. Thus labels fuse precisely within each $\mathcal B_j$, even in $A_N$, where a transposition of two fixed points corrects the parity of a conjugator. Their powers remain conjugate within each set. Summing the partial augmentations over the fused classes proves the row formula at every power, and further fixed points allow every larger degree.

Averaging the fixed point counts over the $m$ powers shows that the numbers of cycles for different sets are strictly ordered. Over any field the fixed-space dimension of a permutation matrix equals its number of cycles. No eigenspace can be larger, since each cycle allows at most one free coordinate in an eigenvector. Hence no scalar multiple of the matrix with fewer cycles is conjugate to the one with more. The even permutation matrices lie in $\SL_N(F)$ and the embedding remains faithful modulo scalars, as the only scalar permutation matrix is the identity. This gives both linear conclusions with the same degree threshold for every field.
\end{proof}

For two coefficients one can also start from a solvable group at any divisor $n\mid m$ of the form $p^2$ or $pq$ with $p,q$ distinct primes. Theorems~\ref{th:sol}, \ref{th:even} and~\ref{th:mixed} supply a unit with rows $2[a^i]-[c^i]$ and the required coincidence of powers. In an odd number $r$ of copies, a word with $j$ letters $a$ has coefficient $-(-2)^j$. The expansion $b=\sum_j d_j(-2)^j$ with $d_j\in\{0,1\}$ follows by repeatedly subtracting the parity digit and dividing by $-2$. The absolute value decreases above one, and $-1$ goes to $1$ and then to zero. For $r$ larger than the highest digit position, one such word for each $d_j=1$ gives total $-b$, leaving $1+b$.

In particular $b=r=1$ needs just the original pair. Giving the extra coset action to $a$ alone makes the label of coefficient two have more cycles, a choice we shall use for the natural matrix below.

\subsection{Other classical groups}\label{sec:other}

Both assertions of Theorem~\ref{th:fusion} hold in the finite simple unitary, symplectic and orthogonal groups of sufficiently large rank, with a threshold independent of the field and of the orthogonal type. Here and below the degree of a permutation action may be increased by adjoining fixed points.

Indeed, for $N\ge5$ the action in $A_N$ above can be realized on $N$ hyperbolic pairs in a classical space of Witt index at least $N$. Each even permutation acts in the same way on the two lists of vectors and trivially on their orthogonal complement. This preserves the form, including the quadratic form in characteristic two. For a unitary space the two lists are paired by the Hermitian form. The image lies in the derived group of the isometry group since $A_N$ is perfect, hence in the special unitary, symplectic or $\Omega$ group, respectively. Projection to the projective group is faithful since no nonidentity permutation acts by a scalar. On a space of dimension $D$ the fixed dimension for a permutation with $f$ cycles is $D-2N+2f$, and this is also the largest eigenspace dimension over the algebraic closure. Distinct cycle counts thus separate the classes even after projection. Conjugate labels stay conjugate, so all the row identities pass to these groups.

\subsection{The class of the natural matrix}

For $G=\GL_N(k)$ over a finite field let $\pi:V(\Z G)\to G$ be induced by the natural matrix representation. Hertweck \cite[Problem~9]{OWR} asked whether $\eps_{\pi(u)}(u)$ must be nonzero for a torsion unit. Ferudun \cite[Theorem~3.1 and Table~1]{Fer} gives counterexamples in defining characteristic and distinguishes the restrictions to unit order prime to the characteristic and to $N<\operatorname{char} k$.

Both restrictions fail simultaneously. For the pair of diagonal matrices in Section~1 the order-four unit of Theorem~\ref{th:rows} lies in $V(\Z\GL_7(\F_{373}))$. The traces of $a,c$ in the natural representation are $1,-3$. The trace of $\pi(u)$ is $2\cdot1-(-3)=5$, which distinguishes it from both supported classes. Thus $\eps_{\pi(u)}(u)=0$.

In fact, for every composite $m$ and all sufficiently large $N$ this vanishing occurs over \emph{every} finite field, including those of characteristic dividing $m$. For the two-label construction with one copy, let $x$ have coefficient $2$ and $y$ coefficient $-1$. The extra coset action at $x$ ensures that $x$ has more cycles than $y$. If $f$ denotes cycle count and $U$ the integral matrix of the unit in this permutation representation, averaging the traces of the $m$ powers over $\Q$ gives
\[
 \dim_\Q\ker(U-I)=2f(x)-f(y)>f(x)>f(y).
\]
On reduction modulo any prime the rank of the integral matrix $U-I$ can only decrease, by the minor criterion. The fixed dimension of $\pi(u)$ therefore exceeds that of either supported class. This proves $\eps_{\pi(u)}(u)=0$. Moreover $\pi(u)$ still has order $m$. On the regular summand of the action of $P$, the reduction of $w$ acts by multiplication in $kP$ and projects to $z$ in $k\langle z\rangle$. In particular the characteristic may be chosen greater than $N$.

Conversely, if $m$ is prime and $\operatorname{char} k\nmid m$, then $\eps_{\pi(u)}(u)=1$ for every $N$ and every $u$ of order $m$. This follows from the prime-order theorem and the prime-to-characteristic implication of \cite[Theorem~3.2]{Her} or \cite[Proposition~4.1]{Fer}. We give a direct argument to account for multiplicities even when $N\ge\operatorname{char} k$.

For $w=\sum_g a_g g\in\Z G$, write $D_g(X)=\det(I-Xg)$ over $k$. The identity
\begin{equation}\label{eq:primitive}
 \det\Big(I-X\sum_g a_g g\Big)
       =\prod_{[v]} D_{g_v}\big(a_v X^{|v|}\big)
\end{equation}
is a formal power series identity for the natural matrices. The product runs over cyclic orbits of nonempty primitive words on $G$, with $g_v$ the ordered product and $a_v$ the product of the coefficients. We first work with independent matrix variables in characteristic zero and interpret $g_v$ as a matrix product. In the negative logarithm the $j$th repetition of a primitive word of length $l$ occurs $l$ times with denominator $jl$. Its contribution is exactly that of the corresponding factor on the right. Both sides before taking logarithms have integral polynomial coefficients, so we can specialize to $k$.

For the comparison in characteristic zero we lift the eigenvalues of all $g$ multiplicatively to complex roots of unity of order prime to $\operatorname{char}k$. This is possible by matching primitive roots of order the least common multiple of the eigenvalue orders. Let $\varphi(g)$ be the sum of the lifted eigenvalues. In the product on the right of \eqref{eq:primitive} with these lifts in $D_g$, the same grouping gives the coefficient of $X^j$ in the negative logarithm as
\[
                  \frac1j\sum_{g^G}\eps_g(w^j)\varphi(g),
\]
since lifting commutes with powering. For $w=u$ these coefficients are the same as for a group element $x$ rationally conjugate to $u$. The products agree in characteristic zero. Reducing their coefficients by sending the chosen complex root back to the original root in $\overline k$ gives the same characteristic polynomial for $\pi(u)$ and $x$ by \eqref{eq:primitive}. Both matrices are semisimple, as $m$ is invertible in $k$, so they are conjugate over $k$ by rational canonical form. The class of $\pi(u)$ therefore has partial augmentation one. Under the prime-to-characteristic restriction the universal orders $m>1$ are exactly the primes.

\section{How the rows of successive powers can differ}\label{sec:pap}

The units constructed so far satisfy the partial augmentation power property of Margolis and del R\'io \cite[\S1]{PAP}. For a general unit the known congruence modulo $p$ leaves room for the discrepancy seen at order eight. Comparing consecutive powers of $p$ gives the more precise divisibility needed for Theorem~\ref{th:layers}. With $P_p[x]=[x^p]$ as in Section~1, for every $w\in\Z G$ and $s\ge1$ we have
\begin{equation}\label{eq:necklace}
 \row(w^{p^s})-P_p\row(w^{p^{s-1}})\equiv0\pmod {p^s}.
\end{equation}
In the coefficient expansion cyclic rotation conjugates the ordered product. A word of least period $p^i$ comes from repeating a primitive word of that length. Let $x$ be the ordered product of its letters and $c$ the product of their coefficients in $w$, taken over one period. The orbit contributes
\[
          p^i c^{p^{s-i}}[x^{p^{s-i}}].
\]
If $i=s$ the contribution already vanishes modulo $p^s$. Otherwise the same primitive orbit contributes to the second term, with the same class and with coefficient $p^i c^{p^{s-i-1}}$. The difference is divisible by $p^s$, since $c^{p^j}\equiv c^{p^{j-1}}\bmod p^j$ for $j\ge1$, by Fermat's congruence followed by the binomial theorem.

\subsection{A correction supported at one power}

To realize the discrepancies allowed by \eqref{eq:necklace}, we need to change the row at $p^s$ without disturbing the other rows at powers of $p$. Let $p$ be odd, $d\ge2$, $n=p^d$ and $T=\langle t\rangle$ of order $n$. In the full scalar construction of Section~\ref{sec:sol} we replace $\Phi_{p^2}$ by $\Phi_n$ and allow any number of copies of the index module. Thus
\[
 L=\big((\Z/(p-1)\Z)[X]/(\Phi_n)\big)^\rho,\qquad M=|L|.
\]
Since $\Phi_n(X)$ is $p$ modulo $X^{n/p}-1$, the operator $A^{n/p}-1$ is invertible. All nonzero indices and dual indices have full orbits. The groups and elements $V,K,C,G,a,h,H$ are defined as in Section~\ref{sec:sol}, with $a$ now of order $n$. The same proof gives height three. For each $0\le s\le d-2$ let
\[
 T_s=\langle t^{p^s}\rangle,\qquad n_s=p^{d-s},\qquad
 a_s=a^{p^s},\qquad c_s=a_s h.
\]
We have $c_s^p=a_s^p$ and $c_s$ is not conjugate to $a_s$, by the unchanged zero-coordinate argument for $1-a_s$.

Induction from $T_s$ makes a correction vanish when $p^s\nmid j$. At the other end, the common $p$th power of the labels makes the difference vanish when $p^{s+1}\mid j$. At the one remaining level the index $[T:T_s]$ supplies precisely the factor $p^s$ in \eqref{eq:necklace}.

More explicitly, let $M_R(x;T_s)$ be the graph lattice with $t^{p^s}$ acting by right multiplication by $x^{-1}$ and character $\chi_{x;T_s}$. We consider
\[
 \Delta_s=\operatorname{Ind}_{G\times T_s}^{G\times T}
                 \big(\chi_{a_s;T_s}-\chi_{c_s;T_s}\big).
\]
At $j=p^s l$ its value on $(g,t^j)$ is $p^s$ times the original difference at exponent $l$, hence zero if $p\mid l$. In particular each correction vanishes on $G$, so we retain the regular restriction in the virtual character
\begin{equation}\label{eq:layers}
              \Theta=\chi_a+\sum_{s=0}^{d-2} b_s\Delta_s .
\end{equation}

Over $R=\Z_p$ we need an actual lattice for each signed correction, with the prescribed traces off $G$ and removable excess on $G$. The short pair \eqref{eq:short} already gives the right trace \emph{difference} on $T_s$ via its quotient of order $p^2$. For sign $\sigma=1$ we keep the indicated order, and for $\sigma=-1$ we interchange the two members. We write $P,Q$ for the pair in this order.

The trace of $P$ must vanish at every nonidentity element of $T_s$, including those in the kernel of the quotient map. We can arrange this by adding the same integral lattice to both members until $P$ affords a multiple $l_s$ of the regular character. This preserves both the congruence and the trace difference.

Each cyclotomic field for a divisor of $n_s$ occurs once in the rational regular module. At orders $1,p,p^2$ the two multiplicity lists before interchange are $(p-2,p-2,p-2)$ and $(2p-3,p-3,p-2)$ by Section~\ref{sec:cyclic}, with all higher multiplicities zero. Thus $l_s=2p-3$ suffices in either order. Filling the deficits of $P$ with the corresponding cyclotomic integer lattices and adding the same summands to $Q$ gives a pair of rank $D_s=l_s n_s$ with
\[
 P\equiv Q\bmod p,\qquad
 \tr P^l=0,\qquad \tr Q^l=\sigma p\,\mathbf1_{p\nmid l}
                          \quad(n_s\nmid l).
\]
The difference formula holds even at multiples of $p^2$ because the original matrices have equal rank.

With the same faithful $\theta$ and idempotent $e$ for every $s$, formula \eqref{eq:affine} defines a $T_s$-action on $(RHe)^{D_s}$. The trace calculation of Section~\ref{sec:affine} applies at every nonidentity element of $T_s$. Twisted induction by $a_s$ as in Section~\ref{sec:induce}, followed by induction from $G\times T_s$ to $G\times T$, gives a lattice of character $\sigma\Delta_s$ off $G$ and restriction $(RGe)^{p^sD_s}$ on $G$. Indeed a power outside $T_s$ fixes no coset of $T_s$, and a power inside gives $p^s$ identical traces.

We adjoin to $M_R(a)$, for each nonzero $b_s$, exactly $|b_s|$ such corrections of sign $\operatorname{sgn}(b_s)$. The total excess multiplicity
\[
                   D=\sum_s |b_s|p^sD_s
\]
is divisible by $n$, since each correction contributes $p^s D_s=n(2p-3)$ copies of $RGe$ after induction. This number is independent of $\rho$, so we may now choose $\rho$ large enough that $M>1+D+n\sum_s|b_s|$. If all $b_s$ vanish the group element $a$ itself suffices.

\subsection{The two local tests}

The two terms $D$ and $n\sum_s|b_s|$ control different local estimates. At $p$ Proposition~\ref{prop:remove} applies with $p^d$ in place of $p^2$, since its proof uses $kT=k[y]/(y^n)$, full blocks of length $n$ and $n\mid D$. As in Section~\ref{sec:sol}, $V$ acts trivially on every simple module $S$ in characteristic $p$. Only the graph of $a$ contributes if $eS=0$, so it remains to consider $eS=S$. In this case the translation group $X$ has $\dim S^X=(\dim S)/M$.

On restriction to $T_s$ each induced correction consists of $p^s$ copies of the twisted module. On the corresponding Hom spaces $t^{p^s}$ acts by postcomposition with $a_s$ and precomposition with the inverse cyclic action. Thus all nontrivial $X$-weights have orbits of length $n_s$, and the fixed-weight space on each copy has dimension $D_s(\dim S)/M$. Since $t$ cycles the copies with return map given by $t^{p^s}$, the full Hom space is induced from that of one copy. The identity $t^{p^s}-1=(t-1)^{p^s}$ shows that induction multiplies each block length $i$ by $p^s$. In particular full blocks remain full. Including the graph of $a$, the total short dimension is at most $(1+D)(\dim S)/M<\dim S$, as required.

At the other primes and over $\Q$ we can work directly with the signed graph modules in \eqref{eq:layers}. Induced graph modules have stabilizers of order $n_s$, so are projective away from $p$. At a simple $S$ and an $n$th root $\eta$, evaluation and induction adjunction give the signed multiplicity
\[
 b_\eta(a,S)+\sum_s b_s
   \big(b_{\eta^{p^s}}(a_s,S)-b_{\eta^{p^s}}(c_s,S)\big).
\]
When $V$ acts nontrivially on $S$ of dimension $f$, the isotropic stabilizer count of Section~\ref{sec:solweights} assigns at most $f/M$ dimensions to weights fixed by $a^{n/p}$. On all other weights $a$ acts in full cycles, and $a_s,c_s$ act in cycles of length $n_s$ with the same multiplicities. Thus the displayed number is at least
\[
         \frac{f(1-1/M)}n-\sum_s |b_s|\,\frac fM>0 .
\]
When $V$ acts trivially, all differences vanish. The argument with translations and modulations again gives strictness at $1$ for nonlinear complex simples. The signed restriction is regular on $G$ since each induced difference restricts to zero. Consequently cancellation as in Section~\ref{sec:framework} gives the remaining local models and the rational action.

For the unit given by Proposition~\ref{prop:integral}, only $\Delta_s$ can contribute a correction at $j=p^s$ for $0\le s\le d-2$. Its trace and the first equality in \eqref{eq:recovery} give precisely the two terms of the prescribed row. At $j=n/p$ the row is $[a^{n/p}]$, so the order is exactly $n$. The same computation at any $j=p^s l$ with $p\nmid l$ and $s<d$ raises the labels in the row at $p^s$ to the $l$th power. In particular each supported class has the order of the corresponding power of the unit.

For several corrections at each power we replace $V$ by the direct sum of $k$ copies with $K$ and $a$ acting diagonally. Let $h_i$ be $v_0$ in copy $i$. Faithfulness of the diagonal action leaves the proof of the height unchanged. Any conjugacy between the displayed labels requires the linear part of the conjugator to centralize $a_s$. On $K/C$ the map induced by $a_s-1$ is invertible, since $a^{n/p}$ is a power of $a_s$ and has no nonzero fixed point there. The linear part therefore belongs to $C\langle a\rangle$. It preserves the zero coordinate in each copy up to a nonzero scalar, while $(1-a_s)V$ vanishes in all these coordinates. This separates the classes even at levels where their prescribed coefficients vanish.

Each pair $(s,i)$ now uses $H_i=\langle h_i\rangle\rtimes C$ and the same $e\in RC$. The two bounds hold with $|b_s|$ replaced by $\sum_i|b_{s,i}|$. Indeed, a nonzero functional on the direct sum still has trivial scalar stabilizer, so the exceptional-weight estimate is unchanged. In characteristic $p$ the whole direct sum acts trivially on simples, giving the same $X$-fixed dimensions for each correction.

Thus we may choose $\rho$ once, using the sum of the absolute values of all entries of the array. On the resulting group Proposition~\ref{prop:integral} gives a single regular lattice and hence one unit realizing every row, including the prescribed final row. This proves Theorem~\ref{th:layers}.

\paragraph{Keeping the rows distinct in simple groups.}
For each fixed choice of the parameters, the rows of Theorem~\ref{th:layers} also occur in every sufficiently large alternating group and in the simple classical groups of sufficiently large rank over every finite field. We explain why a single permutation action can separate the classes at \emph{all} the indicated powers.

In $P=G\times\langle z\rangle$, with $|z|=p^d$, we replace $u,a$ by $uz,az$. Each label $x$ at level $s\le d-2$ now has last coordinate $z^{p^s}$ and gives an action on $P/\langle x\rangle$. Every other label $y$ at that level satisfies $x^p=y^p$. For $p\nmid j$ the element $x^j$ fixes a coset and $y^j$ fixes none. Indeed the last coordinate would force a conjugate of $y^j$ in $\langle x\rangle$ to equal $x^j$, contrary to nonconjugacy. Averaging over powers shows that $x$ has more cycles than $y$ in this action.

To retain all these distinctions we number the actions from zero and form a disjoint union with $B^i$ copies of action $i$, where $B>|P|$. The individual cycle counts are the base-$B$ digits of the total count, so a difference in any one action survives. Adding the regular action for faithfulness increases the counts equally on labels of the same order, and doubling the union makes it even. The largest-eigenspace argument of Section~\ref{sec:fusion} and the hyperbolic pairs of Section~\ref{sec:other} preserve the separations. In particular the single supported class and the negative entry at the next power can occur together in all these families.

\subsection{A test at any prescribed power}\label{sec:turn}

We now return to arbitrary $m>1$. For the positive cases of Theorem~\ref{th:pap} it suffices to combine coprime powering with the last step to prime order. For the converse we need two labels that fuse initially but yield distinguishable mixed products after a full turn of a cyclic permutation.

\begin{proof}[Proof of Theorem~\ref{th:pap}]
By Appendix~\ref{app:support} only classes of order dividing $m$ contribute. With $k=\gcd(m,j)$, suppose first that $k=1$. Evaluating on an ordinary character reduces the desired identity to the automorphism of $\Q(\zeta_m)$ raising $m$th roots to the $j$th power. Invertibility of the character table then gives equality of the rows \cite[Lemma~3.2(a)]{PAP}. For $m\mid j$, including $j=0$, the support condition gives $[1]$ on both sides. If $m/k$ is prime, Appendix~\ref{app:prime} gives the identity at $k$. The coprime case applied to $u^k$ at exponent $j/k$ completes this case since $P_{j/k}P_k=P_j$.

Suppose now that $k>1$ divides $m$ and $m/k$ is composite. Then $m/k$ has a divisor $n$ of the form $p^2$ or $pq$ for distinct primes $p,q$. As in Section~\ref{sec:fusion}, a finite solvable group $G$ admits a unit $v$ of order $n$ satisfying
\[
               \row(v^l)=2[a^l]-[c^l]\qquad(l\in\Z).
\]
The two labels have order $n$ and are conjugate after raising to $l$ precisely when $\gcd(l,n)>1$.

Let $\tau$ cyclically permute $k$ copies of $G$ and set
\[
 W=(G^k\rtimes\langle\tau\rangle)\times\langle z\rangle,
 \qquad |\tau|=k,\qquad |z|=m,\qquad U=v_1\tau z ,
\]
where a subscript indicates the copy. The cyclic wreath product also occurs in \cite{Spectrum} to multiply missing orders. Here a full turn allows different labels to occur in the different coordinates. Indeed $U^k=v_1\cdots v_k z^k$, so $U^m=1$, and projection to $\langle z\rangle$ gives exact order $m$. The three elements we shall distinguish are
\[
           X=a_1\tau z,\qquad X'=c_1\tau z,\qquad
           Y=(a,c,\ldots,c)z^k .
\]
The diagonal copy of $G$ centralizes $\tau$, so conjugate labels in the first factor give conjugate elements after multiplication by $\tau z$. Hence $\row(U)=2[X]-[X']$. At exponent $kl$, the row is the product expansion of the $k$ rows $2[a^l]-[c^l]$ with last coordinate $z^{kl}$, summed over classes in $W$. This follows first in the direct product, then by inclusion.

For $m=8$, $k=2$ and $n=4$ the two factors in $U^2$ give the four coefficients
\[
  (2,-1)\otimes(2,-1)=(4,-2,-2,1).
\]
The two mixed words are rotations of one another and contribute $-4$ together. The permutation action below identifies the constant words, giving $4+1=5$. This expansion takes place after a full turn, before the initial classes are identified.

For general $k$, at $l=1$ the rotations of the displayed mixed word $Y$ contribute
\[
                          C=2k(-1)^{k-1}.
\]
Conjugacy of tuples in the base is coordinatewise conjugacy up to rotation, so no other word contributes to this class. Powering the initial row puts both coefficients on constant tuples. Thus the nonzero mixed coefficient already violates the power identity in the solvable group $W$. The same argument works at $kl$ whenever $\gcd(l,m/k)=1$, since powering by $l$ then permutes the classes of elements of order $m/k$.

To concentrate the initial row on a single class we need an action that identifies $X$ and $X'$ while still distinguishing the rotations of $Y$ at the $k$th power. The action of $W$ on $W/\langle Y\rangle$ has just this property. Neither $X^i$ nor $(X')^i$ can fix a coset unless $k\mid i$, by projection to the shift group. For $i=kl$ the last coordinate forces any conjugate in $\langle Y\rangle$ to equal $Y^l$, since $Y$ has order $m/k$. When $\gcd(l,n)=1$, neither constant tuple can be conjugate to this mixed tuple. Otherwise the two constant tuples are conjugate to one another. Thus $X$ and $X'$ have equal fixed point counts at every power and hence the same cycle type.

Among the words at exponent $k$, the rotations of $Y$ have strictly more cycles than every other word. Indeed, at exponents $l$ coprime to $n$ only their $l$th powers fix cosets, by the same last-coordinate test. At all other exponents the powers of all the words are conjugate. Averaging gives the strict inequality, and the fixed point counts at all powers give a common cycle type for the remaining words, including $X^k$. All the words have order $m/k$. For $\gcd(l,m/k)=1$ raising them to $l$ preserves their cycle types.

As in Section~\ref{sec:fusion}, adjoining the regular action of $W$ and doubling gives a faithful even action, and two additional fixed points permit parity correction of conjugators. The regular action preserves all the comparisons since the elements being compared have equal orders. In the alternating group, writing $x,y$ for the images of $X,Y$, the resulting unit $u$ satisfies
\[
         \row(u)=[x],\qquad
         \row(u^{kl})=(1-C)[x^{kl}]+C[y^l]
                           \quad\big(\gcd(l,m/k)=1\big).
\]
The cycle counts distinguish the two classes. For even $k$ the negative entry is $C$, as in the pair $5,-4$ at order eight. For odd $k\ge3$ we have $C>1$, so the negative entry is $1-C$.

The smallest order $m$ with two excluded values of $\gcd(m,j)$ is twelve. For the square ($k=2$) we start with $n=6$ and obtain $(1-C,C)=(5,-4)$, whereas for the cube ($k=3$) we start with $n=4$ and obtain $(-5,6)$. In the latter case the three rotations of $(a,c,c)$ contribute $2$ each. The three rotations of $(a,a,c)$ contribute $-4$ each and fuse with the constant words, giving $8-1-12=-5$. We need a single action in which both the square and the cube retain a negative entry.

For general $m$, each divisor $k>1$ with $m/k$ composite gives a unit witnessing failure at every exponent $j$ with $\gcd(m,j)=k$. If there is no such divisor, two disjoint $m$-cycles give a group element of order $m$. Otherwise we form the direct product of the alternating groups just constructed, one for each such $k$, and multiply their units in the different factors. The resulting unit has order $m$ by projection and its initial row is a point mass.

To preserve the distinctions made by the separate actions, we take their disjoint union with multiplicities $B^i$ for distinct $i\ge0$ and $B$ larger than every degree. This gives a faithful even action in which the cycle count of a tuple records the individual counts as base-$B$ digits.

For an excluded exponent $j$ let $k=\gcd(m,j)$. Among tuples with the digit of the negative label in the factor indexed by $k$, the coefficients sum to the negative entry in that factor, since the row in every other factor sums to one. Tuples with a different digit in that position cannot be conjugate to any of these. At least one negative entry therefore survives. Further fixed points preserve the separations, as do the linear and hyperbolic embeddings of Sections~\ref{sec:fusion} and~\ref{sec:other} by the largest eigenspace dimension.
\end{proof}

\paragraph{Solvable groups.}
The criterion is unchanged if one quantifies only over solvable groups, as the example in $W$ shows. At $m=p^d$, $d\ge3$, the least Fitting height for a failure at any excluded power is three. In fact $k$ is a power of $p$ and the base group from Sections~\ref{sec:sol}--\ref{sec:binary} has a series $1<V<VK<G$ with $V,K$ nilpotent and $G/VK$ a $p$-group. Taking the products of the first two layers leaves a $p$-group quotient of $W$. The lower bound follows from \cite[Theorem~2.9]{DJ}, since rational conjugacy forces the power identity. Here the initial row in $W$ may have two classes.

When $n=pq$ the initial row can even be made a point mass in a solvable group of height at most three. In Section~\ref{sec:mixed} we take $h>2$ and choose the colours of $a,c$ (the products of the two scalar images, written additively in $\Z/h$) to be $0,1$. We enlarge $W$ by letting the full scalar group $E_p^\times\times E_q^\times$ act diagonally on the $k$ copies of $G$, fixing $\tau,z$. It acts by automorphisms since the scalars commute with $A$. The enlarged group has an abelian normal subgroup $N^k$, with an abelian normal scalar subgroup in the quotient and abelian remaining quotient. The new conjugations translate all colours by the same amount. Thus $X,X'$ fuse, whereas a mixed word using both colours can meet another word on these two colours only by a translation preserving $\{0,1\}$, necessarily zero. Its only remaining identifications are rotations. At exponent $kl$ with $\gcd(l,m/k)=1$, multiplication by $l$ in the two additive fields translates both colours by the same amount. Hence $C$ survives. If $C>1$, the other entries sum to $1-C<0$.

\paragraph{Prescribing the mixed coefficient.}
For a fixed divisor $k>1$ with $m/k$ composite, we can vary the mixed coefficient by starting with three labels. If $m/k$ has two distinct prime divisors or an odd prime square divisor, one may replace $C$ by any prescribed multiple of $k$. If $m/k$ is a power of two, any multiple of $2k$ suffices. Indeed, for the corresponding $n$ we start with coefficients $1,b,-b$ on three classes, where $b$ is even if $n=4$. For $b=0$ the group element $x$ realizes the formula without a discrepancy. Suppose $b\ne0$. The constructions of Theorems~\ref{th:mixed} and~\ref{th:layers} at $pq$ and odd $p^2$ give such labels with conjugate powers whenever the exponent is not coprime to $n$. For $n=4$ the word construction in Section~\ref{sec:fusion} has the same property, since all the words have conjugate squares. For the mixed word with one occurrence of the second label and $k-1$ of the first, each rotation has coefficient $b$. The same coset action identifies all the constant types and separates just these rotations from the other words, giving $C=kb$ in the ambient alternating group.

For this single-divisor construction in the alternating group we also have $\row(u^d)=[x^d]$ for every proper divisor $d$ of $k$. To see this, before embedding we have $U^d=v_1\cdots v_d\tau^d z^d$, numbering the factors in cyclic order. Each of the $d$ cycles of $\tau^d$ contains exactly one of the first $d$ positions. Conjugating by a constant tuple on any one cycle shows that its label may be grouped by conjugacy class independently of the others. Thus every contributing element has one label per cycle. Its $(k/d)$th power repeats each label $k/d$ times with last coordinate $z^k$. No such word is a rotation of the selected word, which has a letter occurring just once. Its powers therefore have the same coset fixed point counts as those of $X^d$, by the test above. Powers outside the base have no fixed cosets. Its order is $m/d$ by the last coordinate and the orders of the labels, so the regular action preserves the comparison. This proves the claim.

Consequently the factor $k$ is forced under this proper-divisor condition. Indeed, if $r^e$ exactly divides $k$, with $r$ prime and $e\ge1$, then \eqref{eq:necklace} at $r$ for $u^{k/r^e}$ gives
\[
              \row(u^k)\equiv P_r\row(u^{k/r})=[x^k]\pmod{r^e}.
\]
Combining the congruences gives divisibility by $k$. This is sharp when $m/k$ has an odd prime square divisor or two distinct prime divisors. We do not infer a necessary extra factor of two in the remaining case.

\section{Scope of the finite checks}\label{sec:checks}

The $24\,310$ multisets and $218\,790$ signed counts in Proposition~\ref{prop:weights} enter the proof of the ten-dimensional example of order nine. Through Proposition~\ref{prop:nine} this example also supplies the three coefficients used for general lists at powers of three in Theorem~\ref{th:fusion}. The order-four inequalities have a direct Fourier proof in Section~\ref{sec:sl}. Neither finite table is needed for the Main Theorem.

The program \texttt{verify.py} evaluates \eqref{eq:rec} and checks the counts independently by multiplying polynomials. In the field of prime order $p_0=1\,000\,000\,009$ the element $z=995\,861\,416$ has order nine. For each list $x=A,C,B$ of \eqref{eq:labels} the coefficient of $\prod_i X_{\mu_i}$ in
\[
                \prod_{i=1}^{10}\left(\sum_{m=0}^8 X_m z^{m x_i}\right)
\]
is $\sum_j H_j(\mu,x)z^j$. The signed combination of the three products therefore gives the transform of $W$ at $z$. At $z^3$ a single product suffices since $3A=3C=3B$ modulo $9$. Each exponent multiset is preserved by multiplication by units modulo $9$, and the verifier checks the corresponding symmetry of $W$. These two values and the total $L$ supply all nine Fourier values. The Fourier matrix is invertible over this field. Both the true signed counts and the candidate counts have absolute value at most $3\cdot10!$, so $p_0>6\cdot10!$ makes the integer comparison exact.

At order four the program compares the $30$ normalized rows in the source with the counts from all $4^7$ words. For the shorter lists in Section~\ref{sec:smaller} it checks the two blocks at $p=3,5,7$ and the full eight-coordinate distribution at $p=3$. Other computations test individual matrices, orbits and traces. For instance, the ranks of $(t-1)^i$ for $0\le i\le4$ in the solvable order-four example are $81,57,37,18,0$, confirming the $18$ full blocks. These calculations neither enumerate the simple modules of the special linear groups nor produce the global generators or the coefficients of the units.

The test on $256$ cosets at order eight concerns only permutation fusion. The labels $(1,0),(1,1)$ in $C_4\times C_2$ give the same initial cycle type. After a full turn the constant and mixed tuples have $128$ and $192$ cycles, respectively, with formal coefficients $5,-4$. No unit with the input row in this abelian group is assumed.

\appendix
\section{Why prime order is different}\label{app:prime}

We give the argument of \cite[Theorem~1]{Prime} in the form needed here. For an arbitrary finite group $G$ and a unit $u\in V(\Z G)$ of prime order $p$, we work over $R=\Z_p$ with $T=\langle t\rangle$ now of order $p$. For each $g$ of order $p$ we will recover $\eps_g(u)$ from the trace on a lattice $L$ which, up to projectives, is a summand of the single trivial line of $G$-invariants. The difficulty is to isolate a single class. We do so by showing that, on transfer back to the centralizer, all double cosets except the identity contribute maps through projectives.

\subsection{Support and cyclic traces}\label{app:support}

We first explain why cyclic freeness can be tested on a subgroup of prime order. Let a cyclic group of order $D=\ell^b>1$ act on a $\mathbb Z_\ell$-lattice free on its subgroup of order $\ell$. Modulo $\ell$, if $J$ is the generator minus one, the norm of that subgroup acts by $J^{D-D/\ell}$. Its rank on a Jordan block of length $s$ is
\[
 \max(0,s-D+D/\ell)\le s/\ell,
\]
with equality for positive lengths only at $s=D$. Freeness on the subgroup forces equality in the sum, so every block has full length. Lifts of the cyclic generators of these blocks give a free basis over the group ring by the determinant test. Projectives over this ring are free as well, since it is local. Indeed modulo $\ell$ it is a truncated polynomial ring and $\ell$ belongs to the radical.

On such a free lattice the trace of a generator remains zero after multiplication by a commuting automorphism of order $m$ prime to $\ell$. If $B$ is the matrix of the automorphism over the group ring and $B_0$ its entrywise augmentation, the matrix
\[
 m^{-1}\sum_{j=0}^{m-1}B^j B_0^{-j}
\]
intertwines $B_0$ with $B$ and is the identity modulo the maximal ideal, hence invertible. For the constant matrix $B_0$ the trace vanishes by translation of the group basis.

This proves a support assertion valid for any torsion unit $u$ of order $n$. On the regular lattice $G$ acts on the left and a generator $t$ of a cyclic group of order $n$ acts on the right by $u^{-1}$. If $|s|\nmid n$, the $\ell$-part of $|s|$ exceeds that of $n$ at some prime $\ell$. The subgroup of order $\ell$ in $\langle(s^{-1},t^{-1})\rangle$ has trivial second coordinate and acts freely on the group basis. Over $\Z_\ell$ the lattice is therefore free on the whole $\ell$-part. The commuting prime-to-$\ell$ part preserves trace zero, and \eqref{eq:recovery} gives $\eps_s(u)=0$.

For a normalized unit of order $n>1$ we also have $\eps_1(u)=0$. Otherwise the integer coefficient at $1$ has absolute value at least one, so the absolute trace of right multiplication by $u$ is at least $|G|$. Equality forces every complex eigenvalue to be the same. The finite-order operator would be scalar, contrary to normalization and order. Returning to $n=p$, only classes of order $p$ remain.

\subsection{Comparison of periodic sequences}\label{app:compare}

For each element $g$ of order $p$ the diagonal $\langle(g,t)\rangle$ is central in $C_G(g)\times T$. To separate it from the other diagonals we compare exact sequences with the same end terms. The comparison gives an endomorphism well defined modulo maps through projectives. For a subgroup $H\le G\times T$ with projection $\rho:H\to T$ we consider $RH$-lattices projective on $\ker\rho$. A map is \emph{stably zero} if it factors through a projective $RH$-lattice, and stable maps are taken modulo these. Restriction preserves such factorizations. Stable endomorphism rings are finite, since ordinary endomorphisms are finite over $R$ and $|H|$ times the identity factors through a free lattice via
\[
 x\longmapsto\sum_{h\in H}h\otimes h^{-1}x,\qquad
 h\otimes y\longmapsto hy ,
\]
with action on the first factor only.

The target of the comparison is an exact sequence of lattices with trivial end terms
\[
 0\longrightarrow R\xrightarrow{j} A_d\longrightarrow\cdots
 \longrightarrow A_1\longrightarrow A_0=R\longrightarrow0
\]
of positive even length $d$. The reference sequence consists of $d/2$ splices of
\[
 0\longrightarrow R\xrightarrow{1\mapsto\sum_{i=0}^{p-1}t^i}
 RT\xrightarrow{t-1}RT\xrightarrow{\eps}R\longrightarrow0,
\]
inflated along $\rho$. For an $RH$-lattice $X$ projective on the kernel, tensoring both sequences over $R$ with $X$ gives diagonal actions. Every reference middle term becomes projective. Indeed the permutation module on $T$ tensored with $X$ is a sum of modules induced from $X$ restricted to $\ker\rho$. On each orbit the isomorphism sends $h\otimes x$ to $h\ker\rho\otimes hx$ after a choice of base point. This works also when $\rho$ is not surjective.

The projectivity of these reference terms allows us to compare the sequences from right to left. We start with the identity on $X$ at the right end. At each step the preceding map composed with the reference differential lands in the image of the target differential, so the next reference term admits a lift. The induced endomorphism at the left defines a stable class $a_X(A)$.

To see independence of the lifts, let $b_i:U_i\to V_i$ be the difference of two comparisons on the middle terms, with the same right map. Starting with $s_0=0$, exactness and projectivity give maps $s_i$ for $i<d$ such that
\[
 b_i-s_{i-1}\partial_i^U=\partial_{i+1}^V s_i .
\]
At $d$ the remaining difference lands in the left kernel, so the difference on that kernel factors through $U_d$. The same homotopy argument applied to the two composites with a map between lattices proves naturality. A map of target sequences identical at both ends likewise preserves the class, and the construction respects restriction.

In particular the reference sequence gives $1$. A section of the rightmost surjection gives zero, since all higher comparison maps may then be zero. If the target middle terms become projective after tensoring, comparison in the reverse direction supplies a stable inverse.

We shall need powers and differences of comparison classes in the stable endomorphism ring. For a splice let $A$ be the right sequence, $B$ the left and $\alpha:X\to X$ the actual end map of the comparison for $A$. On the reference terms for $B$, precomposing the comparison for $B$ with $1\otimes\alpha$ gives right end $\alpha$, precisely the map required at the join. The left end therefore represents $a_X(B)a_X(A)$.

For two classes of the same length, pulling the right end of the direct sum back along the diagonal and pushing the left end out along subtraction gives their difference. Indeed the comparison starts with the diagonal on the reference and ends with the difference of the two maps. These operations preserve lattices because the sequences split over $R$.

For the passage from a subgroup to the whole group we need a product in which the factors can be permuted. Omitting the left $R$ leaves a complex in degrees $0,\ldots,d$ with only the top line generated by $j(1)$ in homology. In tensor products we use the graded differential and graded permutation signs. Only the tensor of the top lines survives in homology, as is seen by splitting each complex over $R$ into its homology and two-term identity complexes. When the resulting line is trivial we reinsert it at the left.

For two even lengths the comparison class of this tensor product is the product in either order. Indeed the splice with the second sequence on the left maps to the tensor by $a\mapsto a\otimes1$ on the first sequence and $b\mapsto j(1)\otimes b$ in higher degrees. The maps meet at $j(1)\otimes1$ since the bottom term of the second complex is $R$. The differential on the second factor carries sign $(-1)^d=1$ at the join. This map preserves both ends, as does graded interchange.

\subsection{Detection by a central subgroup}\label{app:detect}

Suppose $Q\le H$ is central of order $p$ and $X$ is indecomposable over $H$ and nonprojective on $Q$. We can detect invertibility of an $H$-endomorphism of $X$ on this one subgroup. It suffices that the restriction to $Q$ be stably invertible. Indeed its factorial powers stabilize modulo each $p^b$ by eventual periodicity, giving an idempotent limit by completeness. Indecomposability makes the limit zero or one. A zero limit would make some power divisible by $p$ as an equivariant map, hence stably zero on $Q$, where $p$ annihilates the stable ring. This contradicts stable invertibility and nonprojectivity. A limit of one implies invertibility modulo $p$, hence over $R$.

In the double-coset calculation we shall have a sequence over an intermediate subgroup $Q\le K\le H$. Its comparison class $a$ acts on $X|_K$, which may decompose even though $X$ is indecomposable over $H$. Suppose first that $a|_Q$ is stably invertible. To return to $H$ we tensor copies of the truncated complex over the left cosets $H/K$, \emph{before} tensoring with $X$. For coset representatives starting at $1$, a relation $hr=r'k$ means that $h$ transports the factor at $r$ to that at $r'$ by the action of $k$. Each interchange of homogeneous factors of degrees $i,j$ contributes $(-1)^{ij}$. The coset multiplication rule gives an action by chain maps. Only the tensor of the top lines survives in homology over $R$. This line is trivial by evenness, so reinserting it gives a sequence over $H$, which we now tensor with $X$ for the comparison.

On $Q$ all cosets are fixed and $qr=rq$, so the restricted comparison is $(a|_Q)^{[H:K]}$. The factorial-power argument makes the comparison over $H$ an automorphism. On $K$ the identity coset separates as an invariant factor and the other cosets give a $K$-complex with trivial top line. The restriction is therefore $ab=ba$ for the class $b$ of the remaining factors, using $b=1$ for an empty product. Since this product is a unit, $a$ has both left and right inverses. No indecomposability on $K$ is required.

If $a|_Q=0$ stably, then for every $l\ge1$ the class $1-a^l$ restricts to the identity on $Q$. We obtain this class by subtracting the splice representing $a^l$ from the reference sequence of the same length. The preceding argument makes $1-a^l$ a stable unit for every $l$. Since the stable ring is finite, some power $a^l$ is idempotent, and then $a^l(1-a^l)=0$ forces $a^l=0$.

\subsection{Separating the diagonals}\label{app:separate}

The detection argument reduces separation to finding a sequence whose comparison is invertible on one diagonal and zero on another. More generally, let $W$ be central of order $p$ in a finite group $E'$ and suppose $J\le E'$ meets $W$ trivially. We seek free middle terms on $W$ and a section at the bottom on $J$. The free $W$-orbits on $E'/J$ give such a complex up to a possible sign on the top line. A tensor square will remove this sign even when $p=2$.

For each orbit $O$ the complex has terms $\bigwedge^i R[O]$ for $0\le i\le p-1$ and differential given by alternating deletion. Including degree $p$ would contract it over $R$ by wedging a chosen vertex, so the only homology is the top line given by the boundary of the full wedge. Each positive term is free on $W$, since a nonempty proper subset of a free orbit of prime size has trivial stabilizer. The translates of one oriented representative in each orbit of such subsets give a basis.

The tensor product over all orbits carries the action of $E'$ by transport of vertices and graded permutation of factors. Its tensor square has even length and trivial top line. Positive terms remain free on $W$ because a free factor tensored diagonally with a lattice is free. The vertex $J$ in one factor, tensored with degree-zero generators in all others, has boundary $1$ and is $J$-fixed, giving the desired section.

It follows first that $X|_J$ is projective whenever $J\le H$ meets $Q$ trivially. Indeed the sequence for $E'=H$ and $W=Q$ has comparison invertible over $H$ by detection on $Q$, and stably zero over $J$ by the section. Hence the identity on $X|_J$ factors through a projective.

Second, all stable maps between the corresponding summands vanish for distinct diagonals. For $X,Q,H$ and $X',Q',H'$ as above with $Q\ne Q'$, every map on $K=H\cap H'$ from $X$ to $X'$ is stably zero. If $Q$ or $Q'$ meets $K$ trivially, one of the restrictions is projective by the first assertion. Otherwise both subgroups lie in $K$. The sequence for $E'=K$, $W=Q$, $J=Q'$ gives a stable unit on $X|_K$ and a nilpotent class on $X'|_K$ by the coset argument of Appendix~\ref{app:detect}. Naturality intertwines their powers, forcing the stable map to vanish.

\subsection{Transfer and the trace}

We return to the regular lattice $M=RG$ with the double action of Appendix~\ref{app:support} and $|u|=|T|=p$. For $g$ of order $p$ let $C=C_G(g)$, $H=C\times T$ and $Q=\langle(g,t)\rangle$. In a decomposition of $M|_H$ into indecomposables by successive splitting, let $N$ be the sum of the summands nonprojective on $Q$, with inclusion $i$ and projection $\pi$. These summands are projective over $RC$ since $M$ is free on $C$. For $L=N^C$ we compare the two $T$-maps
\[
 A:L\to M^G,\quad z\mapsto\sum_{aC\in G/C}a\,i(z),\qquad
 B:M^G\to L,\quad y\mapsto\pi(y)
\]
by decomposing $BA$ into terms indexed by $C$-double cosets in $G$. The identity coset contributes $1_L$. We claim that every other term is stably zero over $RT$.

For $a\notin C$ let $D=C\cap aCa^{-1}$ and write $\,{}^aN$ for the underlying lattice of $N$ with action transported by $a$. The term for $CaC$ factors as
\[
 N^C \longrightarrow ({}^aN)^D
 \xrightarrow{\ \pi a i\ } N^D
 \xrightarrow{\ \operatorname{Tr}_D^C\ } N^C .
\]
The first map regards the same vector as fixed under $a^{-1}Da\le C$, and the last is the relative trace. Thus the composite sends $z$ to $\sum_{cD\in C/D}c\,\pi a i(z)$.

Before passage to invariants the middle map is $D\times T$-linear. The diagonals $aQa^{-1}$ and $Q$ are distinct, since equality would force $aga^{-1}=g$ by comparison of the $T$-coordinates of the generators. By Appendix~\ref{app:separate} the middle map therefore factors through a projective over $R[D\times T]$, summand by summand. Its map on $D$-invariants factors through an $RT$-projective, since
\[
 (R[D\times T])^D=\Big(\sum_{d\in D}d\Big)RT
\]
and taking invariants preserves split sums. Here restriction also preserves projectivity by a coset basis. This proves $[BA]=[1_L]$.

By normalization $M^G=R\sum_{g'\in G}g'$ is a trivial line. Its stable endomorphism ring is $R/pR$, since maps through a free module give multiples of $p$ and the norm followed by augmentation gives $p$. Thus the idempotent $[AB]$ is zero or one.

If $[AB]=0$, then $[1_L]=[B][AB][A]=0$ and $L$ is projective. If $[AB]=1$, the map $AB$ is an actual unit on the line, so $B(AB)^{-1}$ splits $A$. On $\ker A$ the map $1_L-BA$ restricts to the identity, which therefore factors through a projective after projection to that kernel. Thus $L$ is a trivial line plus a projective. Since projective $RT$-lattices have zero trace at the generator and its inverse, the two cases give
\[
                     \tr(t^{-1}|L)\in\{0,1\}.
\]

To identify this trace we average over $C$ in characteristic zero. If $s\in C$ and $\langle(s,t^{-1})\rangle$ meets $Q$ trivially, the trace on $N$ vanishes by separation and the cyclic trace argument. If the cyclic group contains $Q$, the complementary summands have trace zero by cyclic freeness, so we may compute on $M$. By the support assertion only $|s|\mid p$ can contribute, and containment then forces $s=g^{-1}$. Consequently
\[
 |C|\operatorname{tr}(t^{-1}|L)=\chi_M(g^{-1},t^{-1})
                  =|C|\varepsilon_g(u).
\]
It follows that $\eps_g(u)\in\{0,1\}$ for every $g$ of order $p$. Since all other entries vanish and the augmentation is one, exactly one class $a^G$ has value one.

The same holds for every nonidentity power of $u$. For a prime $r$ and $w\in\mathbb ZG$, the case $s=1$ of \eqref{eq:necklace} gives $\varepsilon_K(w^r)\equiv\sum_{S^r=K}\varepsilon_S(w)\pmod r$ for classes $S,K$. Every intermediate power obtained by factoring $1\le j<p$ into primes still has order $p$. Congruent zero-one rows are equal even modulo two, so the congruence singles out $(a^j)^G$ for $u^j$. The rational double actions for $u$ and $a$ have equal trace at every element and are isomorphic. The intertwiner is right multiplication by a unit of $\mathbb QG$, as required.

\subsection{The last step to prime order}

The same transfer works when only the power under consideration has prime order. Here $|u|=n$, $p\mid n$ is prime and $m=n/p$. Following \cite[Proposition~3]{Prime} we compare the traces giving the rows at $u$ and $u^m$. By Appendix~\ref{app:support} the first row is supported on classes of order dividing $n$.

For $T$ of order $n$ the periodic sequence in Appendix~\ref{app:compare} uses the norm $\sum_{i=0}^{n-1}t^i$. For $g$ of order $p$ we use $C=C_G(g)$ and $Q=\langle(g,t^m)\rangle$. The kernel of projection on $C\times T$ is still the first factor. Since $\rho$ maps $Q$ isomorphically onto the subgroup of order $p$ of $T$, the inflated periodic sequence still has free middle terms on $Q$. Thus comparison and separation apply. Equality of two conjugate diagonals again forces equality of their generators with second coordinate $t^m$, so only the identity double coset survives stably.

The stable endomorphism ring of the trivial $T$-line is now $R/nR$, still local. As before $L$ is projective or a trivial line plus a projective. A projective has zero trace at both $t^{-1}$ and $t^{-m}$ by restriction to the Sylow $p$-subgroup and Appendix~\ref{app:support}. Hence these two traces on $L$ agree.

In both averages over $C$ we may discard terms of excessive order. If the cyclic group meets $Q$ trivially, $N$ is projective on that group. If it contains $Q$, the complementary summands have trace zero by cyclic freeness, so the support test on $M$ applies. At $t^{-m}$ this leaves only $s=g^{-1}$. At $t^{-1}$ an element $s$ with $|s|\mid n$ contributes to the selected sum precisely when $s^m=g^{-1}$. Indeed $(s,t^{-1})$ has order $n$ and its $m$th power is the unique element of its cyclic group above $t^{-m}$.

Within each contributing $G$-class the roots of $g^{-1}$ form a single $C$-orbit, since a conjugation between two such roots fixes their common power. Its size $|C|/|C_G(s)|$ cancels the centralizer factor in the trace after division by $|C|$. As the trace at $(s,t^{-1})$ uses the class of $s^{-1}$, equality of the two averages gives
\[
            \sum_{D:\ D^m=g^G}\eps_D(u)=\eps_g(u^m),
\]
where $\eps_D$ denotes the entry at the class $D$. The identity class follows by subtracting from augmentation one. This explains why the last row in Theorem~\ref{th:layers} has no free coefficient.

\section{A finite specification of the special linear examples}\label{app:finite}

The approximation in Section~\ref{sec:global} uses continuity to choose the local precisions. For the special linear examples in Theorem~\ref{th:rows} we can give explicit bounds. In these examples the strict inequality holds for every complex simple. Moreover the local data in Sections~\ref{sec:framework}--\ref{sec:roots} work over $R_\ell=\Z_{(\ell)}$. This allows all maps to be found over finite fields and $\Q$, without choosing a splitting field or computing a Wedderburn decomposition.

In the identification of $U|_G$ with $A_0=\mathbb QG$, the action of $t$ is right multiplication by an element $v$ with $v^n=1$. For every $\ell$, the character identifies the rational span of $L_\ell$ with $U$ on $\Gamma$. The image of this regular $R_\ell G$-lattice in $A_0$ is $R_\ell G x_\ell$ for some $x_\ell\in A_0^\times$, since the isomorphism on rational $G$-modules is right multiplication by the image of $1$. Stability means
\begin{equation}\label{eq:p12}
 x_\ell v x_\ell^{-1}\in R_\ell G.
\end{equation}
To find a common $x$ we can exploit a stronger property of the averaging idempotent in these examples. Let $E=n^{-1}\sum_{j=0}^{n-1}v^j$ and $F_0=1-E$. Right multiplication by $E$ projects onto $U^T$. If $E$ vanished in a simple component of $A_0$, then $A_0E$ would miss all absolute simples supported on that component, contrary to Proposition~\ref{prop:two}. Thus $A_0 E A_0=A_0$ by simplicity of each factor. Since $Ev=vE=E$, every element of the form $c+F_0$ for $c$ invertible in $E A_0 E$ commutes with $v$.

\subsection{Factorization with a prescribed corner}

We prove that each $x_\ell$ is a product of factors
\begin{equation}\label{eq:p13}
 1+z,\qquad z\in E A_0 F_0\quad\text{or}\quad z\in F_0 A_0 E,
\end{equation}
followed by a unit $c+F_0$ as above. Since $z^2=0$, the inverse of each factor has the same form. The argument is over $\mathbb Q$ throughout, and we may assume $F_0\ne0$ since otherwise the whole unit lies in the prescribed corner.

In the block matrices acting by left multiplication on the right $A_0$-module $E A_0\oplus F_0 A_0$, let $(b,d)^{\mathsf t}$ be the last column of $x_\ell$. To clear this column we need an invertible bottom entry. Invertibility of $x_\ell$ makes $b$ injective on $\ker d$, and semisimplicity and cancellation identify $\ker d$ with a complement of $\operatorname{im}d$. There is therefore a map $w$ carrying $b(\ker d)$ isomorphically onto that complement and vanishing on a module complement of $b(\ker d)$. Projecting onto $\operatorname{im}d$ shows that $d+wb$ has zero kernel.

All maps between these right ideals are left multiplications in the indicated corners, by evaluation on the idempotents. Thus $1+w$ is a factor of type \eqref{eq:p13}. In the notation
\[
 (1+w)x_\ell=\begin{pmatrix}a'&b\\ c'&D'\end{pmatrix},\qquad D'=d+wb,\qquad g'=a'-b(D')^{-1}c',
\]
block elimination gives an invertible Schur complement $g'$ and the identity
\[
 x_\ell=(1-w)(1+b(D')^{-1})(1+c'(g')^{-1})\operatorname{diag}(g',D').
\]
Every factor preceding the diagonal is of type \eqref{eq:p13}.

It remains to move the new bottom unit $d=D'$ to the top modulo factors \eqref{eq:p13}. Fullness of $E$ gives a decomposition
\[
 d-F_0=\sum_{i=1}^r x_i y_i,\qquad
 x_i\in F_0 A_0 E,\quad y_i\in E A_0 F_0 .
\]
For instance, the products $F_0 g E h F_0$ with $g,h\in G$ span the corner. We would like to add the terms one at a time, keeping each partial sum with $F_0$ invertible. To allow for singular intermediate sums we introduce rational parameters in $d(s)=F_0+\sum s_i x_i y_i$.

We change one coordinate at a time, in index order, first from the all-zero vector to a tuple $s$ and then from $s$ to the all-one vector. The product of determinants of all the intermediate matrices on $F_0 A_0$ is a nonzero polynomial in $s$. Each determinant from the first part of the path is nonzero at the all-zero vector, and each from the second part is nonzero at the all-one vector. Thus some rational tuple $s$ makes every intermediate value invertible. For a step at position $i$ with increment $\Delta$ and previous value $d_{\mathrm{old}}$, the new value times the inverse of the preceding one has the form $d'=F_0+xy$, with $x=\Delta x_i,\ y=y_i d_{\mathrm{old}}^{-1}$.

For such a unit block, direct multiplication gives
\begin{equation}\label{eq:p14}
 (1-y(d')^{-1})(1+x)(1+y)(1-(d')^{-1}x)
     =\operatorname{diag}(E-y(d')^{-1}x,\ d').
\end{equation}
As the left side is invertible, so is the first diagonal block. Thus $\operatorname{diag}(E,d')$ is a product of factors \eqref{eq:p13} followed by a unit on the top block. The step ratios telescope in reverse chronological order, since each ratio has the inverse of the preceding value on the right. Multiplying the left sides of \eqref{eq:p14} in that order gives $\operatorname{diag}(g'',d)$ for a top unit $g''$. The remaining factor $\operatorname{diag}((g'')^{-1}g',F_0)$ commutes with $v$, so we may omit it without changing the conjugate in \eqref{eq:p12}.

\subsection{Explicit approximation}

To make the approximation in Section~\ref{sec:global} effective we bound the loss of precision at the two projections and in the full product. Let $D$ be the least positive common denominator of $v,v^2,\ldots,v^{n-1}$ in the group basis and $\Pi$ the set of primes dividing $nD$. The concatenated lists \eqref{eq:p13} for $\ell\in\Pi$ have total length $h_0$. At position $i$ let $P_i$ be the projection $z\mapsto EzF_0$ or $z\mapsto F_0zE$ according to the corner. The desired argument $z_{i,\ell}$ is the given corner element at its prime and zero at all others. The local target $x'_\ell=\prod_i(1+z_{i,\ell})$ differs from $x_\ell$ at most by the discarded right factor commuting with $v$, so $x'_\ell v(x'_\ell)^{-1}=x_\ell v x_\ell^{-1}$. We seek a common product
\begin{equation}\label{eq:p15}
 x=\prod_{i=1}^{h_0}(1+P_i(b_i))
\end{equation}
in list order with the $b_i$ defined by the following integer calculation.

The minimum valuation $\nu_\ell$ of the coefficients in the group basis, with $\nu_\ell(0)=+\infty$, is superadditive on products. For each prime in $\Pi$ let
\[
 \begin{aligned} c_\ell&=\nu_\ell(nD),\qquad
 b_\ell^*=\max(\{0\}\cup\{-\nu_\ell(z_{i,\ell}):1\le i\le h_0\}),
 \\ B_\ell&=b_\ell^*+2c_\ell,\quad
 k_\ell=3c_\ell+2h_0 B_\ell+1 .\end{aligned}
\]
The integer $M=\prod_{\ell\in\Pi}\ell^{b_\ell^*}$ clears the local denominators. The coefficients of $M b_i$ are the least nonnegative simultaneous residues of $M z_{i,\ell}$ modulo $\ell^{k_\ell+b_\ell^*}$ for all $\ell\in\Pi$. Since the right sides are $\ell$-integral, ordinary modular inverses of denominators suffice in the Chinese remainder theorem. By construction $\nu_\ell(b_i-z_{i,\ell})\ge k_\ell$.

At $\ell$ both $E,F_0$ have valuation at least $-c_\ell$. Each approximating factor, each target factor and their inverses have valuation at least $-B_\ell$, and corresponding differences have valuation at least $k_\ell-2c_\ell$. The inverse just changes the sign of the corner element. Telescoping the two products around $v$, whose valuation is at least $-c_\ell$, shows that $x v x^{-1}$ differs from the local conjugate by an $\ell$-integral element. Indeed, for $h_0>0$ the error has valuation at least $k_\ell-3c_\ell-(2h_0-1) B_\ell>0$. An empty product needs no approximation. Outside $\Pi$ every chosen coefficient, $v$, the projections and all inverse factors are integral locally. Consequently
\begin{equation}\label{eq:p16}
 w=x v x^{-1}\in\mathbb ZG,\qquad
                 u=w^{\,n-1}\in(\mathbb ZG)^\times.
\end{equation}
This argument also handles division algebra components and requires no class number assumption.

\subsection{Choosing bases and maps}

The preceding bounds leave choices of bases, maps and local generators. To specify one unit we order the matrices in $G$ by their row-major entries in $\{0,\ldots,q-1\}$. The subgroup $H$ inherits this order, and $T$ has the order $1,t,\ldots,t^{n-1}$. Products and tensor bases carry the lexicographic order with the left factor first, and cosets are ordered by their least representatives. Primes occur in increasing order and direct summands in displayed order.

All matrix calculations use column vectors. Unknown matrix entries are listed row by row, and the calculation of reduced row echelon form uses the first available pivot in the leftmost available pivot column. The free-coordinate basis follows column order, with assignments compared lexicographically in this order. Elements of $\F_\ell$ are represented by their least nonnegative residues. For a map together with a vector, the map parameters precede the vector entries in target order. Bases in rational quotients consist of the first independent residue vectors of the ordered basis, and those in ideals of the first independent images.

For odd $p$ the long chain precedes the short one within each summand of \eqref{eq:long} before sorting. We order the chains by increasing length, resolving ties by summand order and increasing $j$. The basis of $W$ is $(h^i e)_{0\le i<p}$ in increasing order of $i$.

At $2$ we have $r=(5\,6\,7)$, and $\chi_0$ is the nontrivial $B$-character trivial on $h$. The identity of $B$ precedes the three nonidentity elements fixing axes $5,6,7$, respectively. Within each index the descended $R$-basis has the grade-zero coordinate first, then the nine coefficients of $1$ in the grade-one coordinates, then the nine coefficients of $\omega$, in the order of Section~\ref{sec:four}. The grade-two coordinates are their conjugates.

The rational module $U$ is the quotient of $2M_\Q(a)$ by the image of a full column rank $\Gamma$-map from $M_\Q(c)$. A $G$-isomorphism $\Q G\to U$ transports the action of $t$ to $\Q G$, where the image of $1$ is $v$. For these two maps and the subsequent rational choices we use the first successful assignments on the finite grids described below.

At each $\ell\in\Pi$ the source and target are $M_{R_\ell}(c)$ and $2M_{R_\ell}(a)$ for $\ell\ne p$, and $C_1,B_1$ of Sections~\ref{sec:removal} and~\ref{sec:roots} for $\ell=p$. Over $\F_\ell$ we consider equivariant maps between the reductions together with one vector in the target. We use the first pair for which the images of the source basis followed by the $G$-translates of the vector form a basis. The local splittings ensure existence, since a generator of the regular complement supplies such a vector. For an idempotent summand without an assigned basis, the first projected group basis columns independent modulo $\ell$ lift to a basis by the determinant test.

The idempotent projection extends the reduced map to the free module containing its projective source. For a graph this projection is right multiplication by the average over the graph subgroup, with basis element $g$ identified with $(g,1)$ times the average. For $C_1$ it is right multiplication by $e$ on each free copy. Lifting the images of the free generators by least residues in the target basis and restricting back to the source gives an $R_\ell$-split injection by a unit minor. By the same determinant test the lifted vector freely generates the quotient over $R_\ell G$.

A $\Gamma$-isomorphism from the rational span of this quotient to $U$ carries the quotient generator to $x_\ell$ in the rational coordinates fixed above. For the first shear $w$ making $d+wb$ invertible, block elimination gives the three clearing factors. The new bottom unit $d$ has expansion
\[
 d-F_0=\sum_{g,h}\lambda_{gh}F_0gEhF_0
\]
with the free variables of the linear system set to zero. All $|G|^2$ pairs occur in lexicographic order, with $x_i=\lambda_{gh}F_0gE$ and $y_i=EhF_0$. Once the first admissible path tuple is fixed, we follow the three clearing factors by the four factors of \eqref{eq:p14} for each step, taking the steps in reverse order and retaining zero entries. The least residues in \eqref{eq:p15} then determine the unit in \eqref{eq:p16}.

It remains to bound the rational searches. For a map with $r'$ columns requiring full column rank, the grid $\{0,\ldots,r'\}$ for each parameter in a basis of the Hom space suffices. Indeed a nonzero maximal minor has degree at most $r'$, and a nonzero polynomial of degree at most $d'$ cannot vanish on the whole grid $\{0,\ldots,d'\}$ in each variable, by induction using the univariate root bound. The same rule applies to the invertibility test for a shear with degree bound $|G|$ and to the product of determinants for the path with bound $(2r+2)|G|$. This proves finiteness without an efficiency estimate.

For Proposition~\ref{prop:nine} an alternative is to order rational coefficient tuples by the maximum of absolute numerators and positive denominators in lowest terms, breaking ties lexicographically. In free coordinates the first full-rank intertwiner from $M_\Q(c)$ to $M_\Q(a)\oplus M_\Q(b)$ determines the quotient, and the first $G$-isomorphism from $\Q G$ to that quotient determines $v$. The first invertible $x\in\Q G$ with $xvx^{-1}\in\Z G$ gives the unit $(xvx^{-1})^8$. Proposition~\ref{prop:integral} ensures termination.

For the solvable examples of target order $n$ we can order integral tuples by increasing maximum absolute coefficient on a fixed ordered group basis, breaking ties lexicographically. The conditions are $u^n=1$ and equality of every row for $0\le j<n$ with the prescribed row. For Theorems~\ref{th:sol}--\ref{th:mixed} the latter is the graph sum in \eqref{eq:recovery}. For Theorem~\ref{th:layers} it comes from the first equality there with the induced differences of \eqref{eq:layers}, summed over all indices in the multiple-label case. The existence proofs guarantee termination.

\section*{Formalization}
The accompanying Lean~4 development proves the Main Theorem and all seventeen numbered results. For the Main Theorem it proves the prime-order assertion, constructs counterexamples at every composite order and establishes the cyclic cases of the two lower bounds on Fitting height. In Theorem~\ref{th:fusion} the targets are the alternating, special linear and projective special linear groups. Theorem~\ref{th:pap} uses concrete models of all the indicated classical groups.

In both families of Theorem~\ref{th:sol} the formal proof uses an index field of characteristic two and a matching pair of rank $p^3$. For Theorem~\ref{th:layers} the formal proof starts with this matching pair and enlarges it using an integral cyclic permutation module. After induction each signed correction contributes $np^3$ copies of $RGe$, compared with $n(2p-3)$ in Section~\ref{sec:pap}, where $n=p^d$. In both constructions one group and one unit realize the entire array, including the prescribed final row.

For Theorem~\ref{th:pap} the formal proof uses the sum $1-2^k-(-1)^k$ of the coefficients of all mixed words. The proof in Section~\ref{sec:turn} singles out one rotation class. At order twelve with $k=3$ the two quantities are $6-12=-6$ and $6$, respectively. Both arguments give one unit in each target group for all excluded powers.

The formal proofs do not cover the additional dimension bounds, the extension of Theorem~\ref{th:fusion} in Section~\ref{sec:other}, the application to Hertweck's question and the searches in Appendix~\ref{app:finite}. The finite computations in Section~\ref{sec:checks} are independent of the formal proofs. At order nine, the Python script enumerates $24\,310$ multisets containing zero, whereas the formalization normalizes each ten-element multiset $\mu$ to its unique sum-zero translate $\mu^\circ=\mu-(\sum_i\mu_i)\mathbf1$ (since $10\equiv1\pmod9$), giving $\frac{1}{9}\binom{18}{8}=4\,862$ normalized weight orbits; each orbit appears once per distinct residue in its representative, and weighting by labelled permutations preserves all signed fractions.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}